\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage{microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\dd}{\mathsf d}
\newcommand{\ff}{\mathsf f}

\title[Short product-one subsequences]{Short product-one subsequences over split~metacyclic~groups}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}

\date{}

\begin{document}
\begin{abstract}
Let $\mathsf d(G)$ be the maximum length of a product-one free sequence over a finite group $G$.
In 2024, Babu, Bera, Ghosh and Sury introduced the smallest integer $\mathsf f(G)$ such that every sequence of length $\mathsf d(G)+1$ over $G$ has a nonempty product-one subsequence of length at most $\mathsf f(G)$.
For $G=C_n\rtimes_s C_m$ with $\ord_n(s)=m$, they conjectured that $\mathsf f(G)=n$ and proved this for prime $m$.
We prove that every sequence of length $n+m-1$ over $G$ has a nonempty product-one subsequence of length at most $n$.
This proves their conjecture.
\end{abstract}
\maketitle

\section{Introduction}

Let $G$ be a finite group with identity $1$.
A sequence over $G$ is a finite unordered sequence of elements of $G$, with repetition allowed.
It is a product-one sequence if its elements can be ordered with product $1$.
A sequence is product-one free if it has no nonempty product-one subsequence.
The small Davenport constant $\dd(G)$ is the maximum length of a product-one free sequence over $G$ (see \cite[Section~2.2]{GeroldingerGrynkiewiczOhZhong}).

Let $\eta(G)$ be the smallest length which guarantees a nonempty product-one subsequence of length at most $\exp(G)$.
For finite abelian groups, Gao, Hou, Schmid and Thangadurai \cite{GaoHouSchmidThangadurai} studied the structure of sequences of length $\eta(G)-1$ with no such zero-sum subsequence.

Every sequence of length $\dd(G)+1$ has a nonempty product-one subsequence.
How short can one require this subsequence to be?
Babu, Bera, Ghosh and Sury \cite[Definition~2]{Babu} introduced the smallest positive integer $\ff(G)$ such that every sequence of this length has a nonempty product-one subsequence of length at most $\ff(G)$.
Their Davenport constant is $\dd(G)+1$ in our notation.
By definition, $\eta(G)=\dd(G)+1$ if and only if $\ff(G)\le\exp(G)$.
If $G$ is abelian, adjoining the inverse of the product of a product-one free sequence of length $\dd(G)$ yields a product-one sequence with no proper nonempty product-one subsequence.
Thus $\ff(G)=\dd(G)+1$.
For a dihedral group $G$ of order $2n$ with $n\ge3$, Babu et al.\ \cite[Theorem~1]{Babu} proved that $\ff(G)=\dd(G)=n$.
Since distinct maximal cyclic subgroups of $G$ intersect trivially, a theorem of Gao, Li, Liu and Qu \cite[Theorem~3.3]{GaoLiLiuQu} implies that $2n$ elements are necessary and sufficient to guarantee a nonempty product-one subsequence over a cyclic subgroup.

Let $m,n$ be positive integers with $n\ge2$ and let $s$ be a positive integer with $s^m\equiv1\pmod n$.
We consider
\[
 G_{m,n,s}=C_n\rtimes_s C_m
 =\langle x,y\mid x^m=y^n=1,\ x^{-1}yx=y^s\rangle .
\]
Let $\ord_n(s)$ denote the multiplicative order of $s$ modulo $n$.
For $g\in G$ let $g^{[j]}$ denote the sequence of $j$ elements equal to $g$.
Projection to $G_{m,n,s}/\langle y\rangle$ shows that $x^{[m-1]}\cdot y^{[n-1]}$ is product-one free.
In a sequence of $\dd(G_{m,n,s})+1$ elements all equal to $y$, the shortest nonempty product-one subsequence has length $n$.
Hence
\begin{equation}\label{eq:lower}
 \dd(G_{m,n,s})\ge n+m-2,\qquad \ff(G_{m,n,s})\ge n.
\end{equation}

In 2007, Bass \cite[Conjecture~17]{Bass} conjectured equality in the first inequality for faithful actions.
In 2024, Babu et al.\ \cite[Conjecture~1]{Babu} conjectured equality in the second inequality under the same assumption.
In their notation $\mathbb Z_m\ltimes\mathbb Z_n$ denotes a split extension in which the multiplier has order $m$ modulo $n$.

\begin{conjecture}\label{conj:bass}
If $\ord_n(s)=m$, then $\dd(G_{m,n,s})=n+m-2$.
\end{conjecture}

\begin{conjecture}\label{conj:short}
If $\ord_n(s)=m$, then $\ff(G_{m,n,s})=n$.
\end{conjecture}

Babu et al.\ \cite[Theorem~2]{Babu} proved both conjectures for prime $m$.
Wang and Zhao \cite[Theorems~1.1 and~1.2]{WangZhao} proved Conjecture~\ref{conj:bass} for $\ord_q(s)=m$ at every prime divisor $q$ of $n$ and determined the product-one free sequences of maximum length in this case.
For a positive integer $j$, let $\dd_j(G)$ be the maximum length of a sequence over $G$ without $j$ pairwise disjoint nonempty product-one subsequences.
In particular $\dd_1(G)=\dd(G)$.
In December 2026, Brescia \cite[Theorem~1.1]{Brescia26} proved $\dd_j(G_{m,n,s})=jn+m-2$ for all faithful actions, settling Conjecture~\ref{conj:bass} for $j=1$.
Brescia \cite[Proposition~9.1]{Brescia26} also obtained this formula when $s\equiv1\bmod p$ and $v_p(m)\le v_p(n)$ for each prime $p\mid m/\ord_n(s)$, where $v_p$ denotes the $p$-adic valuation.
For $j=1$ this is also the result in the author's manuscript \cite{Yang}.

Without faithfulness, the equalities $\dd_j(G)=jn+m-2$ for all $j\ge1$ do not imply $\ff(G)=n$.
For $m\ge2$ and $m\mid n$, the group $G=G_{m,n,1}\cong C_m\oplus C_n$ has $\dd(G)=m+n-2$ and $\eta(G)=2m+n-2$ \cite[Lemma~2.2(1)]{GaoGeroldingerGrynkiewicz}.
By Gao and Geroldinger \cite[Theorem~5.2(2)]{GaoGeroldinger}, $\dd_j(G)=\dd(G)+(j-1)n=jn+m-2$ for every $j\ge1$.
Since $G$ is abelian, $\ff(G)=m+n-1>n$.
For instance, $\dd(G_{2,4,1})=4$ and $\ff(G_{2,4,1})=5$.

For a prime $q>5$ and $\ord_q(s)=q-1$, Babu et al.\ \cite[Theorem~3]{Babu} obtained $\ff(G_{q-1,q,s})\le q+(q-3)/2$.
Brescia \cite[Theorem~1.2 and Corollary~1.3]{Brescia26} proved Conjecture~\ref{conj:short} when $\ord_q(s)=m$ for some prime divisor $q$ of $n$.
The order of $s$ can increase from a prime to a prime power, and the orders at distinct prime divisors of $n$ can all be proper divisors of $m$.
For instance $\ord_9(2)=\ord_{21}(2)=6$, whereas $\ord_3(2)=2$ and $\ord_7(2)=3$.
We prove the following theorem.

\begin{theorem}\label{thm:main}
Let $m,n\ge2$ and $\ord_n(s)=m$.
Then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{theorem}

By \eqref{eq:lower}, Theorem~\ref{thm:main} implies $\dd(G_{m,n,s})=n+m-2$ and $\ff(G_{m,n,s})=n$.
For $m=1$ both equalities follow from the cyclic case.
If the normal subgroup is trivial, faithfulness forces $m=1$ and $\ff(\{1\})=1$.
Thus Conjecture~\ref{conj:short} holds for every faithful action.
Brescia \cite[Section~1]{Brescia26} noted that, in view of $\dd(G_{m,n,s})=n+m-2$, Conjecture~\ref{conj:short} is equivalent to the following assertion.

\begin{corollary}\label{cor:multi}
Let $\ord_n(s)=m$ and $j\ge1$.
The smallest integer $l$ such that every sequence of length $l$ over $G_{m,n,s}$ has $j$ disjoint nonempty product-one subsequences, each of length at most $n$, is $jn+m-1$.
\end{corollary}

\begin{proof}
After forming $i<j$ such subsequences at least $(j-i)n+m-1$ elements remain, so the upper bound follows by Theorem~\ref{thm:main} and the cyclic case.
In $x^{[m-1]}\cdot y^{[jn-1]}$ every nonempty product-one subsequence consists of at least $n$ elements equal to $y$.
\end{proof}

If $m\nmid n$, then $n<\lcm(m,n)\le\exp(G_{m,n,s})$.
For faithful actions Brescia \cite[Corollary~9.5]{Brescia26} obtained $\eta(G_{m,n,s})=n+m-1$ if $m\nmid n$ or $\ord_q(s)=m$ for some prime divisor $q$ of $n$.
For $G=G_{m,n,s}$ we have $\eta(G)\ge\dd(G)+1$ by definition and $\exp(G)\ge\ord(y)=n$.
Hence Corollary~\ref{cor:multi} with $j=1$ and \eqref{eq:lower} yield
\[
 \eta(G_{m,n,s})=\dd(G_{m,n,s})+1=n+m-1
 \qquad\text{whenever }\ord_n(s)=m.
\]
In particular this determines $\eta(G)$ for the faithful actions in the question of Brescia and Mazumdar \cite[Open Problem~4.2]{BresciaMazumdar} on nonabelian split metacyclic $p$-groups.
In this case $n=p^e$, $m\mid n$ and $s\equiv1\bmod p$.
For $i\ge0$, the sum $1+s^i+\cdots+s^{(n-1)i}$ is divisible by $n$, since it is a product of $e$ geometric sums of length $p$, each divisible by $p$.
Thus $(x^iy^j)^n=1$ for all $i,j$ and $\exp(G)=n$.

The argument for $n$ prime and the passage to a divisor of $n$ also occur in \cite{Yang}.
We include proofs in Sections~\ref{sec:prelim} and~\ref{sec:prime}.
Section~\ref{sec:power} treats prime power complements and prepares the reduction for $s\equiv1\bmod\operatorname{rad}(n)$.
For $\ord_p(s)>1$ we consider $n=p^2$ in Section~\ref{sec:square} and $n=p^e$ with $e\ge3$ in Section~\ref{sec:high}.
In Section~\ref{sec:mixed} we obtain a product in a normal subgroup of prime order and bound the length needed to cancel it.

\section{Preliminaries}\label{sec:prelim}

For integers $a\le b$ let $[a,b]=\{j\in\mathbb Z:a\le j\le b\}$.
We follow the notation for sequences in \cite{GeroldingerGrynkiewicz}.
For a sequence $S=g_1\cdot\ldots\cdot g_l$ over $G$ let $|S|=l$, $\mathsf v_g(S)=|\{i:g_i=g\}|$ and $\supp(S)=\{g:\mathsf v_g(S)>0\}$.
The dot denotes concatenation and juxtaposition denotes the group operation.
We denote the empty sequence by $1$.
For $H\subseteq G$ let $S_H$ consist of all elements of $S$ in $H$.
For a subsequence $T\mid S$ we have $\mathsf v_g(T)\le\mathsf v_g(S)$ and $\mathsf v_g(S\cdot T^{[-1]})=\mathsf v_g(S)-\mathsf v_g(T)$ for every $g\in G$.
Subsequences $T_1,\ldots,T_j$ are disjoint in $S$ if $T_1\cdot\ldots\cdot T_j\mid S$.

Let $\pi(S)$ be the set of products of all elements of $S$ in arbitrary order, with $\pi(1)=\{1\}$.
For $k\ge1$ let
\[
 \Pi_{\le k}(S)=\bigcup_{\substack{T\mid S\\1\le |T|\le k}}\pi(T),
 \qquad
 \Pi(S)=\bigcup_{\substack{T\mid S\\|T|\ge1}}\pi(T).
\]
For a homomorphism $\varphi$ let $\varphi(S)=\varphi(g_1)\cdot\ldots\cdot\varphi(g_l)$.
Disjoint subsequences of $\varphi(S)$ lift to disjoint subsequences of $S$ by assigning distinct positions of $S$ to equal elements of $\varphi(S)$.
For $T\mid S$, we have $1\in\pi(\varphi(T))$ if and only if $\pi(T)\cap\ker\varphi\ne\emptyset$.
When replacing an ordered product of the elements of $T$ by a single element, we count $|T|$ towards the length in $S$.

For an abelian group in additive notation let $\sigma(S)=\sum_{i=1}^l g_i$ and $\Sigma_0(S)=\{\sigma(T):T\mid S\}$, including the empty sum.
A nonempty zero-sum sequence is minimal if no proper nonempty subsequence has sum $0$.
We recall the following results of zero-sum theory \cite[Theorems~3.1, 4.3 and~6.3]{GaoGeroldinger}.

\begin{lemma}\label{lem:cyclic}
Let $a,b$ be positive integers with $a\mid b$ and $b\ge2$.
Then $\dd(C_a\oplus C_b)=a+b-2$.
Every sequence of length $2a+b-2$ over $C_a\oplus C_b$ has a nonempty zero-sum subsequence of length at most $b$.
Every zero-sum free sequence of length $b-1$ over $C_b$ is $e^{[b-1]}$ with $\ord(e)=b$, and every sequence of length $2b-1$ over $C_b$ has a zero-sum subsequence of length $b$.
\end{lemma}

In particular a minimal zero-sum sequence over $C_b$ has length at most $b$, with equality only for $e^{[b]}$ with $\ord(e)=b$, as is seen by removing one element.
For any finite group $G$, a sequence of length $|G|$ has a nonempty product-one subsequence, since two initial products in any ordering, including the empty product, are equal.

We use Kneser's addition theorem \cite[Lemma~2.1]{WangZhao} and the theorems of Cauchy--Davenport and Vosper \cite[Theorems~2.1 and~2.2]{BresciaMazumdar}.

\begin{lemma}\label{lem:add}
Let $A_1,\ldots,A_l$ be nonempty subsets of a finite abelian group $G$ and $A=A_1+\cdots+A_l$.
Let $H=\{g\in G:g+A=A\}$ be the stabilizer of $A$.
Then $|A|\ge\sum_{i=1}^l |A_i+H|-(l-1)|H|$.
If $|G|=q$ is prime, then $|A|\ge\min\{q,1+\sum_{i=1}^l(|A_i|-1)\}$.
For $l=2$ and $|G|=q$ prime, if $|A_1|,|A_2|\ge2$ and $|A|=|A_1|+|A_2|-1\le q-2$, then $A_1$ and $A_2$ are arithmetic progressions with a common difference.
\end{lemma}

If $\Sigma_0(S)\ne G$ and $H$ is its stabilizer, Lemma~\ref{lem:add} applied to $\{0,g_i\}$ yields
\begin{equation}\label{eq:stab}
 |S|-|S_H|\le [G:H]-2.
\end{equation}
Indeed, $\Sigma_0(S)$ contains at least $1+|S|-|S_H|$ and at most $[G:H]-1$ cosets of $H$.

\begin{lemma}\label{lem:period}
Let $A$ be a noncyclic abelian group of order $n$ and let $V$ be a sequence over $A\setminus\{0\}$.
Then $\Sigma_0(V)$ has a nontrivial stabilizer if either
\begin{enumerate}
\item $|V|\ge 2n/3$, or
\item $n$ is odd, $2|V|-1\ge n$ and $|V|\ge3(\exp(A)-2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Assume that the stabilizer is trivial.
Each set $\{e,-e\}$ with $e\ne0$ accounts for at most $\ord(e)-2$ elements of $V$, since $\ord(e)-1$ such elements already yield $\langle e\rangle$.
Let $h$ be the maximum number in one such set.
For (1), if $h>|V|/2$, let $e$ attain $h$, so the $h$ elements yield $h+1$ sums in $\langle e\rangle$.
Some element lies in $A\setminus\langle e\rangle$, since otherwise Lemma~\ref{lem:add} yields $|\Sigma_0(V)|\ge1+|V|>n/2\ge\ord(e)$.
Adjoining it doubles the number of sums, whence $|\Sigma_0(V)|\ge2(h+1)+|V|-h-1>n$.

In the remaining case of (1) let $b=2$, and in (2) let $b=3$.
Then $r=\lfloor |V|/b\rfloor\ge h$.
Arrange each set $\{e,-e\}$ consecutively and group positions $j,j+r,\ldots,j+(b-1)r$ for $1\le j\le r$.
Each pair yields four sums and each triple at least seven, including zero.
Indeed an equality for a triple involves all three elements with signs, and two such relations distinct up to sign force an element of order two.
By Lemma~\ref{lem:add}, $|\Sigma_0(V)|$ is at least $1+|V|+r$ for $b=2$ and at least $1+|V|+3r\ge2|V|-1$ for $b=3$.
Both bounds imply $\Sigma_0(V)=A$, a contradiction.
\end{proof}

Let $A_1,\ldots,A_l$ be subsets of a finite abelian group, each containing $0$.
If $0$ has a unique representation in their sum, the Kemperman--Scherk theorem \cite[Theorem~2.5]{Brescia26} yields
\begin{equation}\label{eq:unique}
 |A_1+\cdots+A_l|\ge1+\sum_{i=1}^l(|A_i|-1).
\end{equation}
Uniqueness holds for each partial sum, so it suffices to treat two sets $A,D$ by induction on $|D|$.
For $|D|>1$ some $e\in A$ satisfies $e+D\not\subseteq A$, since otherwise $D$ belongs to the stabilizer of $A$, contrary to uniqueness.
Let $A'=A\cup(e+D)$ and $D'=D\cap(A-e)$.
Then $0\in A'\cap D'$, $A'+D'\subseteq A+D$ and $|A'|+|D'|=|A|+|D|$.
An equality $e+v+w=0$ with $v\in D$ and $w\in D'$ implies $e+w=v=0$ and then $e=w=0$.
Thus the induction hypothesis for $A',D'$ proves the bound, since $|D'|<|D|$.

In $G=G_{m,n,s}$ every element has a unique representation $x^iy^j$ with $i\in[0,m-1]$ and $j\in[0,n-1]$, and
\begin{equation}\label{eq:mul}
 (x^iy^j)(x^{i'}y^{j'})=x^{i+i'}y^{js^{i'}+j'}.
\end{equation}
Throughout the paper $N=\langle y\rangle$.
When $m=1$ the short product-one assertion follows from $G=N$ and Lemma~\ref{lem:cyclic}, so in proving it we may assume $m\ge2$.
We recall the result for a complement of prime order.

\begin{lemma}\label{lem:primecomp}
Let $m$ be prime and $\ord_n(s)=m$.
Then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$ \cite[Theorem~2]{Babu}.
\end{lemma}

We need the following special case of Brescia's result on split extensions of abelian $p$-groups \cite[Theorem~7.1]{Brescia26}.

\begin{lemma}\label{lem:brord}
Let $p$ be a prime, $a,b\ge1$, $d\mid p-1$, $m=d p^b$, $s^m\equiv1\pmod{p^a}$ and $\ord_p(s)=d$.
In every ordering of a sequence of length $p^a+m-1$ over $G_{m,p^a,s}$ some nonempty subsequence has product $1$ in the induced order.
In particular $\dd(G_{m,p^a,s})=p^a+m-2$.
\end{lemma}

Let $\operatorname{rad}(n)$ be the product of the distinct prime divisors of $n$.

For the length of a product-one sequence with no decomposition into two nonempty product-one sequences we use the following result of Grynkiewicz \cite[Theorem~3.1]{Grynkiewicz}.

\begin{lemma}\label{lem:largeD}
Let $G$ be a finite group with commutator subgroup $G'$.
Let $S$ be a product-one sequence over $G$ such that $S\ne T\cdot U$ for all nonempty product-one sequences $T$ and $U$.
Then $|S|\le\dd(G)+2|G'|-1$.
\end{lemma}

The following form of the argument in \cite[Proposition~2]{Babu} will allow us to replace $n$ by a divisor.

\begin{lemma}\label{lem:lift}
Let $t\mid n$ with $t>1$.
If every sequence of length $t+m-1$ over $G_{m,t,s}$ has a nonempty product-one subsequence of length at most $t$, then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{lemma}

\begin{proof}
Let $S$ be a sequence of length $n+m-1$ and let $\psi$ be the natural homomorphism onto $G/\langle y^t\rangle\cong G_{m,t,s}$.
After $j<n/t$ disjoint nonempty subsequences of length at most $t$ have been formed, at least $n+m-1-jt\ge t+m-1$ elements remain.
Thus we can successively form $T_1\cdot\ldots\cdot T_{n/t}\mid S$ with $1\le |T_i|\le t$ and $1\in\pi(\psi(T_i))$.
For each $i$ let $z_i\in\pi(T_i)\cap\langle y^t\rangle$.
Since $\ord(y^t)=n/t$, some nonempty subsequence of $z_1\cdot\ldots\cdot z_{n/t}$ has product $1$.
Replacing each of its elements $z_i$ by the corresponding ordering of $T_i$ yields a product-one subsequence of length at most $(n/t)t=n$.
\end{proof}

The following lemma concerns insertions into an ordering whose product is in a cyclic subgroup of the ambient group.

\begin{lemma}\label{lem:cyclicinsert}
Let $L$ be cyclic of order $n$ and let $L_1\le L$ have order $b$ and index $r$.
Suppose that $1\notin\Pi_{\le n}(S)$ and that a nonempty subsequence of $S\cdot S_L^{[-1]}$ of length $l$ has an ordering with product $v\in L$ and an initial product $g$ normalizing $L_1$.
Let $p\mid b$ be prime with $|\{z\in L_1:gz=zg\}|\le b/p$, and assume $4\mid b$ if $p=2$.
If $l+(n+n/p)/2-1\le n$, then $|S_L|<(n+n/p)/2-1$.
\end{lemma}

\begin{proof}
Assume to the contrary that $|S_L|\ge(n+n/p)/2-1$.
The products of subsequences of $S_L$, including $1$, cover $L/L_1$.
Otherwise \eqref{eq:stab} yields a subgroup of $L$ of index $j\in[2,r]$ with $|S_L|\le n/j-1+j-2\le n/2-1$, since $r\le n/2$ and $S_L$ is product-one free.
A shortest subsequence with product in $v^{-1}L_1$ has length at most $r-1$, since its projection is product-one free.
Appending it to the ordering yields a product $v'\in L_1$.

Let $t=(b+b/p)/2-1$.
At least $rt$ elements of $S_L$ are still available, so projection to $L/L_1$ yields $t$ disjoint nonempty subsequences of length at most $r$ with products $z_1,\ldots,z_t\in L_1$.
These products form a product-one free sequence since $rt<n$.
Omission, insertion before the ordering and insertion just after $g$ allow independent contributions $\{1,z_i,gz_ig^{-1}\}$ on the left of $v'$, since $L_1$ is abelian.
At most $b/p-1$ of the products commute with $g$.
If the product set has trivial stabilizer, Lemma~\ref{lem:add} yields at least $1+2t-(b/p-1)=b$ products.
For a stabilizer of order $j$ with $1<j<b$, at most $j-1$ of the products $z_i$ belong to it.
Hence there are at least $t+2-j\ge b/j$ cosets, where $j+b/j\le\lfloor b/2\rfloor+2\le t+2$.
Thus the product set is $L_1$.
Cancelling $v'$ requires at most $l+r-1+rt=l+(n+n/p)/2-1\le n$ elements of $S$, a contradiction.
\end{proof}

We shall need a product in a subgroup $L$ of order $n$ for which some initial product does not belong to a prescribed proper subgroup containing $L$.

\begin{lemma}\label{lem:extline}
Let $\ord_n(s)=m$, let $d>1$ divide $m$, let $a=m/d$ and let $P=\langle x^d,y\rangle$.
Suppose that $|S|=n+m-1$, $1\notin\Pi_{\le n}(S)$ and $|S_P|\le n+a-2$.
For every subgroup $L\le P$ of order $n$ there is a nonempty $T\mid S\cdot S_L^{[-1]}$ with $|T|\le m$ having an ordering with product in $L$ and an initial product $g\notin P$.
If in addition $d=2$, $s\equiv-1\bmod4$, $m\le n/4$, $L$ is cyclic and $4\mid |L\cap N|$, then $|S_L|<3n/4-1$.
\end{lemma}

\begin{proof}
Since $|L|=n$ and $1\notin\Pi_{\le n}(S)$, we have $|S_L|\le n-1$.
Let $h=|S|-|S_P|\ge da-a+1$.
Since $h\ge d\lceil a/2\rceil$, projection to $G/P\cong C_d$ yields $j=\min\{a,\lfloor h/d\rfloor\}\ge\lceil a/2\rceil$ disjoint nonempty subsequences of length at most $d$ in $S\cdot S_P^{[-1]}$ with products in $P$.
If $j<a$, then at least $da-h\ge a-j$ elements of $S$ lie in $P\setminus L$, since $|S_L|\le n-1$ and $h\le(j+1)d-1$.
Arrange the $j$ products and $a-j$ such elements in a row with no two of the latter consecutive.
Two of the $a+1$ initial products belong to the same left coset of $L$ in $P$.
The intervening segment has product in $L$ and contains one of the $j$ products, since no single element of $P\setminus L$ belongs to $L$.
Let $T$ be the corresponding subsequence of $S$ after expanding these products.
We have $|T|\le jd+a-j\le m$ and the first element of $G\setminus P$ completes an initial product $g\notin P$.

Under the additional hypotheses the cyclic subgroup $L_1=L\cap N$ is normal in $G$, and $g=x^iy^v$ with $i$ odd.
Thus $s^i\equiv-1\bmod4$ and $|\{z\in L_1:gz=zg\}|=\gcd(|L_1|,s^i-1)\le |L_1|/2$.
Since $|T|+3n/4-1\le n$, Lemma~\ref{lem:cyclicinsert} with $p=2$ yields the bound for $|S_L|$.
\end{proof}

\section{A cyclic normal subgroup of prime order}\label{sec:prime}

The following result was proved in \cite[Theorem~1.2]{Brescia26} and is also in \cite{Yang}.
Cyclic permutations and two interchanges of disjoint pairs lead to the restrictions on the projections in Lemma~\ref{lem:form}.
We use Lemmas~\ref{lem:form}--\ref{lem:fullbound} again in Sections~\ref{sec:square}--\ref{sec:mixed}.

\begin{theorem}\label{thm:prime}
If $m\ge2$ and $\ord_q(s)=m$ for some prime divisor $q$ of $n$, then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{theorem}

In this section $n=q$ is prime, $\ord_q(s)=m\ge2$ and $\varphi\colon G\to G/N=C_m$ is the natural homomorphism.
We identify $\varphi(x)$ with $1$ modulo $m$ and the exponent of $y$ with an element of $\mathbb F_q$.
For an ordered product $y^v$ with initial product $g$, moving the initial segment to the end yields $g^{-1}y^vg=y^{vs^{\varphi(g)}}$ by \eqref{eq:mul}.
If $\varphi(U)$ is minimal zero-sum, the initial sums of lengths $0,\ldots,|U|-1$ are pairwise distinct.
Hence the cyclic permutations of any ordering of $U$ with product different from $1$ yield $|U|$ different products, as in \cite[Lemma~3.3]{WangZhao}.

\begin{lemma}\label{lem:two}
Let $T$ be product-one free with $T_N=1$, $|T|=q-1$ and $\sigma(\varphi(T))=0$.
If $T=U_1\cdot\ldots\cdot U_k$ and each $\varphi(U_i)$ is minimal zero-sum, then $k\le2$ and $|\pi(U_i)|=|U_i|$ for all $i$.
\end{lemma}

\begin{proof}
Let $A_i=\pi(U_i)$ and $A_i^*=A_i\cup\{1\}$.
Each $A_i$ contains at least $|U_i|$ elements by cyclic permutation.
Since $1\notin A_1 A_2^*\cdots A_k^*$, Lemma~\ref{lem:add} in $N$ yields
\[
 q-1\ge |A_1 A_2^*\cdots A_k^*|\ge\min\{q,|A_1|+\cdots+|A_k|\}.
\]
Thus $|A_i|=|U_i|$ for every $i$.

Assume to the contrary that $k\ge3$.
We may relabel the factors so that $a=|U_1|\le b=|U_2|\le |U_i|$ for $i\ge3$.
Then $a\ge2$ since $T_N=1$.
Let $D=\{1\}\cup(\Pi(U_1\cdot U_2)\cap N)$.
Since $A_1^* A_2^*\subseteq D$ and $1\notin D A_3 A_4^*\cdots A_k^*$, Lemma~\ref{lem:add} implies
\[
 a+b+1\le |A_1^* A_2^*|\le |D|\le q-\sum_{i=3}^k|U_i|=a+b+1\le q-2 .
\]
By Vosper's theorem in Lemma~\ref{lem:add}, the two sets $A_1^*,A_2^*$ are geometric progressions with a common ratio.
Since $1=1\cdot1$ is the unique representation of $1$ in $A_1^*A_2^*$, both progressions start at $1$ in the same direction.
Indeed, otherwise one contains the common ratio and the other contains its inverse.
Thus $A_1=\{e,\ldots,e^a\}$ and $A_2=\{e,\ldots,e^b\}$ for some $e$ of order $q$.

We obtain a further product by inserting $U_2$ into $U_1$.
In an ordering of $U_1$ with product $e^a$, some initial product $g$ satisfies $g^{-1}e^ag=e$, since the cyclic permutations exhaust $A_1$.
Let $j=\lfloor b/a\rfloor+1\le b$.
Inserting an ordering of $U_2$ with product $e^j$ immediately after $g$ yields $ge^jg^{-1}e^a=e^{a+aj}$.
Since $|U_3|\ge a$, we have $a+b<a+aj\le2a+b\le q-1$.
This contradicts $D=A_1^* A_2^*=\{1,e,\ldots,e^{a+b}\}$.
\end{proof}

When $q=m+1$, multiplication by $s$ permutes the nonzero exponents of $y$ cyclically.
We first determine what equality in the cyclic permutation bound implies for a single subsequence.

\begin{lemma}\label{lem:swap}
Suppose that $\varphi(U)$ is minimal zero-sum and nonconstant, $1\notin\pi(U)$ and $|\pi(U)|=|U|=a$.
Then $\varphi(U)=c^{[a-1]}\cdot((1-a)c)$ for some $c\in C_m$ with $\ord(c)>a$.
\end{lemma}

\begin{proof}
For an ordering $g_1,\ldots,g_a$ of $U$ let $t_i=s^{\varphi(g_i)}$ and $X=\{1,t_1,t_1t_2,\ldots,t_1\cdots t_{a-1}\}$.
If $g_1\ldots g_a=y^v$, then $vX=\{j:y^j\in\pi(U)\}$ by cyclic permutation.
Thus all such sets $X$ are multiplicative translates, so
\[
 \left(\sum_{z\in X}z\right)\left(\sum_{z\in X}z^{-1}\right)
\]
is independent of the ordering.

We show that two disjoint pairs of unequal multipliers cannot exist.
Suppose that the first four multipliers are $u,v,w,z$ with $u\ne v$ and $w\ne z$.
Interchanging the first two changes the two sums by $v-u$ and $-(v-u)/(uv)$.
Interchanging the next two changes them by $uv(z-w)$ and $-(z-w)/(uv wz)$.
These changes are independent, since the product of the first two multipliers is unchanged.
The original value plus the value after both interchanges equals the sum of the values after the two single interchanges.
Hence $(v-u)(z-w)(1+(uv wz)^{-1})=0$, so $uv wz=-1$.
For $a=4$ this contradicts $t_1\cdots t_a=1$, since $q$ is odd.
For $a\ge5$ let $h$ be any other multiplier and place it between the two pairs.
The changes from the second interchange are now multiplied by $h$ and $h^{-1}$ in the two sums.
Thus $h+(uv wz h)^{-1}=0$ and $h^2=1$.
Minimality excludes $h=1$ and also excludes another multiplier $-1$ when $h=-1$.
Interchanging $h$ with $w$ therefore still yields two pairs of unequal multipliers and forces $w=-1$, a contradiction.

For $a\ge4$ the absence of two disjoint unequal pairs implies that all but one of the multipliers coincide.
Indeed, after removing an unequal pair all remaining multipliers are equal, and at least one member of the pair must have this value.
For $a=3$, reversing the ordering replaces $X$ by $X^{-1}$.
Thus some involution $z\mapsto b/z$ permutes the three elements of $X$.
It has exactly one fixed point in $X$, since $z^2=b$ has at most two roots.
The square of this element is the product of the other two.
The ratios of consecutive members of the cyclic list $1,t_1,t_1t_2$ are $t_1,t_2,t_3$, so two of them are equal.
For $a=2$ the assertion follows from the zero sum.
Since $s$ has order $m$, the multipliers determine the projections.
The last projection is $(1-a)c$, and $\ord(c)>a$ follows from minimality and nonconstancy.
\end{proof}

\begin{lemma}\label{lem:form}
Let $T$ satisfy the hypotheses of Lemma~\ref{lem:two}.
Then either $\varphi(T)=c^{[q-1]}$ with $\ord(c)\in\{q-1,(q-1)/2\}$, or $q=m+1$, $m\ge4$ and
\begin{equation}\label{eq:exception}
 \varphi(T)=c^{[m-2]}\cdot(c+b)\cdot(c-b),
 \qquad \ord(c)=m,\qquad b\notin\{0,c,-c\}.
\end{equation}
In \eqref{eq:exception}, replacing any element of $T$ by another element with the same projection preserves product-one freeness only if the two elements are equal.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:cyclic} and~\ref{lem:two}, $q-1$ is a multiple of $m$ at most $2m$.
If $\varphi(T)$ is minimal zero-sum, it has length $m$ and is constant.
Otherwise let $T=U\cdot V$ with both projections minimal zero-sum and let $a=|U|$, $l=|V|$.
If both projections are constant, $a,l$ are proper divisors of $q-1$ with $a+l=q-1$, so $a=l=(q-1)/2$.
Their values are $c$ and $jc$ in the unique subgroup of order $a$, with $1\le j<a$.
For $j>1$, the sequence $\varphi(T)\cdot(c^{[a-j]}\cdot(jc))^{[-1]}$ is zero-sum of length greater than $a$ over this subgroup.
It splits into at least two minimal zero-sum sequences, contradicting Lemma~\ref{lem:two}.
Thus $j=1$.

Suppose that $\varphi(U)$ is nonconstant.
Then $a<m$, so $q=m+1$.
In $\mathbb F_q^\times$ the exponents of $\pi(U)$ and the negatives of the exponents of $\pi(V)$ are complementary, since the two sets are disjoint and have sizes $a,l$ by Lemma~\ref{lem:two}.
Via $s^i\mapsto i$ they correspond to complementary subsets of $C_m$.
By Lemma~\ref{lem:swap} and cyclic permutation, the former is a translate of $\{0,c,\ldots,(a-1)c\}$ with $\ord(c)>a$.
It has no nonzero period since translation by $c$ removes exactly one element, which any period must fix.
Its complement has the same periods, so $\varphi(V)$ cannot be constant, since then the corresponding set would be a coset of a subgroup of order $l\ge2$.
By Lemma~\ref{lem:swap} this complement is a translate of $\{0,c',\ldots,(l-1)c'\}$ with $\ord(c')>l$.

After interchanging $U,V$ if necessary let $a\ge l$.
Then $\ord(c)>a\ge m/2$ implies $\ord(c)=m$.
The complement is also a progression of length $l$ and difference $c$.
Translation by $c'$ removes just one element from it.
For $c'=jc$ with $1\le j<m$, translation removes $\min\{j,m-j,l\}$ elements since $l\le m/2$.
Thus $c'=\pm c$.
If $c'=-c$ and $l\ge3$, there are two disjoint pairs $c\cdot(-c)$ and a nonempty zero-sum complement, contrary to Lemma~\ref{lem:two}.
For $l=2$ we can interchange the elements of $\varphi(V)$.
Hence $c'=c$ and \eqref{eq:exception} follows with $b=ac$.

Finally, if we replace an element of $U$ as in the assertion, the exponent set of $\pi(U)$ is still determined by the unchanged set for $V$.
In a prescribed ordering the set $X$ of Lemma~\ref{lem:swap} is unchanged.
Since $X$ has no nonidentity multiplicative period, equality of the two translates $vX$ implies equality of the two products.
Cancellation in $G$ proves the assertion for $U$, and the same argument works for $V$.
\end{proof}

\begin{lemma}\label{lem:onecoset}
Let $V$ be a sequence over $G$ with $\varphi(V)=c^{[|V|]}$, $c\ne0$ and $1\notin\Pi_{\le q}(V)$.
Then $|V|\le q$, and if $|V|\ge q-1$ then $\ord(c)=q-1$.
\end{lemma}

\begin{proof}
Suppose that $|V|\ge q-1$.
Since $m\mid q-1$, any $q-1$ elements satisfy Lemma~\ref{lem:form}, whence $l=\ord(c)\in\{q-1,(q-1)/2\}$.
For $c=\varphi(x^r)$, the element $s^r$ has order $l$ modulo $q$.
By \eqref{eq:mul} and $1+s^r+\cdots+s^{(l-1)r}\equiv0\pmod q$, each element of $x^rN$ has order $l$.
Thus every multiplicity in $V$ is at most $l-1$.

We exclude $2l=q-1$.
Arrange $2l$ elements of $V$ with equal elements consecutive and pair positions $i,i+l$ for $i\in[1,l]$.
The elements of each pair are distinct, say $x^ry^{u_i}$ and $x^ry^{v_i}$.
Multiplying one element from each pair in order of increasing $i$, and the other elements in the same order of the pairs, we obtain two products $y^z,y^{b-z}$, where
\[
 z\in\sum_{i=1}^l s^{(l-i)r}\{u_i,v_i\},\qquad
 b=\sum_{i=1}^l s^{(l-i)r}(u_i+v_i)
 \quad\text{in }\mathbb F_q.
\]
By Lemma~\ref{lem:add} there are at least $l+1$ values of $z$.
None of $b,z,b-z$ can be zero.
Cyclically permuting the second product multiplies its exponent by any element of $\langle s^r\rangle$.
Thus $-z/(b-z)$ must belong to $\mathbb F_q^\times\setminus\langle s^r\rangle$ for every such $z$.
This set has size $l$, whereas the ratios are distinct since $b\ne0$, a contradiction.

Now $l=q-1$.
For any $q$ positions of $V$ let the elements be $x^ry^{b_i}$ with $i\in[1,q]$.
For every permutation $w_1,\ldots,w_q$ of $\mathbb F_q$ we have $y^{\sum_i w_i b_i}\in\Pi_{\le q-1}(V)$, since the nonzero weights are exactly the powers of $s^r$ and we may omit the position of weight zero.
Translating all weights by $t\in\mathbb F_q$ shows that $\sum_i b_i=0$, since otherwise some $t$ yields product $1$.
If $|V|\ge q+1$, comparing two sets of $q$ positions differing by one position shows that all elements of $V$ are equal, contrary to the multiplicity bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
By Lemma~\ref{lem:lift} it suffices to consider $n=q$.
Assume to the contrary that $|S|=q+m-1$ and $1\notin\Pi_{\le q}(S)$.
First we show that $\varphi(S)$ has a zero-sum subsequence of length $q-1$ but none of length $q$.
After excluding any one position we may successively form $(q-1)/m$ disjoint zero-sum subsequences of length $m$ by Lemma~\ref{lem:cyclic}, since $2m-1$ elements are available before the last extraction.
If $W\mid S$ has length $q$ and $\sigma(\varphi(W))=0$, let $W=W_1\cdot\ldots\cdot W_j$ with every $\varphi(W_i)$ minimal zero-sum.
Cyclic permutation yields $|\pi(W_i)|\ge |W_i|$, also for $|W_i|=1$.
Since $1\notin\pi(W_i)$ for each $i$, Lemma~\ref{lem:add} implies that $\pi(W_1)\prod_{i=2}^j(\{1\}\cup\pi(W_i))=N$, a contradiction.
Consequently $S_N=1$, since any element of $S_N$ could be combined with a projected zero sum of length $q-1$ avoiding its position.

We have $q=m+1$.
Indeed, for $T\mid S$ with $|T|=q-1$ and $\sigma(\varphi(T))=0$, a constant $\varphi(T)$ requires a generator of order $q-1$ by Lemma~\ref{lem:onecoset}, and the other possibility in Lemma~\ref{lem:form} also requires $m=q-1$.
For $c\in C_m$ let $R_c$ consist of the differences $\varphi(g)-c$ for all positions $g$ of $S$ with $\varphi(g)\ne c$.
If $R\mid R_c$ has length at least $m-1$ and no nonempty zero-sum subsequence of length at most $m/2$, then
\begin{equation}\label{eq:all}
 \Sigma_0(R)=C_m .
\end{equation}
In fact a proper stabilizer $H$ would satisfy $|R_H|\le |H|-1$ and $|R|-|R_H|\ge m-|H|\ge [C_m:H]-1$, contrary to \eqref{eq:stab}.

We next show that $\mathsf v_c(\varphi(S))\le m-1$ for every $c$.
Otherwise let $\mathsf v_c(\varphi(S))\ge m$, so $\ord(c)=m$ and $m-1\le |R_c|\le m$ by Lemma~\ref{lem:onecoset}.
A zero-sum subsequence of $R_c$ of length $j\in[1,m/2]$ would yield a nonconstant projected zero sum of length $m$ by adjoining $m-j$ elements with projection $c$.
By the replacement assertion of Lemma~\ref{lem:form}, all elements with projection $c$ would then be equal.
Indeed, we may include either of any two such positions in a prescribed place and use the same $m-j-1$ further positions with projection $c$.
This contradicts $1\notin\Pi_{\le m}(S)$, since these elements have order $m$.
Thus \eqref{eq:all} holds for $R=R_c$.
A subsequence with sum $-c$ has length $j$ with $2\le j\le m$, since $0\nmid\varphi(S)$.
Adjoining $m+1-j$ elements with projection $c$ yields a projected zero sum of length $q$, a contradiction.

By Lemma~\ref{lem:form} we are left with \eqref{eq:exception}, where $m-2\le\mathsf v_c(\varphi(S))\le m-1$.
Let $R=R_c\cdot(b\cdot(-b))^{[-1]}$, so $m-1\le |R|\le m$.
We verify the hypothesis of \eqref{eq:all}.
If $R$ contains a zero-sum subsequence of length $j\in[3,m/2]$, adjoining $m-j$ elements with projection $c$ yields a projected zero sum of length $m$ with maximum multiplicity at most $m-3$.
This contradicts Lemma~\ref{lem:form}.
For $j=2$ we can include also the pair $b\cdot(-b)$ and adjoin $m-4$ elements with projection $c$.
For $m\ge8$ the same contradiction follows.
For $m=6$ the four projections different from $c$ must all coincide, so $b=-b=3c$, whereas $c+b=4c$ has order $3$, contrary to \eqref{eq:exception}.
For $m=4$ both pairs of differences must equal $(2c)^{[2]}$ since $-c\nmid R_c$.
This contradicts $\mathsf v_{-c}(\varphi(S))\le m-1$.

Finally \eqref{eq:all} yields $U\mid R$ with $\sigma(U)=-c$ and $2\le |U|\le m$.
If $|U|=2$, we adjoin $b\cdot(-b)$, obtaining a subsequence of $R_c$ of length $4$ with sum $-c$.
Thus for some $j\in[3,m]$ the corresponding $j$ positions together with $m+1-j\le m-2$ positions of projection $c$ yield a zero sum of length $q$ in $\varphi(S)$, a contradiction.
\end{proof}

For later use we bound the number of elements in $G\setminus N$ when the required length is decreased from $q$ to $q-1$.

\begin{lemma}\label{lem:fullbound}
Let $m=q-1$, let $T$ be a sequence over $N$ and $V$ a sequence over $G\setminus N$.
Suppose that $1\notin\Pi_{\le m}(T\cdot V)$.
If $q=3$ or $|T|+|V|\ge6q-2$, then $|V|\le2m-1$.
\end{lemma}

\begin{proof}
Each element of $G\setminus N$ lies in one of the $q$ conjugates of $\langle x\rangle$ by \eqref{eq:mul}, since $s^i-1$ is a unit modulo $q$ for $1\le i<m$.
Each conjugate contains at most $m-1$ elements of $V$.
For $q=3$ this proves the assertion, and for $q=5$ it yields $|V|\le3q$.

We first show that $|T|\ge m-1$ for $q\ge5$.
Each multiplicity in $\varphi(V)$ is at most $q$ by Lemma~\ref{lem:onecoset}, since $q$ equal nonzero elements of $C_m$ cannot have sum zero.
For $m\ge6$ restricting each multiplicity to at most $m-3$ retains at most $2m-2$ positions.
Otherwise by Lemma~\ref{lem:cyclic} there is a zero sum of length $m$, and the corresponding subsequence of $V$ is product-one free, contrary to Lemma~\ref{lem:form}.
Thus $|V|\le q(2m-2)/(m-3)\le5q$ for $m\ge6$.
Together with the bound for $q=5$ this proves $|T|\ge q-2$.

There is no nonempty zero sum of length at most $m-2$ in $\varphi(V)$.
Otherwise a minimal such zero sum has length $l$ with $2\le l\le m-2$ and $l(m-l)\ge m$.
The $l$ proper initial sums in any ordering, including $0$, are distinct.
For each of $m-l$ elements of $T$, insertion after one of the corresponding initial products permits $l$ distinct contributions in $N\setminus\{1\}$, since $\ord_q(s)=m$.
Indeed, inserting $z$ after an initial product $g$ contributes $gzg^{-1}$ on the left.
These contributions are independent since $N$ is abelian.
Including omission permits $l+1$ choices, so Lemma~\ref{lem:add} yields all $q$ products within length $m$, a contradiction.

Assume to the contrary that $|V|\ge2m$.
By Lemma~\ref{lem:cyclic} there is a zero sum of length $m$ in $\varphi(V)$, in which some $c\in C_m$ has multiplicity at least $m-2$ by Lemma~\ref{lem:form}.
Thus $\ord(c)>m-2$ and $\ord(c)=m$.
No $jc$ with $3\le j\le m-1$ belongs to $\supp(\varphi(V))$, since adjoining $m-j$ elements equal to $c$ would yield a zero sum of length at most $m-2$.
Likewise two elements equal to $2c$ and $m-4$ elements equal to $c$ are excluded.
Thus $\mathsf v_c(\varphi(V))\ge2m-1>q$, a contradiction.
\end{proof}

\section{Actions trivial modulo every prime divisor of \texorpdfstring{$n$}{n}}\label{sec:power}

\subsection{Subgroups and element orders}

In the first three subsections we assume that $m\mid n$, $s^m\equiv1\bmod n$, $s\equiv1\bmod p$ for every prime $p\mid n$ and $s\equiv1\bmod4$ if $4\mid n$.
If $n\equiv2\bmod4$ we may use a representative of $s$ congruent to $1$ modulo $4$.
For a positive integer $k$ and $u\equiv1\pmod p$, with $u\equiv1\pmod4$ if $p=2$, we have
\begin{equation}\label{eq:val}
 v_p(1+u+\cdots+u^{k-1})=v_p(k).
\end{equation}
Indeed, for $p\nmid k$ the sum is congruent to $k$ modulo $p$.
For $k=p$ the binomial expansion of $\sum_{i=0}^{p-1}(1+(u-1))^i$ is congruent to $p$ modulo $p^2$, and the general case follows by successively splitting off sums of $p$ powers.
Consequently $\ord_n(s)=n/\gcd(n,s-1)$.

Let $f=n/m$ and $G=G_{m,n,s}$.
For $\ord_n(s)=m$ we have $f=\gcd(n,s-1)$, and we describe the subgroups of $G$ by means of the bijection
\[
 \theta:G\longrightarrow C_n\oplus C_m,\qquad
 x^iy^j\longmapsto (j,(s^i-1)/f).
\]
Indeed the second components for $i\in[0,m-1]$ are distinct by $\ord_n(s)=m$.
For $\ord_n(s)<m$ use $1+s+\cdots+s^{i-1}$ as the second component, with value zero for $i=0$.
This is well defined modulo $m$ by \eqref{eq:val} and $s^m\equiv1\bmod n$.
For $0\le i<i'<m$ the difference is $s^i(1+s+\cdots+s^{i'-i-1})$, which is nonzero modulo $m$ by \eqref{eq:val}.
For either map, $h=x^iy^j$ and $g\in G$, \eqref{eq:mul} yields
\begin{equation}\label{eq:theta}
 \theta(gh)=s^i\theta(g)+\theta(h),\qquad
 \theta(h^k)=(1+s^i+\cdots+s^{(k-1)i})\theta(h).
\end{equation}
By \eqref{eq:val}, $\ord(h)=\ord(\theta(h))$ and $\theta(\langle h\rangle)=\langle\theta(h)\rangle$.
For $H\le G$ the set $\theta(H)$ is closed under integer multiples and hence under addition by \eqref{eq:theta}, since multiplication by $s^i$ is invertible.
Conversely, the inverse image of any subgroup of $C_n\oplus C_m$ is closed under multiplication and is a subgroup of $G$.

\begin{lemma}\label{lem:powerD}
If $H\le G$ and $\theta(H)\cong C_u\oplus C_v$ with $u\mid v$, then $\dd(H)\le u+v-2$.
\end{lemma}

\begin{proof}
We proceed by induction on $u$.
For $u=1$ the group $H$ is cyclic of order $v$.
Let $u>1$, let $p\mid u$ be prime and let $H_1=\theta^{-1}(p\theta(H))$.
By \eqref{eq:theta} and $s\equiv1\pmod p$, reduction of $\theta$ modulo $p\theta(H)$ on $H$ is a homomorphism onto $C_p^2$ with kernel $H_1$.

Let $S$ be a sequence of length $u+v-1$ over $H$.
By Lemma~\ref{lem:cyclic} we can successively form $(u+v)/p-2$ disjoint nonempty subsequences of length at most $p$ with products in $H_1$.
If this number is positive, before the last of these subsequences at least $3p-1$ elements are available.
There are still at least $2p-1$ elements, so we obtain one more nonempty subsequence with product in $H_1$ by $\dd(C_p^2)=2p-2$.
Since $\theta(H_1)\cong C_{u/p}\oplus C_{v/p}$, the induction hypothesis yields a nonempty product-one subsequence of the $(u+v)/p-1$ products and hence of $S$.
\end{proof}

In the rest of this subsection and the next two we assume $\ord_n(s)=m$.
An element has order $n$ if and only if the first component under $\theta$ is relatively prime to $n$, since $\operatorname{rad}(n)\mid f$.
For $H\le G$ containing an element of order $n$ let $|H|=nc$.
Then $c\mid m$ and there exists an integer $r$ such that $\theta(H)=\langle(1,r)\rangle\oplus\langle(0,m/c)\rangle$.
Indeed, the first projection is onto and its kernel has order $c$.
For $g\in H$ let $(a_g,b_g)\in C_n\oplus C_c$ be determined by $\theta(g)=(a_g,ra_g+(m/c)b_g)$.
For $g,h\in H$ it follows from \eqref{eq:mul} that
\begin{equation}\label{eq:det}
 gh=hg\,y^{(n/c)(a_g b_h-a_h b_g)}.
\end{equation}
In particular $[H,H]\le\langle y^{n/c}\rangle$.
Equality follows by using $g,h$ with $(a_g,b_g)=(1,0)$ and $(a_h,b_h)=(0,1)$ for $c>1$.
Thus $B=[H,H]$ has order $c$.
For every prime $p\mid c$ we have $\theta(B)\subseteq p\theta(H)$, since $y^{n/c}$ corresponds to $(a_g,b_g)=(n/c,-rf)$.
The homomorphism $\lambda:H\to C_p^2$ induced by $(a_g,b_g)$ modulo $p$ is onto and $B\le\ker\lambda$.
Let $\theta(u)=(1,r)$ and $\theta(v)=(0,m/c)$.
Then $\langle u,v\rangle=H$, since $\theta(\langle u,v\rangle)$ is a subgroup containing both elements in the decomposition of $\theta(H)$.
For $c>1$ the abelian group $H/B$ therefore has rank two and order $n$, as it maps onto $C_p^2$ for any prime $p\mid c$.
For $\ord(g)=n$ the centralizer of $g$ in $H$ is precisely $\langle g\rangle$, since \eqref{eq:det} determines $b_h$ uniquely for each $a_h$ when $hg=gh$.

\subsection{The case \texorpdfstring{$m\le n/12$}{m at most n/12}}

The estimate for cyclic subgroups below will also be used when $n$ is a prime power.

\begin{lemma}\label{lem:line}
Let $H$ be as in \eqref{eq:det}, $c>1$, and let $S$ be a sequence over $H$ with $|S|=n+c-1$ and $1\notin\Pi_{\le n}(S)$.
For each cyclic subgroup $L$ of order $n$ in $H$ there is a prime $p\mid c$ such that $|S_L|<(n+n/p)/2-1$.
\end{lemma}

\begin{proof}
Let $L=\langle u\rangle$.
Since $|S_L|\le n-1$, at least $c$ elements of $S$ are in $H\setminus L$.
Among the $c+1$ initial products of $c$ such elements two belong to the same left coset of $L$.
Let $g$ be the first element of the intervening segment, whose product belongs to $L$.

By \eqref{eq:det}, $(gu)^{-1}ug$ has order $pr$ for a prime $p$ and a divisor $r$ of $c/p$, since $g\notin L$.
By \eqref{eq:theta} the determinant for $g,u^r$ is that for $g,u$ multiplied by a geometric sum whose greatest common divisor with $c$ is $r$, by \eqref{eq:val}.
Thus $(gu^r)^{-1}u^rg$ has order $p$ and belongs to $\langle y^{n/p}\rangle$.
We have $\langle y^{n/p}\rangle\le\langle u^r\rangle$.
Indeed the first component of $\theta(u)$ is a unit modulo $n$ and $m\mid n/p$, so $(n/p,0)$ belongs to $\langle r\theta(u)\rangle$.
Therefore $g$ normalizes $L_1=\langle u^r\rangle$ and centralizes at most $|L_1|/p$ elements of it.
Since $n/c\ge p$ and $4\mid n/c$ for $p=2$, we have $c\le(n-n/p)/2$.
Lemma~\ref{lem:cyclicinsert} with $L_1=\langle u^r\rangle$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:positivecount}
Suppose that $m\le n/12$ and $1\notin\Pi_{\le n}(S)$.
Let $t\ge 2n/3$ and suppose that $|S_L|<t$ for every cyclic subgroup $L$ of order $n$ in $G$.
Let $b=3$ if $m$ is odd and $b=4$ if $m$ is even.
Then $|S|<t+b(m-1)$.
\end{lemma}

\begin{proof}
Assume to the contrary that $|S|\ge t+b(m-1)$.
Among the subgroups $H$ containing an element of order $n$ and satisfying $|S_H|\ge t+b(c-1)$, where $|H|=nc$, let $H$ have smallest order.
Such a subgroup exists since $G$ is one of them.
By hypothesis $c>1$.
Let $B=[H,H]$ and $A=H/B$ as in \eqref{eq:det}.

For each proper subgroup $J$ of $H$ let $i=[H:J]$.
If $J$ contains an element of order $n$, then $i\mid c$ and minimality yields
\begin{equation}\label{eq:positiveres}
 |S_H|-|S_J|>b(c-c/i)\ge2c+i-3 .
\end{equation}
For $i\ge3$ the last inequality follows from $(i-3)(c/i-1)\ge0$, and for $i=2$ we have $b=4$.
If $J$ has no element of order $n$, then $\theta(J)\cong C_u\oplus C_v$ with $u\mid v$, $uv=nc/i$ and $v\le n/2$.
Since $(n/2-u)(n/2-v)\ge0$, Lemma~\ref{lem:powerD} yields
\begin{equation}\label{eq:positivenon}
 |S_J|\le u+v-2\le n/2+2c/i-2,
\end{equation}
where $n/2+2c/i-1<n$.

We construct $U\mid S_H$ of length at most $2c-2$ such that $\pi(U)$ is a coset of $B$.
Initially $U=1$.
While $|\pi(U)|<c$, let $D=\{v\in B:\pi(U)v=\pi(U)\}$.
The set $\pi(U)$ lies in one coset of $B$, so $D<B$, and $D$ is normal since $B$ is cyclic.
The sequence $S_H\cdot U^{[-1]}$ cannot be over a proper subgroup $J$ of $H$ while $|U|\le2c-2$.
Indeed, if $J$ contains an element of order $n$, then \eqref{eq:positiveres} implies $|S_H|-|S_J|>2c-2$.
Otherwise $|S_J|\le n/2+c-2< t+c-1\le |S_H|-|U|$ by \eqref{eq:positivenon}.
Hence $\langle\supp(S_H\cdot U^{[-1]})\rangle=H$.
Thus two of them, say $g,h$, do not commute modulo $D$, for otherwise $B\le D$.
The sets $\pi(U)gh$ and $\pi(U)hg$ are different.
Consequently adjoining $g\cdot h$ to $U$ increases the number of products, and at most $c-1$ pairs are required.

Let $V$ consist of all elements of $S_H\cdot U^{[-1]}$ not belonging to $B$.
Since $|S_B|\le c-1$, we have $|V|\ge t\ge2n/3$.
Let bars denote reduction modulo $B$.
We claim that $\Sigma_0(\bar V)=A$.
Otherwise let $J/B$ be its stabilizer of index $i>1$.
By \eqref{eq:stab}, $|V|-|V_J|\le i-2$, so $J$ has no element of order $n$ by \eqref{eq:positiveres}.
For $2\le i\le2c$, \eqref{eq:positivenon} yields $|V|\le n/2+2c/i+i-4\le n/2+2c-3<2n/3$.
For $2c\le i\le n/2$, $|S_J|\le |J|-1$ since $|J|=nc/i\le n/2$.
Thus $|V|\le nc/i+i-3\le n/2+2c-3$, also a contradiction.

For $i=n$ the stabilizer is trivial, contrary to Lemma~\ref{lem:period}(1).

The group $A$ has rank two and order $n$.
By Lemma~\ref{lem:cyclic}, $\dd(A)\le n/2$, since $u+n/u-2\le n/2$ for $2\le u\le n/2$.
A shortest subsequence of $\bar V$ with sum inverse to the coset $\pi(U)$ has length at most $\dd(A)$.
Together with the nonempty $U$ this yields a product-one subsequence of length at most $2c-2+n/2\le n$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:positive}
If $m\le n/12$, every sequence of length $n+m-1$ over $G$ has a nonempty product-one subsequence of length at most $n$.
\end{proposition}

\begin{proof}
For $m=1$ the assertion follows from Lemma~\ref{lem:cyclic}.
Suppose that $m>1$, $|S|=n+m-1$ and $1\notin\Pi_{\le n}(S)$.
By Lemma~\ref{lem:line} with $H=G$ we have $|S_L|<3n/4$ for every cyclic $L$ of order $n$.
Lemma~\ref{lem:positivecount} now yields $|S|<3n/4+4(m-1)\le n+m-1$, a contradiction.
\end{proof}

\subsection{Pairs in subgroups of prime power order}

Let $m>1$ and $n=pk$ be powers of the same prime $p$.
Let $H\le G$ contain an element of order $n$, $|H|=nc$ and $c\ge1$.
Thus $c\mid k$, and $c\le k/2$ for $p=2$.
For $c>1$ let $B=[H,H]$ and $\lambda:H\to C_p^2$ be as in \eqref{eq:det}.
For $J\le H$ and a sequence $V$ over $H$ let $i_J=[H:J]$ and $\nu_J(V)=|V|-|V_J|$.

We need the following result also for $S_H$ in Section~\ref{sec:high}, where $|S_H|$ may be less than $n+c-1$.

\begin{lemma}\label{lem:reserve}
Let $c>1$ and let $S$ be a sequence over $H$ such that
\[
 |S|-2c+2\ge
 \begin{cases}
 n-c+1 &\text{if }p=2,\\
 2k &\text{if }p=3,\\
 \max\{3(k-2),(n+1)/2\} &\text{if }p\ge5 .
 \end{cases}
\]
Suppose that $\nu_J(S)\ge c-c/i_J+1$ for every $J<H$ containing an element of order $n$ with $i_J<c$, and
\begin{equation}\label{eq:line}
 \nu_L(S)>c-2+[H:LB]\qquad\text{for every cyclic }L\le H\text{ of order }n.
\end{equation}
Then $1\in\Pi_{\le n}(S)$.
\end{lemma}

\begin{proof}
Assume to the contrary that $1\notin\Pi_{\le n}(S)$.
If $J\le H$ has no element of order $n$, then $\theta(J)\cong C_u\oplus C_v$ with $u\mid v$, $uv=nc/i_J$ and $v\le k$.
Thus $(k-u)(k-v)\ge0$ yields $u+v\le k+pc/i_J\le k+c\le n$.
Lemma~\ref{lem:powerD} implies
\begin{equation}\label{eq:nonunit}
 |S_J|\le k+pc/i_J-2 .
\end{equation}
If $J$ contains an element of order $n$, then $i_J\mid c$ and at most $k+c/i_J-2$ elements of $S_J$ have smaller order, by \eqref{eq:nonunit} for the kernel in $J$ of the first component modulo $p$.
Two subgroups containing a common element of order $n$ are comparable, since under $\theta$ both are sums of the cyclic subgroup corresponding to this element and subgroups of the cyclic kernel of the first projection.

Let $\mathcal H=\{J:B<J<H\}$.
For $J\in\mathcal H$ with no element of order $n$ we have
\begin{equation}\label{eq:reserveaux}
 |S_J|+i_J\le |S|-2c+3
\end{equation}
except possibly when $n=4c$ and $i_J=2c$.
Indeed for $i_J\le c$ the left side is at most $k+p+c-2$ by \eqref{eq:nonunit} and $i_J+pc/i_J\le p+c$.
This suffices since $|S|-2c+2\ge k+c+p-3$ by hypothesis and $k\ge c\ge p$.
For $p\ge5$ we have $(n+1)/2\ge2k+p-3$ since $(p-4)k\ge2p-7$.
If $i_J>c$, then $i_J,|J|\ge pc$ since both are powers of $p$ greater than $|B|=c$.
Thus $i_J,|J|\le k$ by $i_J\cdot|J|=nc$.
Since $|J|$ elements of $J$ yield two equal initial products, $|S_J|+i_J\le |J|-1+i_J\le2k-1$.
For $p=2$ one of $i_J,|J|$ is at most $k/2$ unless both equal $k$, and $|S|-2c+2\ge n-c+1\ge3k/2+1$.
If both equal $k$ and $p=2$, then $k^2=2kc$, so $n=4c$ and $i_J=2c$.

Let $z=|S_B|\le c-1$, $t=c/p-1$ and $l=\max\{t,c-1-z\}$.
We form $l$ disjoint pairs in $S\cdot S_B^{[-1]}$, each either noncommuting or with product in $B$, including $t$ pairs with independent projections under $\lambda$.
For the remaining sequence $R$ we require
\begin{equation}\label{eq:powerreserve}
 \nu_J(R)\ge i_J-1\qquad(J\in\mathcal H).
\end{equation}
First we form the $t$ pairs with independent projections.
After $j\le t$ pairs let $V$ consist of all remaining elements of $S$, including $S_B$.
We maintain $\nu_J(V)\ge i_J-1+t-j$ for all $J\in\mathcal H$.
For $J$ without an element of order $n$ this holds strictly by \eqref{eq:reserveaux}, since $\nu_J(V)\ge i_J+2c-3-2j$.
In the exception $n=4c$, $i_J=2c$, we have $|S_J|\le2c-1$ and $\nu_J(V)\ge3c-2j$.
For $J$ with an element of order $n$ and $i_J=c$, strict inequality follows from \eqref{eq:line} since $J$ is cyclic and contains $B$.
For $i_J<c$ and $J$ containing such an element the initial bound follows from the hypothesis and $i_J+c/i_J\le p+c/p\le c-c/p+3$, since $c\ge p^2$.

Suppose $j<t$.
Two subgroups with equality must be comparable.
Otherwise their intersection has no element of order $n$ and has index at least $p^2$, but contains at least
\[
 |S|-2j-2(c/p-1+t-j)\ge k+3c-4c/p+p-1>k+c/p-2
\]
elements of $V$, contrary to \eqref{eq:nonunit}.
Let $J_0$ be the smallest subgroup with equality, or $H$ if there is none.
There is an element $u\mid V_{J_0}$ of order $n$, since the same lower bound exceeds $k+c-2$.
The inverse image of $\langle\lambda(u)\rangle$ under $\lambda$ has index $p$ and belongs to $\mathcal H$.
Hence some $g\mid V$ has projection independent of $\lambda(u)$.
Removing $u\cdot g$ reduces $\nu_J$ by at most one for subgroups with equality and by at most two otherwise, as required.
Neither element lies in $B$, and removing $S_B$ after the $t$ pairs does not alter any $\nu_J$ for $J\in\mathcal H$.

Now suppose that $j$ pairs satisfy \eqref{eq:powerreserve} for the remaining sequence $V$ in $S\cdot S_B^{[-1]}$, where $t\le j<l$.
Since $j\le c-2-z$, we have $|V|\ge |S|-2c+4$.
We consider all $J\in\mathcal H$ with $\nu_J(V)\le i_J$.
By \eqref{eq:reserveaux} each contains an element of order $n$ unless $n=4c$ and $i_J=2c$.
These subgroups are closed under intersection.
Indeed, for two incomparable ones $J,J'$ let $I=J\cap J'$.
Then
\[
 \nu_I(V)\le i_J+i_{J'}\le p\max\{i_J,i_{J'}\}\le[H:I].
\]
If $I=B$, then $V_B=1$ implies $|V|\le i_J+i_{J'}$.
Since $|V|\ge k+c+p-1$ and $|V|\ge n-c+3$ for $p=2$, this requires $n=4c$ and $i_J=i_{J'}=2c$.
In this case both subgroups have order $2c$ and lie in the kernel of the first component modulo $2$.
Their product is a subgroup of order $4c$ since $H/B$ is abelian.
By \eqref{eq:nonunit}, $|S_{JJ'}|\le2c$, whereas $|V_J|+|V_{J'}|\ge2c+6$ and $V_I=1$, a contradiction.

Let $J_0$ be the smallest of these subgroups, or $H$ if there are none, and let $i=[H:J_0]$.
Removing two elements of $V_{J_0}$ preserves \eqref{eq:powerreserve}, since every $J$ with $\nu_J(V)\le i_J$ contains $J_0$.
If $i=2c$ and $n=4c$, then $|V_{J_0}|\ge c+3$ and any two have product in $B$ since $[J_0:B]=2$.
Otherwise $V_{J_0}$ contains two elements $u,v$ of order $n$, since $|V_{J_0}|\ge k+c+p-1-i$, at most $k+c/i-2$ have smaller order and $i+c/i\le c+1$.
If some element of $V_{J_0}$ does not commute with $u$, it forms the next pair with $u$.
Otherwise $V_{J_0}$ is over $L=\langle u\rangle=\langle v\rangle$ by \eqref{eq:det}.
Some earlier pair $g\cdot h$ has both elements in $H\setminus L$, since otherwise
\[
 \nu_L(S)\le z+j+\nu_{J_0}(V)\le c-2+i\le c-2+[H:LB],
\]
contrary to \eqref{eq:line}.
We replace $g\cdot h$ by $u\cdot g$ and $v\cdot h$.
Both are noncommuting pairs, and if $\lambda(g),\lambda(h)$ are independent, at least one new pair has independent projections since $\langle\lambda(u)\rangle=\langle\lambda(v)\rangle$.
This completes the construction.

We show that the $l$ pairs together with $S_B$ allow all products in one coset of $B$.
For each noncommuting pair we allow the two orders, and for each commuting pair we allow its product or $1$ by omission.
For $w\mid S_B$ we allow $w$ or $1$.
In each case the two choices are distinct since $1\notin\Pi_{\le n}(S)$.
They have the form $a,ab$ with $1\ne b\in B$, where $b$ has order $c$ for the $t$ pairs with independent projections by \eqref{eq:det}.
Multiplying the $l+z$ sets in one order and moving each $b$ to the right conjugates it by the product of the subsequent elements $a$.
Thus, up to translation, we obtain a product of $l+z\ge c-1$ two-element sets in $B$ containing $1$, of which at least $t$ contain a generator of $B$.
If its stabilizer is trivial, Lemma~\ref{lem:add} yields at least $1+l+z\ge c$ elements.
If the stabilizer is nontrivial of index $j$, then $j\le c/p$ and the $t$ generators ensure at least $1+t=c/p\ge j$ cosets.
Thus all elements of a coset of $B$ are attainable.

It remains to prove $\Sigma_0(\bar R)=A$, where $A=H/B$ and bars denote reduction modulo $B$.
We have $R_B=1$ and $|R|=|S|-2l-z\ge |S|-2c+2$, since $2t+z\le2c-2$.
By \eqref{eq:powerreserve} and \eqref{eq:stab}, $\Sigma_0(\bar R)$ has either trivial stabilizer or stabilizer $A$.
Since $A$ has rank two and order $n$, $\exp(A)\le k$.
Lemma~\ref{lem:period}(1) for $p\le3$ and Lemma~\ref{lem:period}(2) for $p\ge5$ exclude the trivial stabilizer.
Thus $\Sigma_0(\bar R)=A$.

For $A\cong C_u\oplus C_v$ with $u\mid v$, we have $u+v\le k+p$ by $(k-u)(k-v)\ge0$.
A shortest nonempty subsequence of $\bar R$ cancelling the attainable coset has length at most $k+p-1$ by Lemma~\ref{lem:cyclic}, since it is zero-sum free for a nonzero target and $|R|\ge k+p-1$ for the zero target.
This yields a product-one subsequence of length at most $2c-2+k+p-1\le n$, since $n-k\ge2c+p-3$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:power}
Let $H\le G$ contain an element of order $n$ and let $|H|=nc$.
Every sequence of length $n+c-1$ over $H$ has a nonempty product-one subsequence of length at most $n$.
\end{proposition}

\begin{proof}
The case $c=1$ follows from $H\cong C_n$.
For $c>1$ assume to the contrary that $|S|=n+c-1$ and $1\notin\Pi_{\le n}(S)$.
By induction on $c$, $|S_J|\le n+c/i_J-2$ for each proper subgroup $J$ containing an element of order $n$.
For cyclic $L$ of order $n$, Lemma~\ref{lem:line} yields $\nu_L(S)\ge2c+1$ since $n-k\ge2c$.
Thus $|S|-2c+2=n-c+1$ and $c\le k$ imply $1\in\Pi_{\le n}(S)$ by Lemma~\ref{lem:reserve}, a contradiction.
\end{proof}

\subsection{The case \texorpdfstring{$s\equiv-1\bmod4$}{s congruent to -1 modulo 4} for powers of two}

Let $n$ and $m$ be powers of $2$, $m\ge4$, $\ord_n(s)=m$ and $s\equiv-1\pmod4$.
Then $m\le n/4$, since $s^2\equiv1\pmod8$ and each squaring increases the power of $2$ dividing $s^{2^j}-1$.
Let $c=m/2$, $G=G_{m,n,s}$, $P=\langle x^2,y\rangle$ and $B=\langle y^2\rangle$.
We have $P\cong G_{c,n,s^2}$, so Lemma~\ref{lem:powerD} and Proposition~\ref{prop:power} hold for the subgroups of $P$.
The quotient $G/B\cong C_m\oplus C_2$ is abelian.

\begin{proposition}\label{prop:negative}
Every sequence of length $n+m-1$ over $G$ has a nonempty product-one subsequence of length at most $n$.
\end{proposition}

\begin{proof}
Assume to the contrary that $|S|=n+m-1$ and $1\notin\Pi_{\le n}(S)$.
By Proposition~\ref{prop:power}, $|S_P|\le n+c-2$ and $h=|S|-|S_P|\ge c+1$.

We first bound the numbers of elements in the two cyclic subgroups $L_1=N$ and $L_2=\langle x^c y\rangle$.
Since $s^c\equiv1\pmod4$ and $\ord_n(s^c)=2$, we have $s^c\equiv1+n/2\pmod n$ by \eqref{eq:val}.
Thus $(x^c y)^2=y^{2+n/2}$ and $\langle(x^c y)^2\rangle=B$.
It follows that $L_1,L_2\le P$ are cyclic of order $n$, with $L_1\cap L_2=B$.
Since $n\ge16$, we have $4\mid |L_i\cap N|$ for $i=1,2$.
Lemma~\ref{lem:extline} with $d=2$ and $a=c$ yields $|S_{L_i}|\le3n/4-2$.

We next count the elements of $S_P$ with odd exponent of $y$.
Let $K=\langle x^2,y^4\rangle$, $k=|S_K|$, and let $W$ and $Y$ consist of the elements $x^iy^j$ of $S_P$ with $j\equiv2\pmod4$ and $j$ odd, in that order.
Let $w=|W|$ and $e=|Y|$.
Then $h+k+w+e=n+m-1$.
The group $K$ corresponds to $C_{n/4}\oplus C_c$ under $\theta$ for $P$.
By Lemma~\ref{lem:powerD}, $\dd(K)\le n/4+c-2$.
Each element of $S_K$ and each pair from $W$ has product in $K$.
For $x^iy^j,x^{i'}y^{j'}\in G\setminus P$ with $j\equiv j'\pmod4$, the product belongs to $K$ since $s^{i'}\equiv-1\pmod4$.
Pairing within each of these four residue classes and within $W$ as far as possible, let $r$ be the number of unpaired elements in these five sets.
Since $2(n/4+c-1)\le n$, we have
\[
 k+(h+w-r)/2\le n/4+c-2,\qquad e\ge n/2+3+k-r.
\]
Let $a=\min\{w,n/4-1\}$ and $b=n/2-1-a$.
Since $r\le4+\min\{1,w\}$, we have $e\ge b$, with equality only if $k=0$, $w\le1$ and all four classes in $G\setminus P$ have odd size.
Let $g\mid S\cdot S_P^{[-1]}$.
For $e=b$ both parities of $j$ are still represented among the remaining $x^iy^j$ in $G\setminus P$.

We form a subsequence $U=g\cdot W_1\cdot Y_1$ with $W_1\mid W$, $Y_1\mid Y$, $|W_1|=a$ and $|Y_1|=b$ such that $R=S\cdot U^{[-1]}$ satisfies
\begin{equation}\label{eq:negR}
 |R_B|\le n/4,\qquad |R_{L_1}|\le n/2,\qquad |R_{L_2}|\le n/2.
\end{equation}
Let $W_1$ contain $\min\{a,|W_B|\}$ elements of $W_B$.
Then $b_0=|S_B|-|(W_1)_B|\le n/4$, since $|S_B|\le n/2-1$ and $|S_{\langle y^4\rangle}|\le n/4-1$.
For $j\in\{1,2\}$ let $e_j=|Y_{L_j}|$.
Each $L_j\setminus B$ consists of elements of $P$ with odd exponent of $y$.
We need at least $\max\{0,e_j+b_0-n/2\}$ elements of $Y_{L_j}$ in $Y_1$.
Each of these numbers is at most $n/4-2\le b$ by $|S_{L_i}|\le3n/4-2$.
If both are positive, their sum is at most
\[
 e+2b_0-n\le m-1-h+b_0-a\le c-2+n/4-a\le b,
\]
where $e+b_0+a+h\le |S|$ and $h\ge c+1$ were used.
Since $Y_{L_1}$ and $Y_{L_2}$ are disjoint and $e\ge b$, such a $Y_1$ exists.

We claim that $\pi(U)$ is a coset of $B$.
Starting with $g$, adjoin the elements of $W_1$ and then of $Y_1$, each on the left or on the right.
At any stage the products have the form $x^u y^v$ for the same odd $u$.
If $D\subseteq C_n$ is the set of possible $v$ and the next element is $x^iy^j$, the new exponents form the set
\[
 (D+js^u)\cup(s^iD+j)=js^u+\big(D\cup\tau(D)\big),
 \qquad \tau(v)=s^iv+j(1-s^u).
\]
Let $d=4$ for an element of $W_1$ and $d=2$ for an element of $Y_1$.
Since $i$ is even, $s^i\equiv1\pmod8$, and $j(1-s^u)$ is divisible by $d$ but not by $2d$.
Thus $\tau$ permutes each residue class modulo $d$ in a single cycle of length $n/d$.
Indeed, $\tau^l(v)-v=(\tau(v)-v)(1+s^i+\cdots+s^{(l-1)i})$, so \eqref{eq:val} shows that $\tau^l(v)=v$ precisely when $n/d\mid l$.
The set $D$ is contained in one residue class modulo $d$, first modulo $4$ and then modulo $2$.
Therefore $|D\cup\tau(D)|\ge\min\{n/d,|D|+1\}$.
Since $a\le n/4-1$ and $a+b=n/2-1$, the final set has size $n/2$, proving the claim.

Finally let $A=G/B$ and let bars denote reduction modulo $B$.
We prove that $\Sigma_0(\bar R)=A$.
Otherwise let $J/B$ be its stabilizer and $i=[G:J]>1$.
By \eqref{eq:stab}, $|R_J|\ge n/2+m+1-i$ since $|R|=n/2+m-1$.
If $J$ contains an element of $G\setminus P$, its projection onto $G/N$ is onto, so $i=2$.
Then $R$ is over $J$, whereas $J/B$ is the graph of a homomorphism $C_m\to C_2$.
For $e>b$ the sequence $R$ contains an element with even exponent of $x$ and odd exponent of $y$.
For $e=b$ it contains elements with odd exponent of $x$ and both parities of the exponent of $y$.
Neither is possible in such a graph.
Hence $J\le P$ and $i\ge h+1\ge c+2$, since $R$ contains $h-1$ elements in $G\setminus P$.
Thus $i=m$ or $2m$.
For $i=2m$ we have $J=B$ and $|R_B|\ge n/2-m+1>n/4$, contrary to \eqref{eq:negR}.
For $i=m$ the subgroup $J/B$ has order $2$, so $J=L_1,L_2$ or $\langle x^c,y^2\rangle$.
The last subgroup is isomorphic to $C_2\oplus C_{n/2}$ and hence contains at most $n/2$ elements of $S$ by Lemma~\ref{lem:cyclic}.
Together with \eqref{eq:negR} this contradicts $|R_J|\ge n/2+1$.

A shortest subsequence of $\bar R$ with sum inverse to the coset $\pi(U)$ is zero-sum free and has length at most $\dd(A)=m$ by Lemma~\ref{lem:cyclic}.
Thus $1\in\Pi_{\le n}(S)$ since $|U|+m=n/2+m\le n$, a contradiction.
\end{proof}

\subsection{Prime power complements and composite kernels}

\begin{theorem}\label{thm:power}
Let $\ord_n(s)=m$ and let $m$ be a prime power.
Then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{theorem}
\begin{proof}
Let $m$ be a power of $p$.
Since $m=\lcm_{q^a\parallel n}\ord_{q^a}(s)$ over primes $q\mid n$, some $q^a\mid n$ satisfies $\ord_{q^a}(s)=m$.
If $q\ne p$, then $\ord_q(s)=m$ since the kernel of reduction modulo $q$ is a $q$-group, so Theorem~\ref{thm:prime} suffices.
For $q=p$ we may assume $n=p^a$ by Lemma~\ref{lem:lift} and $m>2$ by Lemma~\ref{lem:primecomp}.
For odd $p$, $\ord_p(s)\mid\gcd(p-1,m)=1$.
Proposition~\ref{prop:power} with $H=G$ proves the assertion for odd $p$ and for $p=2$ with $s\equiv1\pmod4$.
For $p=2$ and $s\equiv-1\pmod4$ the assertion follows from Proposition~\ref{prop:negative}.
\end{proof}

Lemma~\ref{lem:fourfactor} excludes $v_2(n)=2$ for a counterexample of minimum order to Theorem~\ref{thm:main}.

\begin{lemma}\label{thm:nil}
Let $\ord_n(s)=m$, $s\equiv1\bmod\operatorname{rad}(n)$ and $v_2(n)\ne2$.
Suppose that $n$ has at least two distinct prime divisors and $p^2\mid n$ for every prime $p\mid n$.
Then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{lemma}

\begin{proof}
Assume that $|S|=n+m-1$ and $1\notin\Pi_{\le n}(S)$.

If $n$ is odd or $s\equiv1\bmod4$, then $n/m=\gcd(n,s-1)\ge12$.
Indeed for odd $n$ the product of two distinct odd primes is at least $15$, and for even $n$ the common divisor is divisible by $4$ and an odd prime.
This contradicts Proposition~\ref{prop:positive}.

Thus $n=2^e t$ with $t>1$ odd, $e\ge3$ and $s\equiv-1\bmod4$.
Since $\ord_t(s)=t/\gcd(t,s-1)\le t/3$ is odd and $\ord_{2^e}(s)\mid2^{e-2}$, we have $m\le n/12$ and $a=m/2\mid k=n/4$.
Let $P=\langle x^2,y\rangle$ and $K=\langle x^2,y^4\rangle$.
Since $P\cong G_{a,n,s^2}$ with $\ord_n(s^2)=a$, Proposition~\ref{prop:positive} yields $|S_P|\le n+a-2$.

For every cyclic $L\le P$ of order $n$ we have $[L:L\cap N]\mid a$ and $4\mid n/a$, whence $4\mid |L\cap N|$.
Lemma~\ref{lem:extline} with $d=2$ yields $|S_L|<3n/4-1$.
By Lemma~\ref{lem:positivecount} in $P$, $|S_P|<3n/4-1+4(a-1)\le n-m$ since $6a\le n/4$.

At least $2m$ elements of $S$ thus project to the four involutions in $(G/K)\setminus(P/K)$, where $G/K\cong G_{2,4,-1}$.
At most four elements are unpaired after pairing equal projections, so we can form $2(a-1)$ disjoint pairs with products in $K$.
After these pairs $4(k-a+1)+2a-1$ positions remain, so Lemma~\ref{lem:primecomp} yields $k-a+1$ further disjoint nonempty subsequences of length at most four with products in $K$.
Lemma~\ref{lem:powerD} in $K$ yields $\dd(K)\le k+a-2$, since $a\mid k$, $s^2\equiv1\bmod4$ and $s^2\equiv1\bmod\operatorname{rad}(k)$.
Some nonempty subsequence of the $k+a-1$ products is product-one.
All these products together require at most $4(a-1)+4(k-a+1)=n$ elements of $S$, a contradiction.
\end{proof}

\section{A cyclic normal subgroup of prime square order}\label{sec:square}

\begin{theorem}\label{thm:square}
If $p$ is a prime, $\ord_n(s)=m$ and $\ord_{p^2}(s)=m$ for $p^2\mid n$, then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{theorem}

By Lemma~\ref{lem:lift} we may assume $n=p^2$.
Theorem~\ref{thm:prime} and Lemma~\ref{lem:primecomp} settle the cases $\ord_p(s)=m$ and $m$ prime.
Thus $p$ is odd, $d=\ord_p(s)>1$, $d\mid p-1$ and $m=pd$, since the kernel of reduction of the units modulo $p^2$ to those modulo $p$ has order $p$.
Throughout this section we assume to the contrary that $G=G_{pd,p^2,s}$ and
\begin{equation}\label{eq:sqavoid}
 |S|=p^2+pd-1,\qquad 1\notin\Pi_{\le p^2}(S).
\end{equation}

Let $P=\langle x^d,y\rangle$, $K=\langle x^d,y^p\rangle$, $U=\langle y^p\rangle$ and let $\psi:G\to Q=G_{d,p,s}$ be reduction modulo $d,p$.
Then $K=\ker\psi\cong C_p^2$, since $s^d\equiv1+tp\pmod{p^2}$ for some $t$ with $p\nmid t$.
We identify $x^{di}y^{pj}\in K$ with $(i,j)\in C_p^2$.
For $g=x^u y^v$ conjugation on $K$ is
\begin{equation}\label{eq:sqaffine}
 g(i,j)g^{-1}=(i,s^{-u}(j+tiv)).
\end{equation}
Thus $Q$ acts faithfully on the points $(1,z)$, $z\in C_p$, by the affine permutations $z\mapsto s^{-u}(z+tv)$.
The nonidentity elements of $\psi(P)$ act by nonzero translations.
Each element of $Q\setminus\psi(P)$ fixes precisely one point $c\in C_p$.
Let $H_c$ be the inverse image in $G$ of the stabilizer of $c$ in $Q$, and let $L_c=\{(i,ci):i\in C_p\}$.
The elements of $H_c\setminus K$ fix exactly the elements of $L_c$ in $K$.
The stabilizer in $Q$ is conjugate to $\langle\psi(x)\rangle$, so $H_c$ is conjugate to $\langle x,y^p\rangle\cong G_{pd,p,s}$.
By Lemma~\ref{lem:brord} and $pd+p-1\le p^2$,
\begin{equation}\label{eq:sqout}
 |S_{H_c}|\le pd+p-2,\qquad |S|-|S_{H_c}|\ge p(p-1)+1 .
\end{equation}

In this section a block is a nonempty $W\mid S$ with $|W|\le p$ such that $\psi(W)$ is product-one and no proper nonempty subsequence of $\psi(W)$ is product-one.
Let $\alpha(W)$ be the common first entry in $K$ of all products in $\pi(W)\cap K$.
Indeed, the sum of the exponents of $x$ is a multiple of $d$ and determines this entry modulo $p$.
A block of length one lies in $K$.
A longer block contains no element of $K$.
If it is over $H_c$, its projection is minimal zero-sum over a cyclic group of order $d$, so the length is at most $d$.
By Theorem~\ref{thm:prime}, any $p+d-1$ available positions contain a block, by passing to a shortest product-one subsequence of the projection.

\begin{lemma}\label{lem:pairsums}
\begin{enumerate}
\item There are $\min\{\lfloor l/2\rfloor,l-b\}$ disjoint pairs of unequal elements in every sequence of length $l$ and maximum multiplicity $b$.
\item If $p-2$ two-element subsets of $C_p$ have sumset different from $C_p$, their differences are all equal up to sign.
\item A sequence over $C_p$ of length $2p-2$ with no zero-sum subsequence of length $p$ has the form $u^{[p-1]}\cdot v^{[p-1]}$ with $u\ne v$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion, if $b>l/2$, pair each element different from a most frequent value with one equal to that value.
Otherwise arrange equal elements consecutively and pair positions $j,j+\lfloor l/2\rfloor$ for $1\le j\le\lfloor l/2\rfloor$.

For the second assertion, two pairs with differences $a,b$ such that $a\ne\pm b$ yield a translate of $\{0,a,b,a+b\}$ of size four.
By Lemma~\ref{lem:add}, the other $p-4$ pairs then yield all of $C_p$ on addition.

For the last assertion, no element has multiplicity at least $p$.
If $u$ has multiplicity $p-1$, subtracting $u$ from the other $p-1$ elements yields a zero-sum free sequence.
Indeed a zero sum of length $j$ after subtraction would yield a zero sum of length $p$ on adjoining $p-j$ elements equal to $u$ before subtraction.
Lemma~\ref{lem:cyclic} proves the assertion in this case.

Otherwise the maximum multiplicity is at most $p-2$, so $p\ge5$.
There are two disjoint pairs with nonzero differences distinct up to sign.
For a support of size at least four, some value occurs twice since $2p-2>p$, and we may pair these two elements with two of three other distinct values.
For a support of size three every value occurs at least twice, and the three values cannot each be the midpoint of the other two since $p\ne3$.
By the first assertion, the remaining $2p-6$ elements admit $p-4$ further pairs of unequal elements.
By the second assertion the sums of one element from each of the $p-2$ pairs exhaust $C_p$.
Together with the two remaining elements we can therefore attain sum zero at length $p$, a contradiction.
\end{proof}

We first show how to multiply $p$ blocks whose first entries sum to zero.
For an ordering with product in $K$, inserting a block with product $z\in K$ just after an initial product $g$ contributes $gzg^{-1}$ on the left.
These contributions are independent for different blocks, since $K$ is abelian.
This is the insertion argument of \cite[Lemma~2.10]{Brescia26}, now with the first entry in \eqref{eq:sqaffine} prescribed.
All blocks considered together are disjoint in $S$.

\begin{lemma}\label{lem:sqmixed}
Let $W_1,\ldots,W_p$ be blocks with $\sum_{i=1}^p\alpha(W_i)=0$, at most one of length one.
Every block of length at least two is over some $H_c$.
If two different points $c$ occur, then all blocks of length at least two have length two, and there is a block of length one.
In that case the $\alpha(W_i)$ are not all equal.
\end{lemma}

\begin{proof}
Suppose that a block $W_1$ contains an element of $P\setminus K$ or two elements whose projections have distinct unique fixed points.
In an ordering of $W_1$ with product in $K$, the initial products have no common fixed point on $\{(1,z):z\in C_p\}$, since otherwise all elements of $W_1$ fix that point.
For each $i\ge2$ let $z_i\in\pi(W_i)\cap K$.
If $\alpha(W_i)\ne0$, insertion of $W_i$ before $W_1$ or after a suitable initial product permits at least two distinct contributions, by \eqref{eq:sqaffine}.
If $\alpha(W_i)=0$, insertion or omission also permits two contributions since $z_i\ne0$ by \eqref{eq:sqavoid}.
The first entry of the total product is zero and the $p-1$ choices exhaust $U$ by Lemma~\ref{lem:add}.
This contradicts \eqref{eq:sqavoid}, since the ordering includes $W_1$ and its total length is at most $p^2$.
This proves the first assertion.

Suppose that $W_1,W_2$ have length at least two and are over $H_c,H_e$ with $c\ne e$.
Let $a,b$ be the conjugations on $K$ by nontrivial projected initial products of orderings of $W_1,W_2$ with products in $K$.
For $W_1$ alone, the insertion argument implies that some other block has all its products in $\pi(W_i)\cap K$ equal to a single nonzero element of $L_c$.
Otherwise for every other block there are two contributions with the prescribed first entry, allowing omission if that entry is zero.
Such a block cannot be $W_2$, since cyclic permutation of an ordering conjugates its product by the inverse of an initial product, and $L_c\cap L_e=\{0\}$.
Likewise some block other than $W_1,W_2$ has a single product in $K$ belonging to $L_e$.
These two blocks are distinct, so $p\ge5$.

In the concatenation of $W_1,W_2$, each of the other $p-2$ blocks permits the contributions $z_i,a(z_i),b(z_i)$ for $z_i\in\pi(W_i)\cap K$, and also $0$ if $\alpha(W_i)=0$.
There are at least two choices for each block, since only $0$ is fixed by both $a,b$.
Three choices for any one block would yield all of $U$ by Lemma~\ref{lem:add}.
Thus each permits exactly two, and $\alpha(W_i)\ne0$ for $i\ge3$, since $a$ moves each nonzero element of $U$.
Moreover $\pi(W_i)\cap K$ is a singleton.
Otherwise the two choices would be permuted by both $a$ and $b$, so their midpoint, with nonzero first entry, would be fixed by both.

Insert the ordering of $W_2$ just after the initial product defining $a$.
The three available conjugations are now the identity, $a$ and $ab$, where $ab(z)=a(b(z))$.
Since a vector fixed by $a$ and $ab$ is also fixed by $b$, exactly two choices are possible for each $i\ge3$.
In each arrangement the differences for the blocks with products in $L_c$ and $L_e$ are equal up to sign by Lemma~\ref{lem:pairsums}(2).
For the block with product in $L_e$ the difference is unchanged, while for the block with product in $L_c$ it is multiplied by the multiplier of $a$ in \eqref{eq:sqaffine}.
Consequently this multiplier is $-1$, since it is different from $1$.
Interchanging $W_1,W_2$ proves the same for $b$.
The two initial products were arbitrary.
Thus in each of the two cyclic stabilizers every nonidentity projected initial product is its unique involution.
The projected initial products of lengths $0,\ldots,|W_i|-1$ are distinct by minimality.
Hence $|W_1|=|W_2|=2$.
Pairing any other block of length at least two with one over a different stabilizer shows that it too has length two.

All the $z_i$ belong to $L_c$ or $L_e$.
For $i\ge3$ this follows since the reflections $a,b$ send a point with nonzero first entry to distinct points, so one of them must fix $z_i$.
In the concatenation of $W_1,W_2$ the other $p-2$ blocks contribute a set $D$ of second entries with $|D|\ge p-1$ by Lemma~\ref{lem:add}.
For $i=1,2$ interchanging the elements of $W_i$ preserves $a,b$ and hence $D$, since both elements project to the same involution.
If the second entry of the product of $W_1,W_2$ changed from $v$ to $v'\ne v$, then $(v+D)\cup(v'+D)=C_p$ since $|C_p\setminus D|\le1$.
This contradicts \eqref{eq:sqavoid} since the total first entry is zero.
Thus the product of $W_i$ is unchanged and hence fixed by its reflection.
This proves that the product of each block of length two lies on the line of its stabilizer.

If all blocks have length two, at least two products lie in each line by the argument with $W_1$ and $W_2$.
Any two products in different lines can occur among the $p-2$ inserted products, by using two other blocks for the initial orderings.
Their differences in the second entry are, up to sign, $2(c-e)\alpha(W_i)$.
Hence all first entries are equal up to sign.
In a single line opposite first entries would yield a product-one subsequence from two blocks.
So the first entries are constant on each line.
Since their sum is zero and the number on each line is between $1$ and $p-1$, both constants are equal.

Finally suppose that all first entries are $u$.
Then $u\ne0$ and, if $r$ products are in $L_c$, their total together with the products in $L_e$ has second entry $ru(c-e)$.
Of the $r-1$ inserted products in $L_c$, any number can be conjugated by $b$, changing each second entry by $2u(e-c)$.
Of the $p-r-1$ inserted products in $L_e$, conjugation by $a$ permits the opposite change.
Thus all second entries $u(c-e)(r-2j)$ with $-(p-r-1)\le j\le r-1$ occur.
The only residue missing from this interval for $j$ is $r$ modulo $p$, so $j\equiv r/2\pmod p$ occurs.
This contradicts \eqref{eq:sqavoid} and proves the lemma.
\end{proof}

We next consider insertions of blocks over $H_c$ into orderings of blocks over $G\setminus H_c$.

\begin{lemma}\label{lem:sqmove}
Let $V$ be a block over $G\setminus H_c$.
In any ordering of $V$ with product in $K$ the projected initial products map $c$ to at least two distinct points, including $c$.
If no such ordering yields three points, then $|V|\in\{2,4\}$.
In the case $|V|=4$ the second point can be changed by a cyclic permutation of the ordering.
\end{lemma}

\begin{proof}
Let $g_1,\ldots,g_l$ be the projections of the elements of $V$ in an ordering with product $1$ in $Q$.
For $f_i=g_1\ldots g_i$, $f_0=1$, we have $f_{i-1}(c)\ne f_i(c)$ since $g_i(c)\ne c$.
If just two points occur, they alternate and $l$ is even.
Suppose this holds for every such ordering.
Then each of $g_1g_2,g_3g_4,\ldots,g_{l-1}g_l$ fixes $c$.
These products lie in a cyclic group, so we can permute the pairs and still obtain product $1$.
If $l\ge6$, we can start with any prescribed pair and follow it by any other pair.
For the first pair $g_i,g_{i+1}$ and the second pair $g_j,g_{j+1}$ this implies $g_i(c)=g_i g_{i+1}g_j(c)$.
Thus for each $i$ the values $g_j(c)$ for the other pairs coincide.
Since there are at least three pairs, all first elements of pairs send $c$ to one point $e\ne c$.
Now every pair product fixes both $c$ and $e$, so it is the identity, contrary to minimality.
If $l=4$, we have $g_1(c)\ne g_3(c)$, since equality would likewise force $g_1g_2=1$.
Starting with the second pair therefore changes the second point.
\end{proof}

Suppose an ordering with product in $K$ has projected initial products sending $c$ to at least $j$ distinct points, where $j\in\{2,3\}$.
Every block $W$ over $H_c$ with $|W|\ge2$ permits at least $j$ contributions by insertion, with omission allowed for $\alpha(W)=0$.
Indeed, for $\alpha(W)=0$ a nonzero product in $U$ and a cyclic permutation of $W$ yield two different products since the first element belongs to $H_c\setminus K$.
Omission adds $0$.
If $\alpha(W)\ne0$ and some product in $K$ belongs to $L_c$, the assertion follows from \eqref{eq:sqaffine}.
Otherwise cyclic permutation yields at least two distinct products in $K$.
If there were only two contributions when $j=3$, every projected initial product would permute the same two points on the line with first entry $\alpha(W)$.
At most two affine permutations preserve a prescribed pair of distinct points, a contradiction.

\begin{lemma}\label{lem:sqpure}
There do not exist $p$ blocks over one $H_c$ with sum of first entries zero if either all have length at least two, or one has length one and $p-1$ have length at least two with the same nonzero first entry.
\end{lemma}

\begin{proof}
Let $W_1,\ldots,W_p$ be such blocks, let $b_i=\alpha(W_i)$ and let $R=S\cdot S_{H_c}^{[-1]}$.
By \eqref{eq:sqout}, $|R|\ge p(p-1)+1$.
We have
\begin{equation}\label{eq:sqnotzero}
 \alpha(V)\ne0\quad\text{for every block } V\mid R .
\end{equation}
Otherwise we insert the $W_i$ into an ordering of $V$ with product in $K$.
At least $p-1$ of these blocks have length at least two and each permits two contributions by Lemma~\ref{lem:sqmove} and the insertion argument.
The total first entry is zero, so Lemma~\ref{lem:add} yields a product-one subsequence of length at most $pd+p\le p^2$ containing $V$, a contradiction.

Let $h=(p+1)/2$.
Fewer than $h$ of the $b_i$ can be zero.
Indeed, in the case of a singleton this follows from the hypothesis.
Otherwise each block with first entry zero permits at least two nonzero products in $U$ by cyclic permutation.
For $h$ such blocks, requiring the first and allowing omission of each of the others, Lemma~\ref{lem:add} yields at least $\min\{p,2+2(h-1)\}=p$ products, a contradiction.

If $R$ contains $p-1$ disjoint blocks, then all $b_i$ are equal in the case $|W_i|\ge2$ for all $i$.
Indeed, none of the blocks from $R$ has length one.
Among these $2p-1$ blocks any $p$ with sum of first entries zero must be the original $p$ blocks, by Lemma~\ref{lem:sqmixed}.
Removing any one of the original blocks thus yields $2p-2$ first entries with no zero-sum subsequence of length $p$.
By Lemma~\ref{lem:pairsums}(3), these consist of two distinct values, each with multiplicity $p-1$.
Two sequences obtained by removing different original blocks have $2p-3$ common entries, among which both values occur since $p-2\ge1$.
Thus the two values and their multiplicities are independent of the removed block.
Hence all the $b_i$ are equal and the $p-1$ blocks from $R$ have a common first entry.

In the case of a singleton we may assume that $b_1=\cdots=b_{p-1}=u\ne0$, so $b_p=u$ too.
If $R$ has $p-1$ disjoint blocks of length two, their first entries are nonzero by \eqref{eq:sqnotzero}.
Therefore, in either case a subsequence of these blocks has sum of first entries $b_1\ne0$.
Omitting $W_1$ if all original blocks have length at least two, and the singleton otherwise, we can replace that block by the subsequence of pairs with sum of first entries $b_1$.
Each of the $p-1$ blocks of length at least two permits two contributions by insertion into the concatenation of the blocks from $R$.
This contradicts \eqref{eq:sqavoid} since $(p-1)d+2(p-1)\le p^2$.
We may thus assume that $R$ contains at most $p-2$ disjoint blocks of length two.

We show that some nonzero $u$ occurs at least $h$ times among the $b_i$.
It remains to consider $|W_i|\ge2$ for all $i$ when $R$ does not contain $p-1$ disjoint blocks.
There are $p-2$ disjoint blocks over $R$ since $p(p-1)+1\ge(p-2)p+d-1$.
None has length two, since after one such block there would still be enough positions for $p-2$ more.
For $p\ge5$ at most one has length four, since $2(p-4)\ge d-2$ and hence $p(p-1)+1-8\ge(p-3)p+d-1$.
In particular some block admits an ordering as in Lemma~\ref{lem:sqmove} with at least three points.
If $p=3$ and no value occurs twice among the $b_i$, we can replace one $W_i$ by the block from $R$ with the same first entry, contrary to Lemma~\ref{lem:sqmixed}.

For $p\ge5$, if all multiplicities among the $b_i$ are less than $h$, their sums of exactly $h$ entries form a set of size at least $h$.
Indeed, by Lemma~\ref{lem:pairsums}(1) we can form $p-h$ disjoint pairs of unequal elements, and require the remaining element together with one from each pair.
On the other hand $p-2\ge h$, and among $h$ blocks of $R$ we may require the one with at least three points and allow omission of any of the other $h-1$.
Their first entries then permit at least $h$ sums by \eqref{eq:sqnotzero} and Lemma~\ref{lem:add}.
Since $2h>p$, these two sets of sums intersect.
We may therefore replace $h$ of the original blocks by at most $h$ blocks of $R$, including the block with at least three points, without changing the sum of the first entries.
Inserting the other $p-h$ original blocks into the ordering with at least three points yields all second entries, since $2(p-h)=p-1$.
The length is at most $p^2$, a contradiction.
This proves the assertion about $u$.

We next form $h-1$ disjoint subsequences of $R$ with products in $K$, each consisting of one or two blocks, with projected initial products sending $c$ to at least three distinct points.
Each subsequence will have length at most $\max\{p,8\}$, and at most $3$ for $p=3$.
First set aside a maximum number $k\le p-2$ of disjoint blocks of length two.
From the other elements form a block.
If it admits the required ordering, retain this block.
Otherwise it has length four by Lemma~\ref{lem:sqmove}.
Adjoin one of the reserved pairs if any is still available.
If none is available, adjoin a further block, unless this further block itself admits the required ordering, in which case retain just this further block and return the four positions to the sequence.
In the case of two blocks, the first block of length four admits two different second points, so we can ensure that one of them differs from the second point of the other block.
Concatenation then has the required property.

We verify that the indicated blocks are available.
Before forming each subsequence, at most $h-2$ subsequences have been formed.
For $p\ge7$ at least $p(p-1)+1-(h-2)\max\{p,8\}-2(p-2)\ge p+d-1+4$ positions remain apart from the reserved pairs.
For $p=5$ at least $21-8=13$ remain when no reserved pair is left.
If a reserved pair is still available, at most five positions other than the initially reserved pairs were used in the first subsequence, so at least $21-6-5\ge p+d-1$ are available.
For $p=3$, at least $7-2\ge p+d-1$ positions are available and a block of length three suffices.

Each of these $h-1$ subsequences has nonzero first entry.
For a single block this is \eqref{eq:sqnotzero}.
For two blocks and a singleton among the $W_i$, the length of the two blocks is at most $8\le p^2-(p-1)d-1$ since $p\ge5$.
Thus if the two blocks had sum of first entries zero, inserting the $p$ original blocks as in the proof of \eqref{eq:sqnotzero} would yield a product-one subsequence of length at most $8+(p-1)d+1\le p^2$.
If all $W_i$ have length at least two, any two blocks of total length at most eight in $R$ can be extended to $p-1$ disjoint blocks by the inequality for $p(p-1)+1-8$.
Their first entries are then equal and nonzero, so their sum is nonzero.

Divide the $h-1$ first entries by $u$ in $C_p$.
We can find $j$ of them whose sum has representative $r$ with $j\le r\le h$.
Indeed, if any representative is in $[1,h]$, one suffices.
Otherwise the entries are $-a_1,\ldots,-a_{h-1}$ with $h-2\ge a_1\ge\cdots\ge a_{h-1}\ge1$.
Let $j$ be the smallest index with $a_1+\cdots+a_j\ge h-1$.
Then $j\ge2$ and $j+a_j\le(j-1)a_j+2\le h$.
Hence $r=p-\sum_{i=1}^j a_i$ satisfies $j+1\le r\le h$.

Omit $r$ of the original $p$ blocks with first entry $u$, including the singleton if present.
The remaining $p-r$ blocks together with the $j$ subsequences have sum of first entries zero.
Their length is at most $(p-r)d+jp\le p^2$ for $p=3$ or $p\ge11$.
For $p=7$ the length is at most $(7-r)6+8j\le49$, since $j\le3$ and $r\ge j$.
For $p=5$ it is at most $4(5-r)+8j\le25$, since $j=1$ or $j=2$ and $r\ge3$ in the latter case.
Each of the $p-r$ blocks permits three contributions by insertion into the concatenation of the $j$ orderings.
Since $2(p-r)\ge p-1$, Lemma~\ref{lem:add} yields a nonempty product-one subsequence, contrary to \eqref{eq:sqavoid}.
\end{proof}

We now bound the number of disjoint blocks of length at least two.

\begin{lemma}\label{lem:sqpacking}
There are at most $2p-2$ disjoint blocks of length at least two.
If $2p-2$ such blocks exist, then $S_K=1$, and their first entries have the form $u^{[p-1]}\cdot v^{[p-1]}$ with $u\ne v$.
\end{lemma}

\begin{proof}
No $p$ disjoint blocks of length at least two have sum of first entries zero, by Lemmas~\ref{lem:sqmixed} and~\ref{lem:sqpure}.
Lemma~\ref{lem:cyclic} for $C_p$ now implies the first assertion.
The description of the first entries follows from Lemma~\ref{lem:pairsums}(3).

Suppose that in addition to $2p-2$ such blocks there is an element of $S_K$, with first entry $w$.
If $w=u$ or $w=v$, the $p-1$ blocks with that first entry together with this element contradict Lemmas~\ref{lem:sqmixed} and~\ref{lem:sqpure}, since the first entry cannot be zero in this case.
Indeed, $p$ products in $U$ would yield a nonempty product-one subsequence of length at most $p^2$.

Let $w\notin\{u,v\}$.
There is a $j\in[1,p-2]$ with $ju+(p-1-j)v+w=0$ in $C_p$.
Thus any block with first entry $u$ and any block with first entry $v$ occur together among $p$ blocks with sum of first entries zero, by using the singleton and the indicated numbers from the two families.
By Lemma~\ref{lem:sqmixed}, each of the $2p-2$ blocks is over some $H_c$.
They cannot all be over the same $H_c$.
Otherwise the $2p-1$ products in $K$ including the singleton would yield a nonempty product-one subsequence by Lemma~\ref{lem:cyclic}, of length at most $|S_{H_c}|<p^2$ by \eqref{eq:sqout}.

Consequently there is a pair of blocks, one from each family, with distinct fixed points.
Every such pair consists of blocks of length two by Lemma~\ref{lem:sqmixed}.
If one family has at least two different fixed points, each member of the other family belongs to such a pair.
If both families have a single fixed point, their points are different and every member belongs to such a pair.
In either case at least $p$ of the $2p-2$ blocks have length two.

If $|S_K|\ge2$, these $p$ blocks, two singletons and $p-3$ further blocks yield $2p-1$ products in $K$ at a total length at most $2p+2+(p-3)p\le p^2$, a contradiction.
For $|S_K|=1$, after excluding the singleton and the $p$ pairs at least $p^2+pd-2-2p\ge (p-1)p+d-1$ positions remain, since $p\ge3$ and $d\ge2$.
They yield another $p-1$ blocks of length at least two, contrary to the first assertion.
\end{proof}

The following estimate on $S_P$ is needed when $d<p-1$.

\begin{lemma}\label{lem:sqdense}
If $d\le(p-1)/2$, then $|S_P|<(p^2+5p)/2-2$.
\end{lemma}

\begin{proof}
First let $H$ be a subgroup of index $p$ in $P$.
The homomorphism $x^{di}y^j\mapsto(i,j)\bmod p$ identifies $P/U$ with $C_p^2$, and two elements commute precisely when their projections are linearly dependent, by \eqref{eq:mul}.
Thus $[P,P]=U$.
Since $P$ is a $p$-group, a subgroup of index $p$ is normal, so $P/H$ is cyclic and $U\le H$.
The projection of $H$ onto $P/U$ is a line, whence $H$ is abelian of order $p^2$.
We prove that
\begin{equation}\label{eq:sqline}
 |S_H|\le(p^2+p)/2-2 .
\end{equation}

By Lemma~\ref{lem:primecomp} in $P\cong G_{p,p^2,s^d}$ we have $|S_P|\le p^2+p-2$.
Lemma~\ref{lem:extline} with $n=p^2$, $a=p$ and $L=H$ yields an ordered product $v\in H$ of at most $pd$ elements of $S\cdot S_H^{[-1]}$ with an initial product $g\notin P$.

Let $c=[H:H\cap N]\in\{1,p\}$, $f=p^2/c$ and $a=(f-1)/2$.
If $|S_H|\ge ca+c-1$, we may append at most $c-1$ elements of $S_H$ to obtain $v'\in H\cap N$.
For $c=p$, at most $p-1$ elements belong to $H\cap N$ and the nonzero projections of the others exhaust $H/(H\cap N)$ by their subsequence sums.
At least $ca$ elements of $S_H$ remain, yielding $a$ disjoint nonempty subsequences with products $z_1,\ldots,z_a$ in $H\cap N$, of length at most $c$ each.
These products form a product-one free sequence by \eqref{eq:sqavoid}.
Conjugation by $g$ fixes only the identity in $H\cap N$, since its exponent is not $1$ modulo $p$.
Hence $\prod_{i=1}^a\{1,z_i,gz_i g^{-1}\}$ has at least $1+2a=f$ elements if its stabilizer is trivial.
The only possible proper nontrivial stabilizer has order $p$ when $f=p^2$.
It then contains at most $p-1$ of the $z_i$, so the product set has at least $a+2-p\ge p$ cosets by Lemma~\ref{lem:add}.
We can therefore cancel $v'$ by omission and insertion of these products before $v'$ or just after $g$, since $H\cap N$ is normal and abelian.
The total length is at most $pd+c-1+ca\le p^2-1$, a contradiction.
This proves \eqref{eq:sqline}.

Suppose that $|S_P|\ge(p^2+5p)/2-2$.
Let $z=|S_U|\le p-1$ and $l=p-1-z$.
We form $l$ disjoint pairs of noncommuting elements of $S_P\cdot S_U^{[-1]}$, retaining at least $p-1$ elements not in each subgroup $H$ of index $p$.
Indeed, at least $2p$ elements do not belong to each $H$ by \eqref{eq:sqline}.
If one line in $P/U$ contains at least $2p-2$ nonzero projections, pair $l$ of them with $l$ projections not in this line.
At least $p-1$ remain in this line and at least $p-1$ elsewhere.
Otherwise the maximum number on a line is at most $2p-3$.
Since $p\ge5$ and at least $(p^2+3p)/2-1$ nonzero projections are available, Lemma~\ref{lem:pairsums}(1) applied to the sequence of their lines yields $l$ disjoint pairs from different lines.
In this case at least $(p^2+p)/2-(2p-3)\ge p-1$ nonzero projections remain away from any one line.

Let $V$ consist of the pairs and $R=S_P\cdot(V\cdot S_U)^{[-1]}$.
Interchanging the elements of each pair and allowing omission of each element of $S_U$ permits all elements of a coset of $U$, by Lemma~\ref{lem:add} since $U$ is central in $P$ and $l+z=p-1$.
We claim that $\Sigma_0(\bar R)=P/U$, where the bar denotes reduction modulo $U$.
A proper nontrivial stabilizer is excluded by \eqref{eq:stab} and the construction.
Since $|R|\ge(p^2+p)/2$ and $P/U\cong C_p^2$, Lemma~\ref{lem:period}(2) excludes the trivial stabilizer.

A shortest nonempty subsequence of $\bar R$ with sum equal to the inverse of the attainable coset has length at most $2p-1$ by Lemma~\ref{lem:cyclic}.
For a nonzero target this follows by zero-sum freeness, and for the zero target it follows from $|R|\ge2p-1$.
This yields a nonempty product-one subsequence of length at most $2l+z+2p-1\le p^2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
Let $z=|S_K|$.
Then $z\le p-1$.
Otherwise, after removing $p$ singletons over $K$, at least $(p-1)p+d-1$ positions remain.
They yield $p-1$ more blocks, and the $2p-1$ products in $K$ yield a nonempty product-one subsequence of length at most $p+(p-1)p=p^2$ by Lemma~\ref{lem:cyclic}.

In $S\cdot S_K^{[-1]}$ form disjoint blocks of length at most $d$ until none is available, and denote their number by $j$.
We have $j\le p-2$.
Indeed, after $p-1$ such blocks there are at least $p^2+d-1-z$ positions remaining.
If $z=0$ we obtain $p$ further blocks of length at least two, and otherwise we obtain $p-1$ further blocks of length at least two with $S_K\ne1$.
Both alternatives contradict Lemma~\ref{lem:sqpacking}.

Let $T$ consist of the remaining elements of $P\setminus K$ and let $V$ consist of the other remaining elements.
Thus
\begin{equation}\label{eq:sqtv}
 |T|+|V|\ge p^2+2d-1-z,\qquad 1\notin\Pi_{\le d}(\psi(T\cdot V)).
\end{equation}
Each of the $p$ conjugates of $\langle\psi(x)\rangle$ contains at most $d-1$ elements of $\psi(V)$, so $|V|\le p(d-1)$.
If $d\le(p-1)/2$, then $|S_P|\ge |T|+z\ge p^2+2d-1-p(d-1)\ge(p^2+5p)/2-2$, contrary to Lemma~\ref{lem:sqdense}.

It remains to consider $d=p-1$.
Since $z\le p-1$, we have $|T|+|V|\ge p^2+d-1$ by \eqref{eq:sqtv}.
For $p\ge5$ this is at least $6p-2$.
Thus Lemma~\ref{lem:fullbound} in $Q$ with $q=p$ yields $|V|\le2d-1$, also for $p=3$.
Since $|S|-|S_P|\ge pd-p+1=(p-1)d$ by Lemma~\ref{lem:primecomp}, we have $|V|\ge(p-1-j)d$.
It follows that $j=p-2$ and $|V|\ge d$.
By \eqref{eq:sqtv}, $|T|+|V|\ge p^2+d-1$, so there are $p$ more blocks of length at least two.
Lemma~\ref{lem:sqpacking} now implies $z=0$, whence $|T|\ge p^2$.

All elements of $\psi(T)$ are equal.
Indeed, some nonidentity element of $\psi(P)$ has multiplicity at least $p$.
Any other element, together with at most $p-2$ elements equal to the first, would contradict \eqref{eq:sqtv}.
Thus any $p$ positions of $T$ form a block.
We can also form a block with one or more positions of $V$ and at most $p-2$ positions of $T$.
In fact $|V|\ge d$ yields a minimal zero sum in the projection to $G/P$, of length $l\in[2,d]$.
Insertion and omission of $\lceil(p-1)/l\rceil$ elements of $\psi(T)$ as above yield a product equal to $1$ in $Q$, since $l+\lceil(p-1)/l\rceil\le p$.
By \eqref{eq:sqtv} the length is $p$ and the projection is minimal product-one.
It uses at least one position of $T$ since $l\le d<p$.

Let $g$ and $g'$ be elements in any two distinct positions of $T$.
Since $\psi(T)$ is constant, we can form this last block with $g$ and without $g'$ and then replace $g$ by $g'$ without changing the projection.
In addition to this block and the original $p-2$ blocks, we can keep $p-1$ disjoint blocks of length $p$ from $T$ unchanged in the replacement, since $|T|-(p-2)-1\ge(p-1)p$.
By Lemma~\ref{lem:sqpacking} each family of $2p-2$ blocks has two first entries each with multiplicity $p-1$.
The $2p-3$ common blocks determine both values and the missing entry.
Consequently the exponents of $x$ of all elements of $T$ are equal modulo $pd$, since replacing one of the positions does not change $\alpha$ of the block and each exponent is divisible by $d$.
All elements of $T$ therefore have the same projection in $P/U$.
They belong to the preimage of a line in $P/U$, of order $p^2$, contrary to $|T|\ge p^2$ and \eqref{eq:sqavoid}.
\end{proof}

\section{A cyclic normal subgroup of higher prime power order}\label{sec:high}

\subsection{Products in the kernel of reduction modulo \texorpdfstring{$p$}{p}}

Suppose that $n=pk$, $k=p^t$, $t\ge2$, $p$ is an odd prime, $d=\ord_p(s)>1$ and $\ord_n(s)=da$ with $a$ a positive power of $p$ and $a\mid k$.
Let $G=G_{da,pk,s}$, $P=\langle x^d,y\rangle$, $K=\langle x^d,y^p\rangle$ and $Y=\langle y^p\rangle$.
Let $\psi:G\to Q=G_{d,p,s}$ be reduction of the two exponents modulo $d,p$.
Then $K=\ker\psi$.
We identify $Q$ with a group of affine permutations of $C_p$, where $x^u y^v$ induces the permutation $z\mapsto s^{-u}(z+v)$.
For $c\in C_p$ let $H_c$ be the inverse image of the stabilizer of $c$.
The conjugates of $\langle x,y^p\rangle$ are exactly the $H_c$.
Throughout this section suppose that $1\notin\Pi_{\le pk}(S)$.

For $z=x^{di}y^{pj}\in K$ let $\alpha(z)=i\bmod a$ and $\theta_K(z)=(j,(s^{di}-1)/p)\in C_k^2$.
The map $\alpha$ is a homomorphism and $\theta_K$ is injective since $\ord_{pk}(s^d)=a$.
If $z\ne1$, let $e(z)$ be the largest $e$ such that $\theta_K(z)\in p^e C_k^2$ and let $w(z)=p^{-e(z)}\theta_K(z)\bmod p$, a nonzero element of $C_p^2$.
For $g=x^u y^v$ we have
\begin{equation}\label{eq:highdet}
 gz=zg\,y^{p\left(v(s^{di}-1)/p-(s^u-1)j\right)}.
\end{equation}
Consequently the exponent of $y$ on the right of \eqref{eq:highdet} is divisible by $p^{e(z)+1}$ and is not divisible by $p^{e(z)+2}$ precisely when $w(z)$ and $(v,s^u-1)\bmod p$ are linearly independent.
For a nonidentity affine permutation $z\mapsto s^{-u}(z+v)$ the vector $(v,s^u-1)\bmod p$ spans $\langle(1,0)\rangle$ for a translation and $\langle(c,1)\rangle$ if $c$ is its unique fixed point.
Two nonidentity permutations correspond to different lines if and only if they do not commute.

For $1\le h\le t$ the elements with $\theta_K(z)\in p^h C_k^2$ form
\[
 K_h=\langle x^{da/a_h},y^{p^{h+1}}\rangle,\qquad a_h=\gcd(a,k/p^h).
\]
In fact, $s^d\equiv1\pmod p$ and $v_p(s^{di}-1)=v_p(s^d-1)+v_p(i)$ for $i\ne0$, by the binomial expansion for odd $p$.
Thus $p^{v_p(s^d-1)}=pk/a$ and the condition on $i$ is $a/a_h\mid i$.
For $h<t$, $K_h$ is cyclic or Lemma~\ref{lem:brord} with multiplier of order $1$ modulo $p$ yields
\begin{equation}\label{eq:highdeep}
 \dd(K_h)=k/p^h+a_h-2\le2k/p^h-2.
\end{equation}

\begin{lemma}\label{lem:highmix}
Let $l\ge k-1$ and let $W_1,\ldots,W_l$ be disjoint nonempty subsequences of $S$ of total length at most $pk$.
For $i\in[1,l]$ let $z_i\in\pi(W_i)\cap K$.
Suppose that $\sum_{i=1}^l\alpha(z_i)=0$ in $C_a$.
For $l=k-1$ suppose in addition that $p=3$ and that the following two conditions hold.
In some ordering of $W_1$ with product $z_1$ the initial products project, in order, to a nonidentity translation and the three different reflections in $Q$, possibly with other projections in between.
The projections of the elements of $W_2\cdot\ldots\cdot W_l$ include a nonidentity translation and a reflection.
Then all elements of $W_1\cdot\ldots\cdot W_l$ lie in $P$ or all lie in one $H_c$.
\end{lemma}

\begin{proof}
We first describe the increase in the number of products when a subsequence with product $z\in K$ is inserted on either side of an initial segment.
Let $D$ be the set of products obtained so far for the segment.
The set $D$ lies in one coset of $Y$, since all the products have the same exponent of $x$ and the same projection under $\psi$.
The two orders yield $Dz\cup zD$.
Label the elements of a coset of $Y$ as $g y^{pu}$, $u\in C_k$.
After identifying $Dz$ with $D$ by right multiplication by $z^{-1}$, the second set is the conjugate $zDz^{-1}$.
The corresponding permutation of the labels has the form $u\longmapsto s^{-d\alpha(z)}u+b$.
If the projection of the segment corresponds to a line not containing $w(z)$, then $v_p(b)=e(z)$ by \eqref{eq:highdet}, while $s^{-d\alpha(z)}\equiv1\pmod {p^{e(z)+1}}$.
Modulo $p^h$ for $e(z)<h\le t$ the orbits are the entire cosets of $p^{e(z)}C_{p^h}$.
Indeed, for $\tau(u)=v u+b$ with $v=s^{-d\alpha(z)}$ we have $\tau^j(u)-u=(\tau(u)-u)(1+v+\cdots+v^{j-1})$.
The first factor has valuation $e(z)$ at every point, and the second has valuation $v_p(j)$ by \eqref{eq:val}.
The orbit therefore has size $p^{h-e(z)}$, and each displacement is divisible by $p^{e(z)}$.
A nonempty union of such orbits has a nontrivial period.
Thus if the set of labels modulo $p^h$ has trivial stabilizer, adjoining its image under $\tau$ increases its size by at least one.
Every additive period subgroup is preserved by further insertions and by appending elements on the right, since the new label sets are unions of translates of unit multiples of the old set.

Suppose that the conclusion fails.
For $l=k-1$ start with the indicated ordering of $W_1$.
For $l\ge k$ start as follows.
If a single $W_i$ has projections not contained in a cyclic stabilizer or in $\psi(P)$, order it with product $z_i$.
Otherwise there are two subsequences, say $W_1,W_2$, whose nonidentity projections correspond to different lines.
Order these two with products $z_1,z_2$ and concatenate them.
In all cases there are initial products whose projections correspond to two different lines.
Indeed, a subgroup containing all initial products of a word contains all its elements.
For each of the remaining $z_j$ there is a place in this ordering where the projection of the initial product corresponds to a line not containing $w(z_j)$.
The products $z_j$ are nonidentity by the length assumption.
Proceed along the ordering and at each indicated place insert $W_j$ with product $z_j$ either before or after the entire segment formed so far.
Several subsequences assigned to the same place can be inserted successively.
Every such insertion preserves the projection under $\psi$.
All final products lie in $Y$ by the hypothesis on $\alpha$, and none is $1$.

The set of final products has trivial stabilizer in $Y$.
Otherwise its stabilizer has index $p^h$ for some $1\le h<t$.
Modulo this subgroup all intermediate sets have trivial stabilizer.
Among all $z_i$ at most $2k/p^h-2$ lie in $K_h$, by \eqref{eq:highdeep}, since a product-one subsequence would contradict the length assumption.
Thus at least $k-2-(2k/p^h-2)=k-2k/p^h$ insertions increase the size modulo $p^h$.
Since $k\ge p^{h+1}$ and $p\ge3$, this number is at least $p^h-1$, contradicting the fact that $1$ is not attained.
With trivial stabilizer each insertion increases the size in $Y$ itself by at least one.
Consequently we have exactly $k-2$ insertions, each increasing the size by exactly one.
This requires either $l=k-1$ with the one initial subsequence $W_1$, or $l=k$ with two initial subsequences $W_1,W_2$.

We show that $e(z)=0$ for every product still to be inserted and that all the vectors $w(z)$ lie on one line.
For $l=k-1$ we can start at the prescribed translation or either of the first two reflections.
These three projections correspond to distinct lines, and the last reflection provides a further line in each case.
For $l=k$ let $g\mid W_1$ and $g'\mid W_2$ have noncommuting projections.
Cyclic permutations starting with $g,g'$ preserve $\alpha$ and membership of the products in $K$.
Concatenation in either order permits a start at $g$ or $g'$ followed by the other line.
Inserting $W_2$ just after $g$ in $W_1$ permits a start at $gg'$ followed by $\psi(g)$ on completing $W_2$.
Since $\psi(gg')$ commutes with neither $\psi(g)$ nor $\psi(g')$, the three starting lines are distinct.

By \eqref{eq:highdeep} at most $2k/p-2$ of the $k-2$ products belong to $K_1$, so some $z$ has $e(z)=0$.
For any other $z'$ one of the three lines avoids both $w(z)$ and $w(z')$.
Let $f$ be the corresponding segment product.
The six orders of $f,z,z'$ yield at most three products.
All six have the same exponent of $x$ and the same projection in $Q$, so we may start with all their labels and use the same places for the remaining $k-4$ insertions.
The labels of $fzz'$ and $zfz'$ differ modulo $p$ by \eqref{eq:highdet} since $e(z)=0$.
If the set of final products obtained from all six orders has stabilizer of index $p^h$ with $1\le h<t$, then every intermediate set has trivial stabilizer modulo $p^h$ by preservation of periods.
By \eqref{eq:highdeep}, at most $2k/p^h-2$ remaining products lie in $K_h$, so the number of final labels modulo $p^h$ is at least
\[
 2+(k-4)-(2k/p^h-2)=k-2k/p^h\ge p(p^h-2)\ge p^h,
\]
since $k\ge p^{h+1}$ and $p\ge3$.
This would yield all of $Y$, a contradiction.
Thus the stabilizer is trivial and four initial products would yield at least $4+(k-4)=k$ final products, also a contradiction.

If $e(z')>0$, inserting $z'$ on either side of each of $fz,zf$ yields two distinct labels above each of the two residues modulo $p$ by \eqref{eq:highdet}, a contradiction.
Thus $e(z')=0$.
For $f=x^u y^v$ and $\theta_K(z)=(j,b)$, replacing $fz$ by $zf$ changes the label by $(s^u-1)j-vb$ modulo $p$ by \eqref{eq:highdet}.
Since $K$ centralizes $Y/\langle y^{p^2}\rangle$, each of the two nonzero changes modulo $p$ is independent of the position of the other element.
By Lemma~\ref{lem:add} the six orders yield at least three residues modulo $p$.
Since there are at most three products, distinct products have distinct labels modulo $p$.
The labels of $fzz'$ and $fz'z$ are congruent modulo $p$ by \eqref{eq:highdet}, so $fzz'=fz'z$.
For $\theta_K(z')=(j',b')$, commutativity implies $p^2(jb'-j'b)\equiv0\bmod n$.
Thus $w(z)$ and $w(z')$ are proportional since $p^3\mid n$.

Suppose $l=k-1$.
Some $W_i$ with $i>1$ has two distinct products $z,z'\in K$ by cyclic permutation.
Otherwise the unchanged product of each $W_i$ commutes with every element of $W_i$, so all nonidentity projections for $i>1$ lie on the common line by \eqref{eq:highdet}, contrary to the hypothesis.
We have $\alpha(z)=\alpha(z')$.
For $\alpha(z)=0$, omission and the two orderings of $W_i$ before the segment projecting to the indicated translation permit three products in one coset of $Y$.
For $\alpha(z)\ne0$, let $f$ run through the two initial products of $W_1$ projecting to the indicated translation and the first reflection.
For some such $f$ we have $|\{z,z',fzf^{-1},fz'f^{-1}\}|\ge3$.
Indeed, otherwise both conjugations preserve $\{z,z'\}$.
On $x^{d\alpha(z)}Y$ each acts by an affine permutation of the exponent of $y^p$ by \eqref{eq:mul}.
Both would fix the element corresponding to the midpoint of the two exponents modulo the odd integer $k$.
This element is nonidentity since $\alpha(z)\ne0$, contradicting \eqref{eq:highdet} for the two different lines.
In the latter case inserting $W_i$ before or after the segment with product $f$ therefore permits at least three products.
At least two different lines are still available, and each of the $k-3$ other insertions increases the size until it reaches $k$, since all their valuations are zero.
This yields $1$, a contradiction.

Finally let $l=k$ and, after interchanging $W_1,W_2$ if necessary, suppose that the line of $g$ differs from the common line.
Start the ordering of $W_1$ with $g$.
Inserting $W_2$ before or just after $g$, with all orders having product in $K$ allowed, permits at least two products of this segment.
Otherwise $\pi(W_2)\cap K$ consists of a single element centralizing $g$.
By cyclic permutation starting with $g'$, this element also centralizes $g'$, so it is $1$, a contradiction.
The new segment still projects to $\psi(g)$.
Each of the $k-2$ remaining products can be inserted on either side of the entire segment, increasing the size by at least one until the coset is full, since its valuation is zero and the permutation has a single orbit.
Appending the rest of $W_1$ then yields all elements of $Y$, a contradiction.
\end{proof}

\subsection{The number of elements in \texorpdfstring{$P$}{P}}
For the rest of this section a block is a nonempty subsequence of $S$ of length at most $p$ whose projection to $Q$ is product-one with no proper nonempty product-one subsequence.
We use $\alpha(W)$ for the common value of $\alpha(z)$ for $z\in\pi(W)\cap K$.
A block over $H_c$ has length at most $d$, as in Section~\ref{sec:square}.

\begin{lemma}\label{lem:highP}
Suppose that $|S|=n+da-1$ and $1\notin\Pi_{\le n}(S)$.
\begin{enumerate}
\item If $p=3$, then $|S_N|<2k-2$ and for each $c_0\mid a$ with $c_0\le k/3$ we have $|S_{\langle x^{2a/c_0},y\rangle}|<2k+2c_0-2$.
\item Let $p\ge5$.
For $d=p-1$ assume also that the short product-one assertion holds for $G_{2a,n,s^{d/2}}$.
Then $|S_P|<n-p(d-1)$, except that for $(p,d)=(5,4)$ we assert $|S_P|<n-8$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $b=p(d-1)$ for $(p,d)\ne(5,4)$, and $b=8$ otherwise.
The bijection $\theta$ of Section~\ref{sec:power} for $P=G_{a,n,s^d}$ maps $P$ onto $C_n\oplus C_a$.
Thus the subgroups of $P$ containing an element of order $n$ have order $nc$ with $c\mid a$.
For such a subgroup $H$ its commutator subgroup has order $c$ by \eqref{eq:det}.

First we show for every cyclic $L\le P$ of order $n$, subject to $[L:L\cap N]\le k/3$ if $p=3$, that
\begin{equation}\label{eq:highline}
 |S_L|\le(n+k)/2-2 .
\end{equation}
Let $r=[L:L\cap N]$, $f=n/r$ and $Z=L\cap N$.
Then $r\mid a$, $Z=\langle y^r\rangle$ and $L\le J=\langle x^{da/r},y\rangle$.
By Proposition~\ref{prop:power} in $P$, $|S_P|\le n+a-2$ and $h=|S|-|S_P|\ge da-a+1$.
For $r=1$ we have $L=N$.
By Lemma~\ref{lem:extline} there is a nonempty subsequence of $S\cdot S_N^{[-1]}$ of length at most $da$ with product in $N$ containing an element of $G\setminus P$.
Its projection to $G/N$ is zero-sum.
Among the minimal zero-sum subsequences in a decomposition of this projection, consider one containing such a position.

Let $l$ be its length and assume $|S_N|\ge(n-1)/2$.
For $l\le(n+1)/2$, an ordering has an initial product inducing on $N$ a power map whose exponent differs from $1$ modulo $p$.
Using $(n-1)/2$ elements of $S_N$, each of which we may omit or insert before the ordering or after this initial product, we can attain all of $N$.
Indeed the conjugation fixes only $1$, and a proper nontrivial stabilizer of order $j$ contains at most $j-1$ of the elements and satisfies $j+n/j\le p+n/p\le(n-1)/2+2$.
This is the argument of Lemma~\ref{lem:sqdense}.
If $l>(n+1)/2$, at least two elements of $S_N$ have order $n$, since at most $k-1$ lie in $\langle y^p\rangle$.
For each of these two elements insertion permits $l$ distinct contributions by minimality in $G/N$ and $\ord_n(s)=da$.
The two sets have product $N$ since $2l>n$, and $l+2\le n$.
This proves \eqref{eq:highline} for $L=N$ and $|S_N|<2k-2$ for $p=3$.

Now let $r>1$.
We describe two ways of obtaining an ordered product $v$ with an initial product $g\notin P$.
For $d\le(p-1)/2$, Lemma~\ref{lem:extline} yields such a $v\in L$ of length at most $da$ over $S\cdot S_L^{[-1]}$.
For $d=p-1$ we first obtain $v\in J$ of length at most $da/r$ consisting of elements of $G\setminus P$, by projection to $G/J$, since $h\ge da-a+1\ge da/r$.
For $d=p-1$ we have $L(gLg^{-1})=J$.
Indeed the two cyclic subgroups of order $n$ belong to $J$ and both contain $Z$.
For a generator $x^{da i/r}y^j$ of $L$, $p\nmid ij$, and conjugation by $g$ preserves the exponent of $x$ and multiplies $j$ modulo $p$ by a unit different from $1$.
Let $u=x^{da i/r}y^j$ and $u'=gug^{-1}$.
Since $u^r,(u')^r\in Z$, every coset in either $L/Z$ or $(gLg^{-1})/Z$ has a representative $u^l$ or $(u')^l$ with $0\le l<r$.
For a common coset the exponents of $x$ coincide, so the two values of $l$ are equal.
For $1\le l<r$ the exponents of $y$ in $u^l$ and $(u')^l$ differ by an integer of valuation $v_p(l)<v_p(r)$ by \eqref{eq:val}, so the cosets modulo $Z=\langle y^r\rangle$ are distinct.
Thus $L\cap gLg^{-1}=Z$ and $|L(gLg^{-1})|=n^2/|Z|=nr=|J|$.

For $d\le(p-1)/2$ we can bring $v$ into $Z$ by appending at most $r-1$ elements from $S_L$.
For $d=p-1$, let $v^{-1}=u_1 g u_2 g^{-1}$ with $u_1,u_2\in L$.
Thus $(gu_2g^{-1})v u_1=1$.
We can bring $v$ into $Z$ by appending a product in $u_1 Z$ and inserting a product in $u_2 Z$ just after $g$, since $Z$ is normal.
Each product requires at most $r-1$ elements of $S_L$.
These assertions hold whenever at least $2r-2$ generators of $L$ are available.
Indeed $L/Z$ is cyclic of order $r$, a power of $p$, so the products of subsequences of any $r-1$ generators exhaust $L/Z$, and at most $k-1$ elements of $S_L$ are nongenerators.

If $d\le(p-1)/2$, assume that $|S_L|\ge(n+r-2)/2$.
If $d=p-1$ and $r<k$, assume that $|S_L|\ge(n+3r-4)/2$.
In either case the number of generators just required is available, and at least $r(f-1)/2$ elements of $S_L$ remain after the insertions.
They yield $(f-1)/2$ disjoint nonempty subsequences of length at most $r$ with products in $Z$, by projection to $L/Z$.
These products form a product-one free sequence, and $g$ fixes only the identity of $Z$.
Inserting these products before the ordering or just after $g$, or omitting them, permits all of $Z$ as for $L=N$.
In the case $f=p$ only the trivial stabilizer has to be considered.
This is a contradiction, since
\begin{align*}
 da+(n+r-2)/2&\le n &&\text{for }d\le(p-1)/2,\\
 da/r+(n+3r-4)/2&\le n &&\text{for }d=p-1,\ p\le r\le k/p.
\end{align*}
For the second inequality we have $da/r\le(p-1)k/p$ and $3r\le3k/p$.
For $p=3$ the bound on $r$ yields the sharper estimate $|S_L|\le2k-3$, which also holds for $L=N$.
Thus \eqref{eq:highline} holds, and when $r\le p$ we also have
\begin{equation}\label{eq:highsmallline}
 |S_L|\le(n+3p-6)/2.
\end{equation}

For $d=p-1$ and $r=k$ we have $p\ge5$ and $a=k$.
At least $(d-2)k+1$ elements of $S$ are not in $\langle x^{d/2},y\rangle$, by the hypothesis for the complement of order $2a$.
Some residue of order $l\ge3$ in $G/P=C_d$ thus occurs at least $d$ times, since $k\ge p^2$.
For $p=5$ we have $l=4$.
Use $l$ such elements as the ordering with product $v\in P=J$.
The projected initial products in $G/P$ have $l$ distinct values.
If $|S_L|\ge(n+k)/2-1$, there are enough generators for the two corrections above.
After them at least $k\lceil(p-1)/l\rceil$ elements of $S_L$ remain since $\lceil(p-1)/l\rceil\le(p-3)/2$ for $p\ge7$ and also for $p=5,l=4$.
Projection to $L/Z$ yields $\lceil(p-1)/l\rceil$ products in $Z$.
Each permits $l$ distinct nonidentity contributions by insertion, as well as omission.
The two corrections do not change the initial products modulo $P$.
Lemma~\ref{lem:add} now permits cancellation in $Z$ using at most $d+2k-2+k\lceil(p-1)/l\rceil\le n$ positions in all.
This completes the proof of \eqref{eq:highline}.

If a bound in the lemma fails, let $H$ have smallest order $nc$ among the following subgroups containing an element of order $n$.
For $p=3$ we consider $H\le\langle x^{2a/c_0},y\rangle$ with $|S_H|\ge2k+2c-2$ for a divisor $c_0$ for which the bound fails.
For $p\ge5$ we consider $H\le P$ with $|S_H|\ge n-b-\tfrac32(a-c)$.
In each case the ambient subgroup itself qualifies.
For $p=3$ we have $1<c\le c_0\le k/3$ by \eqref{eq:highline}, and $|S_H|-2c+2\ge2k$.
For $p\ge5$ and $c<k$ we have $c\le k/p$ and
\begin{equation}\label{eq:highH}
 |S_H|\ge(n+k)/2+2c ,
\end{equation}
since $a\le k$, $b\le8$ for $p=5$ and $b\le k$ for $p\ge7$.
Thus $c>1$ by \eqref{eq:highline}.
For $c=k$ we have $|S_H|\ge n-b\ge(n+k)/2+2c-8$.

We verify the hypotheses of Lemma~\ref{lem:reserve} for $S_H$.
For $p\ge5$, \eqref{eq:highH} with the possible subtraction of $8$ yields
\[
 |S_H|-2c+2\ge(n+k)/2-6\ge\max\{3(k-2),(n+1)/2\},
\]
since $k\ge25$.
For $J<H$ of index $i<c$ containing an element of order $n$, minimality of $H$ yields $\nu_J(S_H)>\tfrac32(c-c/i)$ for $p\ge5$ and $\nu_J(S_H)>2(c-c/i)$ for $p=3$.

Let $L\le H$ be cyclic of order $n$ and $B=[H,H]$.
For $p=3$, $[L:L\cap N]\le c_0$ and \eqref{eq:highline} yields $\nu_L(S_H)\ge2c$.
For $p\ge5$ and $c<k$, \eqref{eq:highH} and \eqref{eq:highline} yield $\nu_L(S_H)\ge2c+2$.
For $p\ge5$ and $c=k$ we have $\nu_L(S_H)\ge2k-6$, which suffices if $B\not\le L$ since $[H:LB]\le k/p$.
If $p\ge5$, $c=k$ and $B\le L$, then $B\le L\cap N$ and $[L:L\cap N]\le n/|B|=p$.
By \eqref{eq:highsmallline}, $\nu_L(S_H)\ge n-b-(n+3p-6)/2\ge2k$, where $b\le8$ for $p=5$, $b\le k$ for $p\ge7$ and $k\ge p^2$.
Thus \eqref{eq:line} holds in every case, and Lemma~\ref{lem:reserve} yields a contradiction.
\end{proof}

\subsection{Exchanging blocks}

\begin{lemma}\label{lem:exchange}
Suppose that $a=k$, $d=p-1$ and $|S|-|S_P|\ge da+p-1$.
Let $W_1,\ldots,W_k$ be disjoint blocks over $H_c$ with $|W_k|\ge2$ and $\sum_{i=1}^k\alpha(W_i)=0$.
Let $R=S\cdot S_{H_c}^{[-1]}$.
For $p\ge5$ we have $|R|\le(p-1)k$.
For $p=3$ there are no $(5k-3)/6$ disjoint blocks in $R$ of which at most $k/3$ have length three.
\end{lemma}

\begin{proof}
For $p=3$ suppose that $R$ contains $q=(5k-3)/6$ such blocks.
For $p\ge5$ assume that $|R|\ge(p-1)k+1$ and let $q$ be the largest number of disjoint blocks in $R$, subject to $q\le k-1$.
Then $q\ge(p-1)k/p-1$ by Theorem~\ref{thm:prime} in $Q$, since each block requires at most $p$ elements and $|R|\ge(p-1)k-p+d-1$.
In either case denote the blocks by $V_1,\ldots,V_q$.
Let $b_i=\alpha(W_i)$ for $i\in[1,k]$ and $v_i=\alpha(V_i)$ for $i\in[1,q]$.
For every injection $\tau:[1,q]\to[1,k-1]$ the sequence
\begin{equation}\label{eq:injection}
 (v_i-b_{\tau(i)})_{i=1}^{q}
\end{equation}
is zero-sum free over $C_k$.
Indeed a nonempty zero sum would allow us to replace the corresponding $W_{\tau(i)}$ by $V_i$.
The $k$ blocks would still have sum of first entries zero, while the presence of $W_k$ and a block from $R$ contradicts Lemma~\ref{lem:highmix}.

We show that there are $u,v\in C_k$ with $\ord(v-u)=k$ such that
\begin{equation}\label{eq:highmult}
 |\{i<k:b_i=u\}|\ge q,\qquad |\{i\le q:v_i=v\}|\ge 2q-k+1\ge(k+1)/2 .
\end{equation}
By Lemma~\ref{lem:pairsums}(1), a zero-sum free sequence of length $q$ over $C_k$ with maximum multiplicity $h$ has $\min\{\lfloor q/2\rfloor,q-h\}$ disjoint pairs of unequal elements.
Each permits four sums including zero since opposite elements cannot occur.
By \eqref{eq:unique} applied to the pairs and the other elements, $q+1+\min\{\lfloor q/2\rfloor,q-h\}\le k$.
Since $3q>2k$, this yields $h\ge2q-k+1$.
Let $g\in C_k$ have multiplicity $h$ in \eqref{eq:injection}.
Since $2q-k+1>k/p$ and the sequence is zero-sum free, $\ord(g)=k$.
We show that $g$ is independent of the injection in \eqref{eq:injection}.
Interchanging two values of a permutation of $[1,k-1]$ changes at most two entries of \eqref{eq:injection}.
Two distinct values of multiplicity at least $2q-k+1$ before and after this interchange would require at least $2(2q-k+1)-2>q$ positions.
Every injection is a restriction of such a permutation, and any two permutations are related by successive interchanges.

Among all injections let $\tau$ minimize the number of indices with $v_i-b_{\tau(i)}=g$.
Pair the $k-1-q$ positions not in the range of $\tau$ with extra symbols different from all elements of $C_k$.
Every pair attaining $g$ must have the same two entries $v,u$, since interchanging the partners of two different such pairs would eliminate both.
Moreover, every pair must have first entry $v$ or second entry $u$.
Otherwise interchanging its partner with that of a pair attaining $g$ would lower the minimum.
Thus the two multiplicities have sum at least $k-1+(2q-k+1)=2q$.
This proves \eqref{eq:highmult} since the multiplicities are at most $k-1$ and $q$, and $k\ge p^2$.

We have $u\ne0$.
First $|S_Y|\le(k-3)/2$.
By hypothesis at least $da+p-1$ elements of $S$ belong to $G\setminus P$.
Lemma~\ref{lem:brord} in $G/Y$ yields an ordering of at most $da+p-1$ of these with product in $Y$.
The first element acts on $Y$ by a power different from $1$ modulo $p$.
If $|S_Y|\ge(k-1)/2$, insertion of $(k-1)/2$ elements as in the proof of Lemma~\ref{lem:highP} for $N$ yields all elements of $Y$, since $da+p-1+(k-1)/2\le n$.
If $u=0$, the $q$ corresponding blocks over $H_c$ have products in $Y$.
Each of length at least two permits at least two different such products by cyclic permutation, since all its elements are in $H_c\setminus K$.
At most $(k-3)/2$ are singletons.
Allowing omission of every block yields a unique representation of the identity by $qd\le n$ and $1\notin\Pi_{\le n}(S)$.
Consequently \eqref{eq:unique} yields $k\ge1+2q-(k-3)/2>k$, a contradiction.

Let $w\in[1,k-1]$ satisfy $u=w(v-u)$ and let $h=(k+1)/2$.
We replace $r$ blocks with first entry $u$ among $W_1,\ldots,W_{k-1}$ by $j$ blocks with first entry $v$ from $R$.
The new first entries have sum zero whenever $jv=ru$.
Let $l=\lceil(k-h)/w\rceil$, $j=k-lw$ and $r=j-l$.
Then $1\le j\le h$ and $jv=ru$.
For $w\ge h-1$ we have $l=1$, and otherwise $l\le h-w+1\le j$ since $w(h-w+1)\ge h-1$.
Thus $0\le r<j$, and \eqref{eq:highmult} ensures that the replacements are possible.
For $w\ge p-1$ the total length is at most
\[
 (k-r)d+jp=l(w+1)(p-1)+(k-lw)p=pk+l(p-1-w)\le pk,
\]
contrary to Lemma~\ref{lem:highmix}.

For $p=3$ only $w=1$ remains.
There are at least $2q-k+1=2k/3$ blocks with first entry $v$.
For $j=2k/3$ and $r=k/3$ we have $jv=ru$.
At most $k/3$ of the $j$ blocks have length three, so the length is at most $2(k-r)+2j+k/3=3k$.
Lemma~\ref{lem:highmix} yields a contradiction.

Let $p\ge5$ and $1\le w\le p-2$.
If all $W_i$ have length at most two, the same replacements with $j=k-lw$ and $r=j-l$ have total length at most $2k+hp\le pk$, also a contradiction by Lemma~\ref{lem:highmix}.

Thus some $W_i$ has length at least three.
Then $\ord(u)=k$ since $u=w(v-u)$.
If all the $V_i$ with $v_i=v$ have length at most four and $q\le k-2$, the number of remaining elements in $R$ is at least
\[
 (p-1)k+1-pq+(p-4)(2q-k+1)=3(k-q)+(p-5)q+p-3\ge2p-2.
\]
Since $2p-2=p+d-1$, Theorem~\ref{thm:prime} in $Q$ yields another block, contrary to maximality.
Thus in the case of these short blocks $q=k-1$.
By \eqref{eq:highmult} we may use $j=k-w$ and $r=j-1$.
The $k+1$ blocks include $W_k$ and a block from $R$, have $jv=ru$ and total length at most $(k+1)(p-1)\le pk$, contrary to Lemma~\ref{lem:highmix}.

Let $V$ be a block of length at least five among the $V_i$ with $v_i=v$.
For $j=w$ and $r=w+1$ we have $jv=ru$.
By \eqref{eq:highmult} we can include $V$ and retain a block $W$ of length at least three among the $W_i$.
The $k-1$ blocks have total length at most $(k-1)p$ and their first entries sum to zero.
Apart from $W$, at least $q-r-1\ge q-p\ge3$ retained blocks have first entry $u$.
For each of them let $z=x^{du}y^{pj_z}$ be a product in $K$ and let $\xi_z=j_z/b\bmod p$, where $b=(s^{du}-1)/p$ is a unit modulo $p$ since $a=k$ and $p\nmid u$.

Among these products there are two, say $z_1,z_2$, with $\xi_{z_1}=\xi_{z_2}=c$ or with both values different from $c$.
In the first case let $A=V$ and order it as in Lemma~\ref{lem:sqmove}, whose proof uses only the projection in $Q$.
In the second case let $A=W$.
In this case the proper initial products of an ordering with product in $K$ induce at least three distinct permutations fixing $c$, by minimality in the cyclic stabilizer of $c$.
These permutations have distinct values at every other point.
In either case $A$ has initial products $1=f_0,f_1,f_2$ in this order such that the points $\psi(f_j)(\xi_{z_i})$, $0\le j\le2$, are distinct for each $i=1,2$.

Up to the end of the segment with product $f_2$, insert each $z_i$ independently just after one of these initial products.
Moving both to the left of $f_2$ replaces them by their conjugates $f_jz_if_j^{-1}$ in order of insertion.
By \eqref{eq:mul} the homomorphism $K\to C_p$, $x^{d i'}y^{p j'}\mapsto j'\bmod p$, sends $f_jz_if_j^{-1}$ to $b\psi(f_j)(\xi_{z_i})$.
Hence Lemma~\ref{lem:add} yields at least five different residues.
Right multiplication by $f_2$ preserves distinctness of the labels modulo $p$, since the exponent of $x$ is common to all these products and the exponent of $y$ is multiplied by a unit and translated.

Order the other block among $V,W$ with product in $K$ and first element $g$.
The projections $\psi(f_2)$ and $\psi(g)$ correspond to different lines since one fixes $c$ and the other moves $c$.
The latter projection occurs on completing $A$ and adjoining $g$.
For each of the remaining $k-5$ blocks insert a product in $K$ at one of these two places as in Lemma~\ref{lem:highmix}, avoiding its direction.
These insertions preserve both projections.
Since the first entries sum to zero and the length is at most $pk$, all final products lie in $Y\setminus\{1\}$.
Their stabilizer has index $p^h$ with $1\le h\le t$.
All intermediate sets have trivial stabilizer modulo $p^h$, and the five initial residues are still distinct.
For $h<t$, \eqref{eq:highdeep} therefore yields at least $5+k-5-(2k/p^h-2)\ge p^h$ residues since $k\ge p^{h+1}$ and $p\ge5$.
For $h=t$ all $k-5$ insertions increase the size since $K_t=\{1\}$.
Thus all of $Y$ is attained, a contradiction.
\end{proof}

\begin{theorem}\label{thm:high}
If $p\ge5$ is prime and $p^j\mid n$ with $\ord_{p^j}(s)=\ord_n(s)=m$, then every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:lift}, Theorems~\ref{thm:prime} and~\ref{thm:square} and Proposition~\ref{prop:power}, it remains to consider the notation at the beginning of this section, with $p\ge5$, $|S|=n+da-1$ and $1\notin\Pi_{\le n}(S)$.
For the same $n$ and $a$ we first treat $d\le(p-1)/2$, then $d=p-1$, so the additional hypothesis of Lemma~\ref{lem:highP} holds when needed.

We first construct $a$ disjoint blocks of length at most $d$ over $G\setminus P$.
By Lemma~\ref{lem:highP}, the number of available elements is at least $da+b$, with $b=p(d-1)$ or $b=8$ for $(p,d)=(5,4)$.
After fewer than $a$ blocks have been formed, at least $d+b$ elements remain.
For $b=p(d-1)$ one of the $p$ conjugates of $\langle\psi(x)\rangle$ contains at least $d$ of their projections and these yield the next block.

For $(p,d)=(5,4)$ suppose that $12$ such elements contain no block of length at most four.
In the projection to $C_4=G/P$ each of $1,3$ occurs at most five times, and $2$ at most three times by Lemma~\ref{lem:onecoset} in $Q$, since the length of a zero sum with one nonzero value cannot be five.
Thus $1,3$ and two elements equal to $2$ occur.
These four elements have sum zero, and the corresponding elements in $Q$ form a product-one free sequence.
This contradicts Lemma~\ref{lem:form}, since in the nonconstant alternative an element of order four would be repeated.

After the $a$ blocks there remain at least $pk-1\ge(k-1)p+d-1$ positions, so we can form $k-1$ further blocks by Theorem~\ref{thm:prime}.
Of these $k+a-1$ blocks there are $k$ whose first entries have sum zero in $C_a$.
Indeed, Lemma~\ref{lem:cyclic} yields $k/a$ disjoint zero sums of length $a$ successively.
At least one of the $k$ blocks consists of elements of $G\setminus P$.
Hence by Lemma~\ref{lem:highmix} all $k$ blocks, denoted by $W_1,\ldots,W_k$, are over $H_c$ for some $c\in C_p$.
Each has length at most $d$, since a longer block over $H_c$ would have a proper projected zero sum.
We may assume $W_k$ has length at least two.

Let $R=S\cdot S_{H_c}^{[-1]}$.
By Lemma~\ref{lem:brord} for $H_c\cong G_{da,k,s}$ we have $|S_{H_c}|\le k+da-2$, since $k+da-1\le pk$.
Thus $|R|\ge(p-1)k+1$.
If $a<k$ or $d\le(p-1)/2$, we have $da+p-1\le(p-d)k$.
For $a<k$ use $a\le k/p$ and $k\ge p^2$, and for $2d\le p-1$ use $a\le k$.
By Lemma~\ref{lem:brord} in $G/Y\cong G_{da,p,s}$, a nonempty subsequence of $R$ of length at most $da+p-1$ has a product in $Y$.
Together with the $k$ blocks this contradicts Lemma~\ref{lem:highmix}, since the total length is at most $dk+da+p-1\le n$ and $W_k$ has a nonidentity projection in the stabilizer of $c$.
This proves the assertion except for $a=k$ and $d=p-1$.

For $a=k$ and $d=p-1$ we have $|S|-|S_P|\ge da+b\ge da+p-1$, and $|R|\ge(p-1)k+1$ contradicts Lemma~\ref{lem:exchange}.
\end{proof}

\subsection{The case \texorpdfstring{$p=3$}{p = 3}}

Let $p=3$ and $d=2$.
Thus $n=3k$, $k=3^t\ge9$, $a$ is a positive power of $3$ dividing $k$, and $Q$ is the dihedral group of order six.
For $g=x^u y^v$ let $\alpha(g)=u/2\bmod a$, where $2$ is invertible modulo $a$.
This extends $\alpha$ from $K$ to a homomorphism on $G$.
For $V=g_1\cdot\ldots\cdot g_l$ let $\alpha(V)=\sum_{j=1}^l\alpha(g_j)$.
This agrees with the notation for blocks.
We refer to elements of $G\setminus P$ as reflections and to elements of $P\setminus K$ as translations according to their projections to $Q$.
The three reflections of $Q$ have different fixed points.
Each reflection inverts the nonidentity translations of $Q$ by conjugation.

\begin{lemma}\label{lem:pack3}
Suppose that $1\notin\Pi_{\le3k}(S)$.
Let $V\mid S$ consist of $2j$ reflections and $3(k-j)+i$ elements of $P$, where $1\le j\le k$ and $0\le i\le j$.
Let $z=|V_K|$, let $t_1,t_2$ count the translations of the two kinds in $V$, and let $b=\min\{t_1,t_2\}$.
Assume the following conditions.
\begin{enumerate}
\item If $t_1+t_2\le1$, then $i\ge2$ and $|V|-|V_{H_c}|\ge2$ for every $c\in C_3$.
\item If $j=1$ or $j\ge k-1$, then $i+2z+b\ge2$.
\end{enumerate}
Then $\alpha(V)\ne0$.
\end{lemma}

\begin{proof}
Assume to the contrary that $\alpha(V)=0$.
We shall arrange the elements of $V$ in disjoint subsequences with products in $K$.
Since $|V|=3k-j+i\le3k$, it suffices by Lemma~\ref{lem:highmix} to obtain at least $k$ such subsequences involving a reflection and either a translation or reflections with two different fixed points.
In two cases we use the assertion for $k-1$ subsequences in that lemma.

We first describe the orders in $Q$ used in this proof.
A pair of reflections with equal projections has product $1$ in $Q$.
There is a pairing of the $2j$ reflections with at most one pair of different projections, by first pairing equal projections.
Inserting any $l\ge2$ translations into a pair of reflections permits product $1$ in $Q$.
Indeed, each translation can be placed before the pair or between its members.
Thus either sign is possible for each contribution in $C_3$, and two such choices already yield $C_3$.
For a pair with different projections one translation also suffices.

First let $t_1+t_2\le1$.
If there is just one translation, it can be included in a pair of different projections if there is such a pair in the pairing.
Otherwise there are two pairs corresponding to different fixed points, by the first hypothesis.
Interlacing these pairs yields a nonidentity translation, since the product of two different reflections in $Q$ has order three.
Including the translation of $V$ before or after the first reflection permits product $1$ in $Q$.

If there is no translation, the only case requiring a change of the pairing is that two of the three reflections of $Q$, say $g,h$, have odd multiplicities.
If the third reflection $f$ occurs, its multiplicity is at least two, and $gfhf=1$ since $fhf=g$.
Otherwise both odd multiplicities are at least three by the first hypothesis.
In this case $(gh)^3=1$.
These orders reduce the number of subsequences formed from the reflections by at most two.
Including $V_K$ as singletons, we have at least $j+z-2\ge k$ subsequences when $t_1+t_2=0$ and at least $j+z-1\ge k$ when $t_1+t_2=1$, since $i\ge2$.
The first hypothesis excludes containment in any $H_c$, contrary to Lemma~\ref{lem:highmix}.

Now let $t_1+t_2\ge2$.
In addition to the $j$ pairs of reflections and $z$ singletons, form $b$ pairs with opposite nonidentity translations in $Q$.
There remain $l=t_1+t_2-2b$ translations of one kind.
If all $j$ pairs of reflections have equal projections within each pair, form $\lfloor l/3\rfloor$ triples of translations.
For $l\equiv2\bmod3$ include the two other translations in a pair of reflections.
For $l\equiv1\bmod3$ and $l\ge4$ include the remaining translation and one triple in a pair of reflections.
If $l=1$, then $b\ge1$ since $t_1+t_2\ge2$, and we insert this translation and both members of one opposite pair into the same pair of reflections.
If instead one pair of reflections has different projections, include in it one, two or three translations so that the others of the $l$ translations form triples.
For $l=0$ include an opposite pair instead.
Thus the number obtained is
\[
 j+z+b+\lfloor l/3\rfloor
 = k+\lfloor(i+2z+b)/3\rfloor
\]
with a loss of one only for equal projections within each pair and $l\equiv1\bmod3$, or for a pair of different projections and $l\equiv0\bmod3$.

It remains to treat the two cases of loss with $i+2z+b<3$.
Since $l\equiv i+2z+b\bmod3$, this requires $i+2z+b=1$ in the first case and $i+2z+b=0$ in the second.
In particular $2\le j\le k-2$ by the second hypothesis.
Let $u$ be the common projection of the $l$ translations and let $g,h$ denote reflections of $Q$.
In the first case, if $i=1$ then $z=b=0$ and we use $u\,u\,g\,u\,u\,g$ in $Q$.
For $b=1$ we have $i=z=0$, and $3(k-j)-1$ translations project to $u$ and one to $u^{-1}$.
We separate the opposite pair and arrange its two members, another translation projecting to $u$ and a pair of reflections projecting to $g$ in the order $u^{-1}\,g\,u\,u\,g$ in $Q$.
The remaining $3(k-j-1)$ translations all project to $u$.
In the second case $i=z=b=0$ and the order is $u\,g\,u\,u\,h$, where $g\ne h$ and we may interchange $g,h$ to ensure $h=u g u^2$.
Since $gu=u^{-1}g$, each ordering has product $1$ in $Q$ and its initial products include a nonidentity translation followed by three different reflections.
In each case the other elements form $j-1$ pairs of reflections and $k-j-1$ triples of translations.
Both numbers are positive since $2\le j\le k-2$.
Thus the $k-1$ subsequences use all of $V$ and the sum of their first entries is $\alpha(V)=0$, contrary to Lemma~\ref{lem:highmix}.
\end{proof}

We also need a consequence of Lemma~\ref{lem:add} for sums of subsequences of a prescribed length.

\begin{lemma}\label{lem:fixed3}
Let $D$ be a sequence over $C_k$, where $k$ is a power of $3$.
Let $k-1\le l\le |D|-k+1$.
If some element of $C_k$ is not a sum of $l$ elements of $D$, there are a divisor $b>1$ of $k$ and a residue $u$ modulo $b$ such that at most $b-2$ elements of $D$ differ from $u$ modulo $b$.
\end{lemma}

\begin{proof}
Suppose that for each divisor $b>1$ at least $b-1$ elements of $D$ differ from every prescribed residue modulo $b$.
If $|D|$ is odd, remove one element preserving these inequalities.
Indeed, the residue classes containing exactly $|D|-(b-1)$ elements contain more than half of $D$ and are ordered by inclusion, since the divisors of $k$ are ordered by divisibility.
One element in the smallest such class suffices, and if there is no such class any element suffices.

Let $2r$ be the resulting length, with $r\ge k-1$.
Order the elements by their residues modulo $3$, within each residue by their residues modulo $9$, and so on up to $k$.
Pair position $j$ with position $j+r$ for $1\le j\le r$.
For each $b$ the pairs differing modulo $b$ number at least $b-1$.
In fact every residue class is consecutive, so if none contains more than $r$ elements all the pairs differ.
If a class contains more than $r$ elements, all the elements in the other classes are paired with elements of that class.
The sets of pairs differing modulo $b$ are ordered by inclusion as $b$ increases.
Thus we may retain $k-1$ pairs with at least $b-1$ pairs differing modulo $b$ for each $b$.

Taking one member of each retained pair yields all sums in $C_k$.
Otherwise the stabilizer of the sumset has index $b>1$ and by Lemma~\ref{lem:add} the sumset contains at least $1+(b-1)=b$ cosets, a contradiction.
There are $|D|-2(k-1)\ge l-(k-1)$ elements of the original sequence apart from these pairs, so appending $l-(k-1)$ of them proves the lemma.
\end{proof}

\begin{theorem}\label{thm:three}
If $3^j\mid n$ and $\ord_{3^j}(s)=\ord_n(s)=m$, every sequence of length $n+m-1$ over $G_{m,n,s}$ has a nonempty product-one subsequence of length at most $n$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:lift}, Theorems~\ref{thm:prime} and~\ref{thm:square} and Proposition~\ref{prop:power}, we may assume the notation at the beginning of this section.
Let $|S|=3k+2a-1$ and assume to the contrary that $1\notin\Pi_{\le3k}(S)$.
Let $E=S\cdot S_P^{[-1]}$ and $h=|E|$.
By Proposition~\ref{prop:power} for $P$ and Lemma~\ref{lem:brord} for $K$ and the $H_c$ we have
\begin{equation}\label{eq:threecounts}
 |S_P|\le3k+a-2,\qquad |S_K|\le k+a-2,\qquad |S_{H_c}|\le k+2a-2 .
\end{equation}
Indeed $K\cong G_{a,k,s^2}$ and $H_c\cong G_{2a,k,s}$, and $k+2a-1\le3k$.
Thus $h\ge a+1$.
By Lemma~\ref{lem:cyclic}, any sequence over $C_a$ of length $l+a-1$ with $a\mid l$ has a zero-sum subsequence of length $l$, by successively forming $l/a$ zero sums of length $a$.
The analogous assertion holds over $C_{2a}$ when $2a\mid l$.

\medskip
\noindent\textbf{Case 1.} $k+a-1\le |S_P|\le3k-3$.

There is a subsequence of $S_P$ of length $k$ with sum zero under $\alpha$.
Among the other $2k+2a-1$ elements of $S$ there is a subsequence of length $2k$ with sum of the exponents of $x$ equal to zero modulo $2a$.
Their concatenation $V$ satisfies $\alpha(V)=0$ and has an even number $2j$ of reflections.
We have $4\le2j\le2k$ by the bounds for $|S_P|$ and the first subsequence.
In Lemma~\ref{lem:pack3} we have $i=j\ge2$ and $|V|-|V_{H_c}|\ge2$ by \eqref{eq:threecounts}.
This is a contradiction.

\medskip
\noindent\textbf{Case 2.} $a+1\le |S_P|\le k+a-2$.

We have $h\ge2k+a+1$.
There is a subsequence $U\mid S_P$ with $2\le |U|\le a$ and $\alpha(U)=0$.
In fact, two elements with value zero suffice, and otherwise there are at least $a$ elements with nonzero values.
If there are at least $a+1$ translations, we may require $U$ to consist of translations.
In this case any $2k$ reflections of total value zero under $\alpha$, available by the bound for $h$, together with $U$ contradict Lemma~\ref{lem:pack3} with $j=k$ and $i=|U|$.

Suppose that there are at most $a$ translations.
By \eqref{eq:threecounts} at least $2k+1-a$ reflections have fixed point different from $c$ for every $c\in C_3$.
Restrict the number of reflections with any one fixed point to at most $2k-2$.
If at least two multiplicities decrease, there are still at least $4k-4$ reflections.
If just one decreases, there are still at least $2k-2+2k+1-a\ge2k+a-1$ reflections.
Thus $2k$ reflections with total value zero can be obtained under this restriction.
Together with $U$ they satisfy $|V|-|V_{H_c}|\ge2$ for their concatenation $V$.
Lemma~\ref{lem:pack3} yields the same contradiction.

\medskip
\noindent\textbf{Case 3.} $|S_P|\le a$.

Since $h\ge3k+a-1$, pairing reflections with equal projections yields at least $k+a-1$ blocks, unless $a=k$, $h=4k-1$ and all three multiplicities are odd.
In the latter case $|S_P|=k$.
A translation and two reflections of different projections among the three remaining reflections form a block of length three.
If there is no translation, one element of $S_K$ forms a block.
Thus there are $k+a-1$ blocks in all.
Among them there are $k$ blocks with total value zero in $C_a$.
By Lemma~\ref{lem:highmix} they are all over one $H_c$, since at most one is a singleton.
Hence $2k-1\le |S_{H_c}|\le k+2a-2$, so $a=k$.

Let $R=S\cdot S_{H_c}^{[-1]}$ consist of $e$ reflections and $t$ translations.
Then $e+t\ge2k+1$ and $t\le k$.
We can form at least $(5k-3)/6$ blocks in $R$ with at most $k/3$ of length three.
Indeed there are just two possible fixed points for the reflections in $R$.
If their multiplicities are not both odd, pairing equal reflections in $Q$ and using opposite pairs and triples of translations yields at least $\lfloor e/2\rfloor+\lfloor t/3\rfloor$ blocks.
If both are odd and $t\ge1$, include one translation with the two remaining reflections to obtain at least $e/2+\lfloor(t-1)/3\rfloor$ blocks.
Both counts are at least $(e+t)/2-t/6-7/6\ge 5k/6-2/3$, which suffices since the count is an integer.
When $t=0$ at least $k$ pairs are available.
The number of triples is at most $\lfloor t/3\rfloor$ or $1+\lfloor(t-1)/3\rfloor$, hence at most $k/3$.
Since $h\ge4k-1$, this contradicts Lemma~\ref{lem:exchange} after numbering a pair of reflections as $W_k$.

\medskip
\noindent\textbf{Case 4.} $|S_P|\ge3k-2$.

If $a<k$, then $a\le k/3$ and Lemma~\ref{lem:highP} with $c_0=a$ yields $|S_P|<2k+2a-2<3k-2$.
Hence $a=k$, $k+1\le h\le2k+1$ and there are at least $k$ translations by \eqref{eq:threecounts}.
Let $q=\min\{\lfloor h/2\rfloor,2k/3\}$.
Thus $(k+1)/2\le q\le2k/3$.

We first show that many elements of $S_P$ have a common value under $\alpha$.
Let $U_0$ consist of all elements of $S_P$ having a value of maximum multiplicity under $\alpha$.
Let $T\mid S_P$ consist of two translations, both from $U_0$ if possible.
Let $D$ be the sequence of the values under $\alpha$ on $S_P\cdot T^{[-1]}$, augmented by $q$ zeros, and let $l=3k-2q-2$.
We have $l\ge k-1$ and $|D|-l=|S_P|+3q-3k\ge k-1$.
If all elements of $C_k$ are sums of $l$ elements of $D$, let $W\mid E$ have length $2q$ and represent $-\alpha(W)-\alpha(T)$ by such a sum.
If this sum uses $r$ of the additional zeros, then the elements corresponding to the other $l-r$ positions, together with $T$ and $W$, contradict Lemma~\ref{lem:pack3} for $j=q$ and $i=q-r$.
Indeed $2\le q\le k-2$ and the two translations in $T$ are present.

By Lemma~\ref{lem:fixed3} at most $b-2$ elements of $D$ differ from some $u$ modulo a divisor $b>1$ of $k$.
For $u=0\bmod b$, at least $|S_P|-b\ge3k-b-2$ elements of $S_P$ lie in $\langle x^{2b},y\rangle$.
If $b=k$ this contradicts $|S_N|<2k-2$ in Lemma~\ref{lem:highP}.
If $3\le b\le k/3$, then $b+2k/b\le k$ since $k\ge9$.
Lemma~\ref{lem:highP} with $c_0=k/b$ yields a contradiction.
Thus $u\ne0\bmod b$, so that $q\le b-2$ by the additional zeros and consequently $b=k$.
At least $|S_P|-k+q\ge2k+q-2$ elements of $S_P$ have value $u$.
These comprise more than half of $S_P$, since $|S_P|\ge3k-2$ and at most $k-q$ values differ from $u$.
By \eqref{eq:threecounts} at least two of them are translations.
Therefore these elements constitute $U_0$ and $T\mid U_0$.

Let $R=S_P\cdot U_0^{[-1]}$ and $r=|R|$.
Counting the $q$ zeros and the elements of $R$ in $D$, we obtain
\begin{equation}\label{eq:threeexception}
 r\le k-q-2,\qquad |U_0|\ge |S_P|-k+q+2\ge 2k+2k/3-2 .
\end{equation}
For the last inequality, if $q<2k/3$ then $h<4k/3$ and $|S_P|=5k-1-h\ge 11k/3$.
If $q=2k/3$, use $|S_P|\ge3k-2$.
Lemma~\ref{lem:highP} with $c_0=k/3$ shows that $3\nmid u$.

We now select reflections in pairs, allowing two possible lengths for the part over $P$ corresponding to each pair.
Let $W_1,\ldots,W_q$ be any disjoint pairs from $E$.
For $W_s$ allow the two contributions $\alpha(W_s)-3u$ and $\alpha(W_s)-2u$.
For each $g\mid R$ allow the contribution $\alpha(g)-u$.
Each pair and each element of $R$ may also be omitted.
Among the selections with sum zero let one have the maximum number of pairs and individual elements in total, say $j$ pairs and $r'$ elements of $R$.
The empty selection is allowed.
For every remaining pair the two contributions are distinct and nonzero, by $u\ne0$ and maximality.
A nonempty selection among the remaining pairs and elements cannot have sum zero.
By \eqref{eq:unique} for their sets of contributions together with $0$,
\[
 1+2(q-j)+r-r'\le k,\qquad
 2j+r'\ge 2q-k+1+r\ge r+2 .
\]
In particular $j\ge1$.

Let $i$ of the $j$ pairs contribute $\alpha(W_s)-2u$.
In addition to the $2j$ reflections and the $r'$ elements of $R$, we can include $3(k-j)+i-r'$ elements of $U_0$ since
\[
 k-r\le3(k-j)+i-r'\le3k-2j-r'\le3k-2-r\le |U_0|.
\]
The resulting sequence $V$ has sum zero under $\alpha$, since this sum differs from the sum of the contributions by $3ku=0$.
We may include at least two translations from $U_0$ by \eqref{eq:threeexception}.
If $j\ge2$, Lemma~\ref{lem:pack3} yields a contradiction since $j\le q\le k-2$.

For $j=1$ the inequality $2j+r'\ge2q-k+1+r$ implies $q=(k+1)/2$, so $h\le k+2$.
Now $|U_0|\ge4k-3-(k-5)/2$ by \eqref{eq:threeexception}.
If $U_0$ has an element of $K$, we may include it as well as the two translations.
Otherwise $U_0$ has at least two translations of each kind.
Indeed all translations of one kind in $U_0$ are in the same subgroup of index three in $P$.
Under $P\to C_3^2$, $x^{2i}y^v\mapsto(i,v)\bmod3$, they correspond to one nonzero vector.
The inverse image of its span contains an element of order $3k$, since $3\nmid v$.
By Proposition~\ref{prop:power} there are at most $3k+k/3-2$ elements of $S$ in this subgroup, whereas $|U_0|-1>3k+k/3-2$.
Since $k-r\ge(k+5)/2$, we can include two translations of each kind in this case.
Thus the second hypothesis of Lemma~\ref{lem:pack3} also holds for $j=1$.
The resulting contradiction completes the proof.
\end{proof}

\section{Proof of the main theorem}\label{sec:mixed}

\subsection{Short products over a union of cosets}

We first bound the length needed over $G_{d,q,s}$ when $q$ is prime and $d$ is a proper divisor of $q-1$.
Let $N=\langle y\rangle$ and let $\varphi:G_{d,q,s}\to C_d$ be the natural homomorphism with kernel $N$.

\begin{lemma}\label{lem:outerprime}
Let $q$ be prime, $\ord_q(s)=d$ and $2\le d\le(q-1)/2$.
Let $V$ be a sequence over $G_{d,q,s}\setminus N$ such that
\[
 |V|\ge
 \begin{cases}
  4q+(3d-2)/2 &\text{if }d\text{ is odd},\\
  7q+(3d-2)/2 &\text{if }d\text{ is even}.
 \end{cases}
\]
Then $V$ has a nonempty product-one subsequence of length at most $(q+d)/2$.
\end{lemma}

\begin{proof}
Let $l=\lfloor(q+d)/2\rfloor$, let $a=(q-1)/d$ and assume to the contrary that $1\notin\Pi_{\le l}(V)$.
Each of the $q$ conjugates of $\langle x\rangle$ contains at most $d-1$ elements of $V$, so $d\ge7$ for odd $d$ and $d\ge10$ for even $d$.
If $c\in C_d\setminus\{0\}$ has order $o$, then
\begin{equation}\label{eq:outercap}
 \mathsf v_c(\varphi(V))\le q+o-2 .
\end{equation}
Indeed $o$ equal elements with projection $c$ would have product $1$.
If there are at least $q+o-1$ positions with projection $c$, distribute them into $o$ nonempty sets, with distinct elements in each set, by listing equal elements consecutively and distributing the list cyclically.
The exponents of $y$ in the products formed with one member from each set are sums of elements of $o$ sets multiplied by powers of $s$.
The sum of the cardinalities is at least $q+o-1$, so Lemma~\ref{lem:add} yields all of $C_q$, a contradiction.

Successively form disjoint nonempty subsequences of minimum length with zero-sum projection under $\varphi$, stopping before their total length exceeds $l$.
Let $R$ be the remaining sequence and $r$ the minimum positive length of a zero-sum subsequence of $\varphi(R)$, which exists since $|R|\ge (7q+2d-2)/2>d$.
The lengths are nondecreasing, so at least $\lfloor l/r\rfloor$ subsequences of lengths at most $r$ have been formed, with products in $N\setminus\{1\}$.

For $c\in C_d$ let $v_c=\mathsf v_c(\varphi(R))$.
We have
\begin{equation}\label{eq:outertrunc}
 \sum_{c\in C_d}\min\{v_c,r-1\}\le d-1 .
\end{equation}
Indeed restrict each multiplicity to at most $r-1$ and distribute these positions into $r-1$ sets with distinct projections in each.
Adjoin zero to each set of projections.
The only representation of zero in the sumset uses zero from every set by the definition of $r$, so \eqref{eq:unique} yields \eqref{eq:outertrunc}.

Let $c$ have maximum multiplicity $v$ among the elements of order at least three in $\varphi(R)$ and let $o=\ord(c)$.
If $d$ is even, at most $q$ positions have projection of order two by \eqref{eq:outercap}.
The number of positions of order at least three in $\varphi(R)$ is therefore at least $(7a/2+1)d$, and at least $(11a/2+1)d$ for even $d$.
By \eqref{eq:outertrunc}, $v\ge r$.
Since restricting each of these multiplicities to at most $r-1$ retains at least the proportion $(r-1)/v$, we have
\begin{equation}\label{eq:outervr}
 r-1\le\frac{(d-1)v}{(7a/2+1)d}<\frac v8,
\end{equation}
since $a\ge2$.
For even $d$ the same argument yields $r-1<v/12$.

For an ordered product in $N$ over $R$, each of the subsequences already formed may be omitted or inserted after any initial product.
Distinct initial products modulo $N$ yield distinct conjugates of each nonidentity element of $N$, since $\ord_q(s)=d$.
These contributions are independent since $N$ is abelian.

\medskip
\noindent\textbf{Case 1.} $v\ge o$.

An ordering of $o$ elements with projection $c$ has product in $N$, so $r\le o$.
Its initial products induce all multipliers in the subgroup $H$ of the units modulo $q$ of order $o$.
For every available insertion the possible contributions, including omission, form a set $\{0\}\cup wH$ in the additive notation for $C_q$, with $w\ne0$.
The sumset of $j\ge1$ such sets has cardinality at least $\min\{q,1+(2j-1)o\}$.
Indeed each sumset contains zero and is invariant under multiplication by $H$, so its size is congruent to $1$ modulo $o$.
No set $\{0\}\cup wH$ is an arithmetic progression.
The sum of its elements and the sum of their squares are zero modulo $q$ since $o\ge3$.
An arithmetic progression of length $o+1$ with difference $u\ne0$ and sum zero has sum of squares $u^2(o+1)((o+1)^2-1)/12\ne0\bmod q$, since $o+1\le q-2$.
By Lemma~\ref{lem:add}, after the first set every addition increases the size by at least $2o$ unless the whole group is attained.
In fact equality in the Cauchy--Davenport bound for a sumset of size at most $q-2$ would contradict Vosper's theorem, and size $q-1$ is excluded by the congruence.

Let $D=(q-1)/o$, $h=\lfloor v/o\rfloor$ and $j=\lceil(D-h+2)/2\rceil$.
By \eqref{eq:outercap}, $1\le h\le D$.
The distribution in \eqref{eq:outercap} yields at least $v-o+1>(h-1)o$ products of $o$ elements with projection $c$, hence at least $ho$ by cyclic permutation.
Since the proper initial sums run through $\langle c\rangle$ in every ordering, the contributions from the same $j$ subsequences form a common set of size at least $\min\{q,1+(D-h+1)o\}>q-ho$.

It suffices to check $2(o+jr)\le q+d$, so that $j$ insertions are available.
For $h=1$, \eqref{eq:outervr} yields $r-1<(d-1)/4$, so $4r\le d+1$ for odd $d$.
For even $d$ we have $r-1<v/12<d/6$ and $d\ge10$, with the same conclusion.
Thus $2(o+jr)\le2o+(D-2)o+4r\le q+d$.
For $h=2,3$ we have $r-1<v/8<o/2$, so $2r\le o+1$.
If $D$ is even, then $2j\le D$ and $2(o+jr)\le2o+(D-2)o+2r\le q+d$.
If $D$ is odd, then $o$ is even and $D\ge3$, so $2(o+jr)\le2o+(D+1)o/2\le(D+1)o$.
For $h\ge4$ we have $2j\le D-1$ and $r\le o$.
In all cases the two sets of products have cardinalities with sum greater than $q$, so some product can be cancelled, a contradiction.

\medskip
\noindent\textbf{Case 2.} $v<o$.

Let $b=4r-3$ and $t=\lceil v/4\rceil$.
By \eqref{eq:outervr}, $r-1<v/8$, so $v\ge8r-7\ge9$ and $b+t\le v$.
We form an ordering starting with $b$ elements with projection $c$ and continuing with at most $t$ elements so that the product lies in $N$.
Among the projections of order at least three in $\varphi(R)$, restricting each multiplicity to at most $t$ retains at least $8dt/v\ge2d$ positions.
We may do this after reserving the first $b$ elements since $v-b\ge t$.
Distribute the projections into $t$ sets with distinct elements in each and with $c$ in each set, and adjoin zero to each set.
Let $J$ be the stabilizer of their sumset and let $i=[C_d:J]$.
If $c\notin J$, each set accounts for at least two cosets and hence $i\ge t+2$ by Lemma~\ref{lem:add}.
But the number of cosets in the sumset is then at least $1+2d/|J|-t=1+2i-t>i$, a contradiction.
Thus $c\in J$ and $-bc$ is in the sumset, proving the assertion on the ordering.

The initial products of its first $b$ elements, including the empty product, permit $b+1$ multipliers since $b<o$.
Let $j=\lceil(q-1)/(b+1)\rceil$.
Since $ad=q-1$ and $b+1=4r-2$ are even, $j\le1+(ad-2)/(4r-2)$.
Since $v\le d-1$, we obtain
\[
 b+t+jr\le5r-3+(d+2)/4+(ad-2)r/(4r-2)\le(q+d)/2.
\]
For $r\ge3$ the last inequality follows from $r\le(d+6)/8$, $r/(4r-2)\le3/10$ and $(8a-15)d\ge6$.
For $r=2$ it reduces to $(2a+3)d\ge76$, since $d\ge11$.
Indeed $d\ge v+1\ge10$, and $d=10$ would imply $1=r-1<v/12\le9/12$, a contradiction.
Thus $j$ subsequences are available for insertion and their contributions yield all of $N$ by Lemma~\ref{lem:add}, since $j(b+1)\ge q-1$.
This contradicts $1\notin\Pi_{\le l}(V)$.
\end{proof}

We also need a bound for a higher power of $q$.

\begin{lemma}\label{lem:outerpower}
Let $q$ be an odd prime, $u$ a positive power of $q$, $d=\ord_q(s)>1$ and $\ord_{qu}(s)=du$.
If $V$ is a sequence over $G_{du,qu,s}\setminus\langle x^d,y\rangle$ with $1\notin\Pi_{\le du}(V)$, then $|V|\le d(3u-3)+q(d-1)$.
\end{lemma}

\begin{proof}
Reduce the two exponents modulo $d,q$, with kernel $K=\langle x^d,y^q\rangle$.
In $G_{d,q,s}$ each projection of an element of $V$ belongs to one of the $q$ conjugates of $\langle x\rangle$.
In each conjugate form disjoint subsequences with minimal product-one projections as long as possible.
Let $W_1,\ldots,W_l$ be the corresponding subsequences over $G_{du,qu,s}$.
Each has length between two and $d$, all its products belong to $K$, and at most $q(d-1)$ positions of $V$ remain.
Let $z_i\in\pi(W_i)$ for $i\in[1,l]$.

We have $K\cong G_{u,u,s^d}$, where $s^d\equiv1\bmod q$.
For every multiplier congruent to $1$ modulo $q$, every sequence of length $3u-2$ over such a group has a nonempty product-one subsequence of length at most $u$.
Indeed reduction of the two exponents modulo $q$ maps $K$ onto $C_q^2$ and its kernel has the same form with $u/q$ in place of $u$ and multiplier $s^{dq}$.
When $u=q$ the assertion is Lemma~\ref{lem:cyclic}.
For $u>q$, Lemma~\ref{lem:cyclic} in $C_q^2$ yields $3u/q-2$ disjoint nonempty subsequences of length at most $q$ with products in the kernel, since before the last one at least $3q-2$ positions are available.
Induction on $u$ yields the assertion.
Consequently $l\le3u-3$, so $|V|\le d(3u-3)+q(d-1)$.
\end{proof}

\subsection{A minimal counterexample}

We prove Theorem~\ref{thm:main} by contradiction.
Let $G=G_{m,n,s}$ be a counterexample of minimum order and let $|S|=n+m-1$ and $1\notin\Pi_{\le n}(S)$.
By Lemma~\ref{lem:lift} we have
\begin{equation}\label{eq:minimal}
 \ord_{n/p}(s)<m\qquad\text{for every prime }p\mid n
\end{equation}
whenever $n$ is composite.
If $n=p^e$ and $\ord_p(s)=1$, then $m$ is a power of $p$ and Theorem~\ref{thm:power} yields a contradiction.
For $n=p^e$ and $\ord_p(s)>1$ the assertion follows from Theorems~\ref{thm:prime}, \ref{thm:square}, \ref{thm:high} and~\ref{thm:three}.
Thus $n$ has at least two prime divisors.

We first exclude a factor $4$ for which the action modulo the other factor has odd order.

\begin{lemma}\label{lem:fourfactor}
We have $v_2(n)\ne 2$.
\end{lemma}

\begin{proof}
Assume to the contrary that $n=4k$ with $k>1$ odd.
By \eqref{eq:minimal}, $s\equiv-1\bmod4$, $a=\ord_k(s)$ is odd and $m=2a$.
Thus $2\le a\le(k-1)/2$, since $a=1$ would contradict \eqref{eq:minimal} at any prime divisor of $k$ and $2a$ divides the order of the group of units modulo $k$.
Let $P=\langle x^2,y\rangle$, $K=\langle x^2,y^4\rangle$, $U=\langle y^k\rangle$ and $E=S\cdot S_P^{[-1]}$.
We have $P/U\cong K\cong G_{a,k,s^2}$ and $\ord_k(s^2)=a$.

Let $h=|E|$.
In $G/K\cong G_{2,4,-1}$ the elements of $E$ project to four possible involutions.
If $h\ge2a+1$, pairing equal projections yields at least $\lceil(h-4)/2\rceil\ge a-1$ disjoint pairs with products in $K$.
After $a-1$ such pairs exactly $4k+1$ elements remain, so Lemma~\ref{lem:primecomp} yields $k$ further disjoint nonempty subsequences of length at most four with products in $K$.
By minimality of $G$, some nonempty subsequence of the $k+a-1$ products has product $1$ and length at most $k$, requiring at most $4k$ elements of $S$, a contradiction.

We next form an ordering of a subsequence $W\mid S$ with product in $U$, containing an element of $E$ and satisfying $|W|\le 2k$ and $|W_P|\le k$.
Pair the elements of $E$ arbitrarily and mark the $\lfloor h/2\rfloor$ resulting products in $P$.
Since $h\le2a$, these products together with $S_P$ have length $4k+2a-1-\lceil h/2\rceil\ge4k+a-1$.
By minimality of $G$ in $P/U$ we can successively form four disjoint nonempty subsequences of length at most $k$ with products in $U$.
At least one of them contains a marked product, since otherwise some nonempty subsequence of the four products in $U$ would yield a product-one subsequence of $S$ of length at most $4k$.
Expanding the pairs in a subsequence containing a marked product yields the required $W$.

At least $3k-1\ge 2k+a-1$ elements of $S_P$ remain after forming $W$.
By minimality of $G$ in $P/U$ we obtain two more disjoint nonempty subsequences of length at most $k$ with products $z_1,z_2\in U\setminus\{1\}$.
They cannot both have order two since then $z_1z_2=1$.
The first element of $E$ in the ordering of $W$ completes an initial product which acts by inversion on $U$.
Omission and insertion before the ordering or just after this initial product permit the independent contributions $\{1,z_i,z_i^{-1}\}$ on the left for $i=1,2$.
Since at least one $z_i$ has order four, the product of the two sets is $U$.
We can therefore cancel the product of $W$ within length $2k+2k=n$, a contradiction.
\end{proof}

Now $s\not\equiv1\bmod\operatorname{rad}(n)$.
Otherwise \eqref{eq:minimal} forces $p^2\mid n$ for every prime $p\mid n$, contrary to Lemmas~\ref{lem:fourfactor} and~\ref{thm:nil}.
If some prime occurs in $n$ to exponent one, let $q$ be the smallest such prime.
Then $\ord_q(s)>1$ by \eqref{eq:minimal}.
Otherwise let $q$ be the largest prime divisor of $n$ with $\ord_q(s)>1$.
In either case $q$ is odd.
Let
\[
 n=qut=qk,\quad u=q^{v_q(n)-1},\quad k=ut,\quad
 d=\ord_q(s),\quad dc=\ord_{qu}(s),\quad m=da=dcb .
\]
The kernel of reduction of the units modulo $qu$ to the units modulo $q$ has order $u$, so $c\mid u$.
Since $\ord_n(s)=m$, we have $b=\ord_t(s^{dc})$.
By \eqref{eq:minimal}, $b>1$.
Thus $a=bc<ut=k$.
For even $d$ we also have
\begin{equation}\label{eq:aeven}
 a\le k/2 .
\end{equation}
Indeed, for even $t$ the group of units modulo $t$ has at most $t/2$ elements.
For odd $t$ the squares of units form a subgroup of order at most $(t-1)/2$, since $1$ and $-1$ have the same square.

Let
\[
 P=\langle x^d,y\rangle,\qquad U=\langle y^k\rangle,\qquad
 K=\langle x^d,y^q\rangle,\qquad J=P/U\cong K\cong G_{a,k,s^d}.
\]
We have $G/K\cong G_{d,q,s}$ by reduction of the two exponents modulo $d,q$.
The subgroup $U$ has order $q$ and $P$ is its centralizer in $G$.
For $u=1$ we have $\ord_k(s^d)=a$, so the assertion of Theorem~\ref{thm:main} holds in $J$ by minimality of $G$.
For $u>1$ we have
\begin{equation}\label{eq:dropq}
 q\mid c,\qquad q\nmid b,\qquad \ord_k(s^d)=a/q .
\end{equation}
Indeed \eqref{eq:minimal} implies that reduction from $qu$ to $u$ decreases the order, necessarily by the factor $q$, and $v_q(\ord_t(s))<v_q(c)$ since $m=\lcm(dc,\ord_t(s))$.
Hence $\ord_k(s)=m/q$ and \eqref{eq:dropq} follows.
For instance, $(m,n,s)=(12,432,35)$ satisfies $\ord_{16}(35)=4$ and $\ord_{27}(35)=6$, so $\ord_{432}(35)=12$.
Moreover $\ord_{216}(35)=6$ and $\ord_{144}(35)=4$, as required in \eqref{eq:minimal}.
Then $q=3$, $c=3<u=9$, $k=144$, $d=2$ and $\ord_{144}(35^2)=2<a=6$.
For $u>1$ the action in $J$ is not faithful, so we cannot invoke minimality directly in $J$.

We shall use
\begin{equation}\label{eq:dJ}
 \dd_j(J)=jk+a-2\qquad (j\ge1).
\end{equation}
This is a special case of \cite[Proposition~9.1]{Brescia26}, since the kernel of the action has order $1$ or $q$, with $s^d\equiv1\bmod q$ and $v_q(a)=v_q(c)\le v_q(k)$ for $u>1$.
We include a proof from the minimality of $G$ and Lemma~\ref{lem:cyclic}.
For $0\le i\le v_q(c)$ let $J_i=G_{a/q^i,k/q^i,s^{dq^i}}$.
For $q^i=c$ the action is faithful since $\ord_t(s^{dc})=b=a/c$ and $t\mid k/c$.
Thus repeated use of the short product-one assertion in $J_i$, which has smaller order than $G$, yields $\dd_j(J_i)\le j k/q^i+a/q^i-2$.
For $q^i<c$, reduction of both exponents modulo $q$ maps $J_i$ onto $C_q^2$ with kernel isomorphic to $J_{i+1}$.
Let $l=(jk+a)/q^{i+1}-1$.
From $q(l+1)-1$ elements of $J_i$, Lemma~\ref{lem:cyclic} yields $l-1$ disjoint nonempty subsequences of length at most $q$ with products in the kernel, since before the last of them at least $3q-1$ positions are available.
At least $2q-1$ elements remain, so we obtain one more nonempty subsequence with product in the kernel.
By descending induction, the $l$ products have $j$ disjoint nonempty product-one subsequences, which lift to $J_i$.
This proves the upper bound in \eqref{eq:dJ} for $J=J_0$.
For the lower bound the sequence consisting of $a-1$ elements equal to $x^d U$ and $jk-1$ elements equal to $yU$ has no $j$ disjoint nonempty product-one subsequences.

\subsection{The number of elements in \texorpdfstring{$G\setminus P$}{G minus P}}

Let $E=S\cdot S_P^{[-1]}$ and $h=|E|$.
The group $P\cong G_{a,n,s^d}$ has $\ord_n(s^d)=a$ and smaller order than $G$.
Hence $|S_P|\le n+a-2$ and $h\ge m-a+1$.
We first bound $h$ from above using $G/K$.
For $h>m$ let $\Delta=h-m$ and $z=\lfloor\Delta/q\rfloor$.

\begin{lemma}\label{lem:smallh}
Let $u=1$ and $h>m$.
Then $d\le(q-1)/2$, $z\le k/2$ and $\Delta+a-1\le(q-1)k/2$.
For $q=7$ we have $z\le1$.
\end{lemma}

\begin{proof}
There do not exist $a-1$ disjoint nonempty subsequences of $S$ of length at most $d$ with products in $K$.
Otherwise at least $qk+d-1$ positions would still be available and Theorem~\ref{thm:prime} in $G/K$ would yield $k$ further disjoint nonempty subsequences of length at most $q$ with products in $K$.
By minimality of $G$ in $K$, a nonempty subsequence of the $k+a-1$ products would have product $1$ and length at most $k$, requiring at most $qk=n$ elements of $S$.

After forming a maximum number of such subsequences of length at most $d$, let $T$ and $V$ be the remaining subsequences of $S_P$ and $E$.
Then
\begin{equation}\label{eq:Vbound}
 |T|+|V|\ge n+2d-1,\qquad |V|\le q(d-1),\qquad
 \Delta\le q(d-1)-2d .
\end{equation}
Indeed each element of $V$ projects in $G/K$ to a nonidentity element of one of the $q$ conjugates of $\langle xK\rangle$, and each conjugate contains at most $d-1$ projections.
This description follows from \eqref{eq:mul}, since $s^i-1$ is a unit modulo $q$ for $1\le i<d$.
Every element of $T$ projects to a nonidentity element of $\langle yK\rangle$.

Suppose first that $d=q-1$.
For $q=3$ we have $\Delta<0$ by \eqref{eq:Vbound}, so $d\ge4$.
We have $k\ge5$, since for squarefree $n$ we have $k\ge q$ by the choice of $q$, and otherwise $k$ is divisible by a prime square and $k\ne4$ by Lemma~\ref{lem:fourfactor}.
Therefore $|T|+|V|\ge 5q+2d-1\ge6q-2$, and Lemma~\ref{lem:fullbound} in $G/K$ yields $|V|\le2d-1$.
This contradicts $|V|\ge h-(a-2)d\ge2d+1$.

We may therefore assume $d\le(q-1)/2$.
If $k\ge q$, then $\Delta\le (q-3)k/2$ by \eqref{eq:Vbound}, which suffices since $a<k$.
For $d=2$ we have $\Delta\le q-4$ and $z=0$, which also suffices since $k\ge 2$.
For $q=7$ we have $\Delta\le8$ in either case of $d=2,3$.

Let $k<q$ and $3\le d\le(q-1)/2$.
Then $k$ is divisible by a prime square, by the choice of $q$, and $k\ge8$ by Lemma~\ref{lem:fourfactor}.
Thus $k-a\ge3$, since if $p^2\mid k$ the order of the group of units modulo $k$ is at most $k-k/p$ and $k/p\ge3$.
For even $d$ we have $k-a\ge6$ by \eqref{eq:aeven} when $k\ge12$.
The only smaller possibilities are $8,9$.
For $k=8$ the square of every unit is $1$, contrary to $a>1$, and for $k=9$ we have $a\le3$ for even $d$.

Let $l=\lfloor(q+d)/2\rfloor$.
Every family of disjoint nonempty subsequences of length at most $l$ with products in $K$ has at most $2a-3$ members.
Indeed, if there are $2a-2$ such subsequences, at least $qk+da-1-(a-1)(q+d)=(k-a+1)q+d-1$ elements remain.
By Theorem~\ref{thm:prime} in $G/K$ we obtain $k-a+1$ further subsequences of length at most $q$.
The $k+a-1$ products in $K$ yield a contradiction as before.

After any such family has been formed, at least $(q-1)/2$ elements of $S_P$ are available.
Otherwise extend the family to a maximal one.
The remaining sequence has length at least $qk+da-1-(2a-3)(q+d)/2=(k-a+3/2)q+3d/2-1$.
After excluding the fewer than $(q-1)/2$ remaining elements in $P$, Lemma~\ref{lem:outerprime} in $G/K$ yields a further subsequence of length at most $l$, a contradiction.
Indeed $k-a\ge3$ for odd $d$ and $k-a\ge6$ for even $d$.

We construct such a family until fewer than $d$ elements of $E$ remain.
First use all elements of $S_K$ as singletons.
Whenever at least $d$ elements of $E$ remain, there is a subsequence of length $r\in[2,d]$ with minimal zero-sum projection in $G/P$.
Of the available elements of $S_P$ at least $(q-1)/2$ still project to nonidentity elements of $\langle yK\rangle$.
By insertion at the $r$ distinct proper initial sums as above, at most $\lceil(q-1)/r\rceil$ of them suffice for a product in $K$.
The total length is at most $l$ since $r+\lceil(q-1)/r\rceil\le(q+3)/2\le l$, where $(r-2)((q-1)/2-r)\ge0$.
Thus $h\le(2a-3)d+d-1$ and $\Delta\le(a-2)d-1$.
This proves $z\le k/2$ and $\Delta+a-1\le(q-1)k/2$, since $a<k<q$ and $d\le(q-1)/2$.
\end{proof}

For $u>1$ we have $t\ge8$ by the choice of $q$ and Lemma~\ref{lem:fourfactor}, since every prime divisor of $t$ occurs to exponent at least two.

\begin{lemma}\label{lem:largeh}
Let $u>1$ and $h>m$.
Then $z\le k/2$ and $\Delta+a-1\le(q-1)k/2$.
If $c=u$, then $z\le k/4$.
If $c<u$, then $a\le k/q$ and, for even $d$, $a\le k/(2q)$.
\end{lemma}

\begin{proof}
First let $c=u$.
Reduction of the two exponents modulo $du,qu$ yields a homomorphism onto $G_{du,qu,s}$ with kernel $\langle x^{du},y^{qu}\rangle\cong G_{b,t,s^{du}}$.
There are at most $b-2$ disjoint nonempty subsequences of $S$ of length at most $du$ with products in this kernel.
Otherwise, after forming $b-1$ such subsequences, at least $qut+du-1$ elements remain.
By minimality of $G$ in $G_{du,qu,s}$ we obtain $t$ further disjoint nonempty subsequences of length at most $qu$ with products in the kernel.
Since $\ord_t(s^{du})=b$, minimality of $G$ in the kernel yields a nonempty product-one subsequence of at most $t$ of the $t+b-1$ products, requiring at most $qut=n$ elements.
After forming a maximum number of the subsequences of length at most $du$, Lemma~\ref{lem:outerpower} bounds the number of remaining elements of $E$ by $d(3u-3)+q(d-1)$.
Thus
\[
 \Delta\le (b-2)du+d(3u-3)+q(d-1)-d a
 =d(u-3)+q(d-1)<2du\le(q-1)k/4 .
\]
For $q\ge5$ we have $a<k$, and for $q=3$ we have $a\le k/2$ by \eqref{eq:aeven}.
This proves the required bounds.

Next let $c<u$.
Then $q^2\mid u$ by \eqref{eq:dropq}, and $c\le u/q$.
Since $b<t$ and $b\le t/2$ for even $d$, the asserted bounds for $a=bc$ follow.
Let $j=\lceil q(a-1)/(q-d)\rceil$, so $j\le q(a-1)\le k$.
We claim that there are at most $j-1$ disjoint nonempty subsequences of length at most $d$ with products in $K$.
Indeed, after forming $j$ such subsequences we can form $k+a-1-j$ further disjoint nonempty subsequences of length at most $q$ with products in $K$ by Theorem~\ref{thm:prime} in $G/K$, since
\[
 jd+(k+a-1-j)q\le qk=n,\qquad |S|\ge n+d-1 .
\]
By \eqref{eq:dJ} for $K\cong J$, a nonempty subsequence of these $k+a-1$ products is product-one, a contradiction since the total length in $S$ is at most $n$.

After forming a maximum number of the subsequences of length at most $d$, at most $q(d-1)$ elements of $E$ remain, by the $q$ conjugates of $\langle xK\rangle$ in $G/K$.
Thus
\[
 \Delta\le (j-1)d+q(d-1)-da
 < \frac{d^2a-qd}{q-d}+q(d-1).
\]
For $d=q-1$ this yields $\Delta+a < ((q-1)^2+1)k/(2q)-q\le(q-1)k/2$.
For $d\le(q-1)/2$ we have $q\ge5$ and $q^2\le k/8$, so $\Delta<qa/2+q^2/2\le9k/16$.
In both cases we obtain $z\le k/2$ and $\Delta+a-1\le(q-1)k/2$.
\end{proof}

\subsection{The length of the product}

We need an ordering of $W\mid S$ with product in $U$ in which $r$ consecutive positions form a subsequence of $E$ with minimal zero-sum projection in $G/P$.
For $i=\lceil(q-1)/r\rceil$ we require
\begin{equation}\label{eq:room}
 |W|+ik+a-1\le n,\qquad |W_P|+ik+a-1\le |S_P|.
\end{equation}
The second inequality ensures that $S_P\cdot W_P^{[-1]}$ contains $ik+a-1$ elements.
By \eqref{eq:dJ} with $j=i$, these contain $i$ disjoint nonempty subsequences with products in $U$.
The first inequality bounds their total length together with $W$ by $n$, so none of their products is $1$.
The $r$ initial products ending just before the indicated positions have distinct projections in $G/P$ by minimality.
Since $\ord_q(s)=d$, insertion at these places or omission permits $r+1$ distinct contributions per subsequence, independently since $U$ is normal and abelian.
Lemma~\ref{lem:add} and $ir\ge q-1$ yield all of $U$, cancelling the product of $W$ within length $n$, a contradiction.

For $h\le m$ the first inequality in \eqref{eq:room} implies the second since $|S_P|\ge n-1$ and $|W|-|W_P|\ge r\ge2$.
For $h>m$ we have $|S_P|=n-1-\Delta$ and shall bound $|W_P|$ separately.
Let $w=|J'|=k/\gcd(k,s^d-1)$, since $J'$ is generated by the coset of $y^{s^d-1}$ and the quotient by this cyclic subgroup is abelian.
For $u>1$ we have $w\le k/q$.

\begin{lemma}\label{lem:cost}
Let $2\le r\le d$ and $i=\lceil(q-1)/r\rceil$.
Then
\begin{align}
 ra &\le(q-1-i)k &&\text{if }u=1,\ h\le m,\label{eq:cost1}\\
 (r+1)a+2w &\le(q-1-i)k &&\text{if }u>1,\ h\le m,\label{eq:cost2}\\
 (r+1)a+(r-1)z-2 &\le(q-1-i)k &&\text{if }h>m.\label{eq:cost3}
\end{align}
\end{lemma}

\begin{proof}
For \eqref{eq:cost1}, if $d\le(q-1)/2$, then $r+i\le(q+3)/2\le q-1$.
For $d=q-1$ we have $a\le k/2$ and $r/2+i\le q-1$.
The latter inequality holds at $r=q-1$ and for $r\le q-2$ it follows from $r/2+(q-1)/2\le q-1$.

We verify \eqref{eq:cost2} and \eqref{eq:cost3} first for $q\ge11$.
We have $z\le k/2$ for $h>m$ by Lemmas~\ref{lem:smallh} and~\ref{lem:largeh}.
For $d\le(q-1)/2$ the two left sides are at most $(3r+1)k/2$, since $a<k$ and $2/q\le(r-1)/2$.
For $d=q-1$, the condition $h>m$ requires $u>1$ by Lemma~\ref{lem:smallh}.
Both left sides are at most $(3r+1)k/4$ by \eqref{eq:aeven} and $2/q\le(r-1)/4$.
Indeed for \eqref{eq:cost3} we have either $z\le k/4$ or $a\le k/(2q)$ by Lemma~\ref{lem:largeh}, and $(r+1)/(2q)+(r-1)/2\le(3r+1)/4$.
For $2\le r\le(q-1)/2$, $(r-2)((q-1)/2-r)\ge0$ implies $i+r\le(q-1)/2+2$.
Thus $(3r+1)/2+i\le3(q-1)/4+5/2\le q-1$.
For $r>(q-1)/2$ we have $d=q-1$ and $i\le2$, whence $(3r+1)/4+i\le(3q+6)/4\le q-1$.

For $q\le7$, $u=1$ and $h>m$, Lemma~\ref{lem:smallh} yields $d<q-1$.
For $q=5$ we have $d=2$ and $z=0$ by \eqref{eq:Vbound}, so $3a-2\le2k$ by \eqref{eq:aeven}.
For $q=7$ we have $z\le1$, so $3a+z-2\le3k$ for $r=2$ and $4a+2z-2\le4k$ for $r=3$.

Suppose that $q\le7$ and $u>1$.
For \eqref{eq:cost3}, if $c<u$, we can use $a\le k/(2q)$ for even $d$ and $a\le k/q$ otherwise, with $z\le k/2$.
For even $d$ the resulting upper bound divided by $k$ is at most $(r+1)/(2q)+(r-1)/2\le r/2\le q-1-i$.
For odd $d$ the only case is $q=7$, $d=3$, and $(r+1)/7+(r-1)/2\le 4/7+1<3\le6-i$.
Thus in checking \eqref{eq:cost3} we may assume $z\le k/4$.

For $q=7$ and $d$ even, \eqref{eq:aeven} bounds the left sides of \eqref{eq:cost2} and \eqref{eq:cost3} divided by $k$ by $(r+1)/2+\max\{2/7,(r-1)/4\}$.
For $r=2,3,4,5,6$ this is at most $3,4,4,4,5$ in order, as required.
For $q=7$ and $d=3$ we have $a\le4k/5$.
Indeed for every prime power $p^e$ exactly dividing $t$ with $p\le5$ the order of $s^{dc}$ modulo $p^e$ is at most $4p^e/5$.
For $p>7$ it divides $p^{e-1}$ by the choice of $q$.
Hence $b\le4t/5$.
For $r=2,3$ we obtain $4(r+1)/5+\max\{2/7,(r-1)/4\}\le6-i$.

For $q=5$ we have $d=2$ or $4$ and $a\le k/3$.
In fact $s^{dc}$ is $1$ modulo $3$ if $3\mid t$, is $1$ modulo every prime $p>5$ dividing $t$, and is $1$ modulo $8$ if $2\mid t$.
The last assertion uses $8\mid t$ by Lemma~\ref{lem:fourfactor}.
The orders modulo the corresponding prime powers therefore divide $p^{v_p(t)-1}$ for odd $p\mid t$ and $2^{v_2(t)-3}$ for $2\mid t$.
Thus $b\le t/3$.
For $r=2,3,4$ we obtain $(r+1)/3+\max\{2/5,(r-1)/4\}\le4-i$.

Finally for $q=3$ we have $r=d=2$.
The same argument yields $b\le t/5$ and $a\le k/5$, since every odd prime divisor of $t$ is at least five.
Moreover $s^2\equiv1\bmod p$ for every prime $p\mid k$ and $s^2\equiv1\bmod8$ for even $k$.
Hence $w=\ord_k(s^2)=a/3$ by \eqref{eq:val} and \eqref{eq:dropq}.
Thus $3a+2w\le11k/15$ and $3a+z-2\le3k/5+k/4\le k$, as required.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
It remains to construct $W$ satisfying \eqref{eq:room}.

\medskip
\noindent\textbf{Case 1.} $h\le m$.

There are $l=\lfloor h/d\rfloor\le a$ disjoint subsequences of $E$ with minimal zero-sum projections in $G/P\cong C_d$, since each requires at most $d$ positions.
For each of them mark the product of one ordering.
The sequence over $P$ consisting of $S_P$ and the marked products has length $qk+da-1-h+l\ge qk+a-1$, since $h-\lfloor h/d\rfloor\le da-a$.
We find a nonempty subsequence containing a marked product with product in $U$.
On expanding all its marked products in the respective orderings we obtain $W$.
Let $r$ be the largest length of a subsequence of $E$ so expanded.
Then $2\le r\le d$.

If $u=1$, then by minimality of $G$ in $J$ we can form $q$ disjoint nonempty subsequences of the sequence over $P$, each of length at most $k$ with product in $U$.
If none contains a marked product, then some nonempty subsequence of the $q$ products in $U$ yields a product-one subsequence of $S$ of length at most $qk=n$.
Thus one of the subsequences contains a marked product and $|W|\le k+(r-1)a$ after expansion.
By \eqref{eq:cost1} of Lemma~\ref{lem:cost} we obtain \eqref{eq:room}.

If $u>1$, the sequence over $P$ has length at least $n+a-1$, so by minimality of $G$ it has a nonempty product-one subsequence of length at most $n$.
It must contain a marked product since $1\notin\Pi_{\le n}(S)$.
Its projection in $J$ is product-one and can be decomposed into nonempty product-one sequences, none of which decomposes further.
The factor containing a prescribed marked position has length at most $k+a+2w-3$ by Lemma~\ref{lem:largeD} and \eqref{eq:dJ}.
An ordering of this factor with product $1$ in $J$ lifts to an ordering with product in $U$.
Thus $|W|\le k+a+2w-3+(r-1)a$.
Now \eqref{eq:cost2} yields \eqref{eq:room}.

\medskip
\noindent\textbf{Case 2.} $h>m$.

Let $l=a+z$ and $v=k-1-z$.
By Lemmas~\ref{lem:smallh} and~\ref{lem:largeh} we have $z\le k/2$, so $v\ge0$.
Since $ld\le da+\Delta=h$, we can form $l$ disjoint subsequences of $E$ with minimal zero-sum projection in $G/P$ and mark one product of each.
Moreover $|S_P|=qk-1-\Delta\ge qv$ since $\Delta\le qz+q-1$.
There exists a subsequence of $S_P$ of length $v$ whose projection to $J$ is product-one free.
Otherwise each of $q$ disjoint subsequences of length $v$ contains a nonempty subsequence with product in $U$.
Some nonempty subsequence of these $q$ products is product-one, requiring at most $qv\le n$ elements of $S$.

The $v$ elements and the $l$ marked products form a sequence of length $k+a-1$ over $P$.
By \eqref{eq:dJ} a nonempty subsequence has a product in $U$, and it includes at least one marked product.
After expansion let $r$ be the maximum length among the expanded subsequences, so
\[
 |W|\le v+r(a+z)=k-1+ra+(r-1)z,\qquad |W_P|\le v .
\]
The first inequality in \eqref{eq:room} follows from \eqref{eq:cost3}.
For the second one, Lemmas~\ref{lem:smallh} and~\ref{lem:largeh} yield $\Delta-z+a-1\le(q-1)k/2\le(q-1-i)k$, since $r\ge2$.
Thus $v+ik+a-1\le qk-1-\Delta=|S_P|$.
This proves \eqref{eq:room} and completes the proof.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.


\begin{thebibliography}{99}

\bibitem{Babu}
C.~G. Karthick Babu, R.~Bera, M.~Ghosh, and B.~Sury,
Davenport constant and its variants for some non-abelian groups,
\emph{J. Number Theory} \textbf{290} (2027), 400--425.
Numbering as in the 2024 preprint, arXiv:2406.09210.

\bibitem{Bass}
J.~Bass,
Improving the Erd\H{o}s--Ginzburg--Ziv theorem for some non-abelian groups,
\emph{J. Number Theory} \textbf{126} (2007), 217--236.

\bibitem{Brescia26}
M.~Brescia,
Bass' conjecture and the multiwise Davenport constants of split metacyclic groups,
preprint, arXiv:2612.37532 (2026).

\bibitem{BresciaMazumdar}
M.~Brescia and E.~Mazumdar,
Combinatorial invariants for metacyclic groups,
preprint, arXiv:2611.11628 (2026).

\bibitem{GaoGeroldinger}
W.~Gao and A.~Geroldinger,
Zero-sum problems in finite abelian groups: A survey,
\emph{Expo. Math.} \textbf{24} (2006), 337--369.

\bibitem{GaoGeroldingerGrynkiewicz}
W.~Gao, A.~Geroldinger, and D.~J. Grynkiewicz,
Inverse zero-sum problems III,
\emph{Acta Arith.} \textbf{141} (2010), 103--152.

\bibitem{GaoHouSchmidThangadurai}
W.~D. Gao, Q.~H. Hou, W.~A. Schmid, and R.~Thangadurai,
On short zero-sum subsequences II,
\emph{Integers} \textbf{7} (2007), \#A21.

\bibitem{GaoLiLiuQu}
W.~Gao, Y.~Li, C.~Liu, and Y.~Qu,
Product-one subsequences over subgroups of a finite group,
\emph{Acta Arith.} \textbf{189} (2019), 209--221.

\bibitem{GeroldingerGrynkiewicz}
A.~Geroldinger and D.~J. Grynkiewicz,
The large Davenport constant I: Groups with a cyclic, index $2$ subgroup,
\emph{J. Pure Appl. Algebra} \textbf{217} (2013), 863--885.

\bibitem{GeroldingerGrynkiewiczOhZhong}
A.~Geroldinger, D.~J. Grynkiewicz, J.~S. Oh, and Q.~Zhong,
On product-one sequences over dihedral groups,
\emph{J. Algebra Appl.} \textbf{21} (2022), 2250064.

\bibitem{Grynkiewicz}
D.~J. Grynkiewicz,
The large Davenport constant II: General upper bounds,
\emph{J. Pure Appl. Algebra} \textbf{217} (2013), 2221--2246.

\bibitem{WangZhao}
G.~Wang and Y.~Zhao,
On Bass' conjecture of the small Davenport constant,
\emph{J. Number Theory} \textbf{279} (2026), 512--526.

\bibitem{Yang}
W.~Yang,
The small Davenport constant of split metacyclic groups,
manuscript.

\end{thebibliography}
\end{document}